\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs,array,enumitem}
\usepackage{xcolor,hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\definecolor{linkblue}{RGB}{25,60,135}
\hypersetup{
 colorlinks=true,
 linkcolor=linkblue,
 citecolor=linkblue,
 urlcolor=linkblue,
 pdftitle={Classification of compact unitary N=(1,1)
 superconformal field theories at c=3/2}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\TT}{\mathbb T}
\newcommand{\id}{\mathbf 1}
\newcommand{\one}{\operatorname{id}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\Ram}{\mathrm R}
\newcommand{\even}{\mathrm e}
\newcommand{\odd}{\mathrm o}
\newcommand{\br}{\mathrm{br}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\Is}{\mathrm{Is}}
\newcommand{\Maj}{\mathsf{Maj}}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}

\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}

\newcommand{\sB}{\mathscr B}
\newcommand{\sC}{\mathscr C}
\newcommand{\sD}{\mathscr D}
\newcommand{\sE}{\mathscr E}
\newcommand{\sF}{\mathscr F}

\newcommand{\Ce}{\mathsf C_{\even}}
\newcommand{\Co}{\mathsf C_{\odd}}
\newcommand{\Refl}{\mathsf{Ref}}
\newcommand{\SRef}{\mathsf{SRef}}
\newcommand{\Tet}{\mathsf T}
\newcommand{\Octe}{\mathsf O_{\even}}
\newcommand{\Octo}{\mathsf O_{\odd}}
\newcommand{\Ico}{\mathsf I}
\newcommand{\ReSpec}{\mathsf R_{\even}}
\newcommand{\RoSpec}{\mathsf R_{\odd}}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Str}{Str}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Inv}{Inv}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Dim}{Dim}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Arf}{Arf}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\covol}{covol}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\coev}{coev}
\DeclareMathOperator{\Dom}{Dom}
\DeclareMathOperator{\ran}{ran}

\newcommand{\arxiv}[1]{%
 \href{https://arxiv.org/abs/#1}{arXiv:#1}}

\allowdisplaybreaks
\title{\bfseries
Classification of compact unitary\\[2mm]
$\boldsymbol{N=(1,1)}$ superconformal field theories\\[2mm]
at $\boldsymbol{c=3/2}$}

\author{Xuzhihan Ding\textsuperscript{1}\\[0.4em]
\normalsize \textsuperscript{1}Qiuzhen College, Tsinghua University\\[0.3em]
\small\texttt{\href{mailto:xuzhihan@example.com}{dingxzh21@mails.tsinghua.edu.cn}}}

\begin{document}

\maketitle

\begin{abstract}
We study the classification of compact unitary
two-dimensional spin conformal field theories with
specified $N=(1,1)$ superconformal structures and
central charges $c_L=c_R=3/2$.

The classification consists of five one-parameter
families and eight isolated theories.
The continuous families arise from free superfields
with even or odd unimodular charge lattices and their
reflection orbifolds. The isolated theories are
orbifolds of three Majorana fermions by the
tetrahedral, octahedral and icosahedral rotation
groups. The octahedral action admits two distinct
Neveu--Schwarz spectra distinguished by a
spin-dependent counterterm.

We reduce the Neveu--Schwarz modular bootstrap to a
crystalline-measure problem and a finite Fourier
problem for the theta subgroup. The operator products
are reconstructed using the three-fermion tensor
functor, Ising factorization and torus correlation
functions with insertions. For the exceptional
theories we classify graph algebras and bound
equivalences of braided crossed extensions.

The reference theories are constructed by equivariant
Gaussian sewing and finite gauge sums. The four spin
torus amplitudes determine the isomorphism class.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:introduction}

The classification of compact two-dimensional conformal
field theories is particularly constrained when the
characters of the chiral symmetry algebra account for
the asymptotic growth of the spectrum.
For the Virasoro algebra this occurs at $c=1$.
For the $N=1$ super-Virasoro algebra the corresponding
central charge is $c=3/2$.

The classification of unitary $c=1$ conformal field
theories was obtained by Eberhardt and Levine \cite{EL}.
Their approach combines a growth estimate for a signed
spectral measure, a crystalline-measure theorem, an
arithmetic classification of modular-invariant spectra,
and a reconstruction of the operator products.

The $c=3/2$ superconformal theories constructed by
Dixon, Ginsparg and Harvey \cite{DGH} provide the basic
continuous families and polyhedral orbifolds.
Their rational realizations and modular invariants were
further studied in \cite{CD}.

We consider spin theories with specified supercurrents.
The Ramond grading and operator products involving
Ramond fields are part of the theory.

The invertible spin theory with partition function
\[
 Z_{\Arf}(\Sigma,\rho)=(-1)^{\Arf(\rho)}
\]
acts on the classification by stacking.

The arithmetic of the spin problem is controlled by
\[
 \Gamma_\theta=\langle S,T^2\rangle
 \subseteq\mathrm{SL}_2(\ZZ).
\]
It involves integral unimodular lattices of both
parities.

\subsection{Relation to rational modular invariants}

For the polyhedral theories the rational bosonic
chiral algebras are finite rotation-group invariants
of $L_{\mathfrak{sl}_2}(2,0)$.

Their operator-algebra classification uses the
strong rationality and twisted-sector theorems of
\cite[Theorems 1.4--1.5]{Riesen}, including the
non-solvable icosahedral case.

The octahedral invariants in
\cite[Section 6, equations (6.3)--(6.5)]{CD}
include two automorphism invariants in addition to
the diagonal invariant and its ordinary discrete-torsion
partner.

Writing $x,y$ for the multiplicities at weights
$(1/32,1/32)$ and $(1/16,1/16)$, respectively,
their low-weight character data give
\[
 (1,2),\qquad(1,0),\qquad(0,1),\qquad(0,0).
\]
These four pairs occur in the bosonizations of
the four octahedral spin theories constructed below.

We classify full spin theories with their specified
supercurrents, fermion parity and Ramond products.
Independent changes of chiral markings are included
in the equivalence relation.

\subsection{The classification}

We use physical momenta $p_L,p_R$ with conformal weights
\[
 h=\frac{p_L^2}{2},\qquad
 \bar h=\frac{p_R^2}{2}.
\]
Introduce light-cone coordinates
\begin{equation}
 x=p_L+p_R,\qquad y=p_L-p_R.
 \label{eq:lightcone}
\end{equation}
The two families of integral unimodular lattices are
\begin{align}
 E_t&=\{(tm,2n/t):m,n\in\ZZ\},
 \label{eq:Et}\\
 O_r&=\{(ra,b/r):a,b\in\ZZ,\quad a\equiv b\pmod2\}.
 \label{eq:Or}
\end{align}

Here a compact unitary SCFT is understood in the sense
of \cref{def:SCFT}.

\begin{theorem}[Classification]
\label{thm:main}
Every compact unitary $N=(1,1)$ spin superconformal
field theory with $c_L=c_R=3/2$ is isomorphic to
exactly one of the following theories.

\begin{enumerate}[label=\arabic*.]
\item
The compact free-superfield theory
\[
 \Ce(t),\qquad t\geq\sqrt2,
\]
with even NS charge lattice $E_t$.

\item
The compact free-superfield theory
\[
 \Co(r),\qquad r\geq1,
\]
with odd NS charge lattice $O_r$.

\item
The two reflection orbifolds
\[
 \Refl^+(t),\qquad\Refl^-(t),\qquad t\geq\sqrt2,
\]
of the even free-superfield theory, related by
Arf stacking.

\item
The reflection orbifold
\[
 \SRef(r),\qquad r>1,
\]
of the odd free-superfield theory.

\item
The eight isolated theories
\[
 \Tet^\pm,\qquad\Octe^\pm,\qquad
 \Octo^\pm,\qquad\Ico^\pm.
\]
These are spin orbifolds of three Majoranas by the
tetrahedral, octahedral and icosahedral rotation groups.
The two octahedral pairs correspond to the two elements
of $H^1(S_4,\ZZ_2)$.
\end{enumerate}

Before restriction to the fundamental parameter ranges,
the identifications are generated by
\begin{equation}
 t\sim\frac2t,\qquad r\sim\frac1r,\qquad
 \SRef(1)\cong\Ce(2).
 \label{eq:identifications}
\end{equation}

The Ramond indices are
\begin{equation}
\begin{array}{c|c}
\text{Theory}&I\\ \hline
\Ce(t),\ \Co(r),\ \SRef(r)&0\\
\Refl^\pm(t)&\pm3\\
\Tet^\pm&\pm1\\
\Octe^\pm&\pm2\\
\Octo^\pm&\pm1\\
\Ico^\pm&\pm1
\end{array}
\label{eq:mainindices}
\end{equation}

Arf stacking fixes the three zero-index families and
exchanges the members of every nonzero-index pair.

The exceptional theories are isolated in the
spin-amplitude topology \eqref{eq:amplitudetopology}.
The pair $(Z_3,I)$ determines the isomorphism class.
\end{theorem}

\subsection{Analytic sewing and equivalence}

\begin{definition}
\label{def:SCFT}
A compact unitary $N=(1,1)$ SCFT at $c=3/2$ is an
oriented two-dimensional spin CFT with the following
properties.

\begin{enumerate}[label=(\roman*)]
\item
The state spaces on the bounding and nonbounding spin
circles are positive-energy Hilbert superspaces
$\cH_{\NS},\cH_{\Ram}$.
The two stress tensors have central charge $3/2$.

\item
The simultaneous spectrum of $L_0,\bar L_0$ is
discrete, with finitely many states in every bounded
interval of $L_0+\bar L_0$.
The NS vacuum is unique and has norm one.
Thermal traces converge at every positive temperature.

\item
The superconformal structures are specified by
Hermitian local fields $G,\bar G$ satisfying
\begin{align}
 G(z)G(0)&\sim\frac1{z^3}+\frac{2T(0)}z,
 \label{eq:GG}\\
 \bar G(\bar z)\bar G(0)&\sim
 \frac1{\bar z^3}+\frac{2\bar T(0)}{\bar z}.
\end{align}
The two super-Virasoro actions supercommute.

\item
The NS state-field correspondence satisfies graded
locality, the conformal Ward identities and reflection
positivity. Correlation functions with Ramond
punctures obey spin-locality and crossing.

\item
Correlation functions with finite-energy insertions
are real analytic away from coincident punctures
and admit local holomorphic extensions in independent
left and right conformal coordinates.

Analytically parametrized surfaces with positive-width
boundary collars define locally bounded Hilbert-space
sewing tensors.

Sewing is contraction of the boundary Hilbert spaces
using the specified spin identifications.

For fixed collared vertex surfaces, energy expansions
in independent left and right propagation parameters
converge locally normally whenever both propagation
widths are strictly positive.

The resulting functions agree under analytic
continuation on common continuation domains of
different sewing decompositions, with coordinate
lifts transported along the continuation paths.

\item
Spin mapping-class covariance holds for surfaces
with arbitrary finite-energy insertions.
There is no gravitational anomaly.

\item
The nontrivial automorphism of a spin lift acts by
fermion parity. In the NS sector,
\[
 (-1)^F=e^{2\pi\ii(L_0-\bar L_0)}.
\]
\end{enumerate}

An isomorphism is a unitary equivalence of spin sewing
theories preserving both stress tensors, the two spin
sectors, fermion parity and the supercurrents up to
independent signs.
\end{definition}

We fix the Euler-characteristic normalization by
requiring the sphere vacuum amplitude to be one.

Surface amplitudes are taken relative to the conformal
anomaly line and its sewing identifications
\cite{MP}. Equivalently, use admissible metrics with
cylindrical boundary collars of circumference $2\pi$.

For $g'=e^{2f}g$ with $f$ vanishing on the fixed
collars, the Weyl law is
\begin{equation}
 \cZ_{g'}=
 \exp\left\{
 \frac{c}{24\pi}\int_\Sigma
 (|df|_g^2+R_gf)\dd\vol_g
 \right\}\cZ_g,
 \label{eq:Weylcovariance}
\end{equation}
where $R_g$ is scalar curvature and $c=c_L=c_R$.

Write
\[
 E=L_0+\bar L_0,\qquad P=L_0-\bar L_0.
\]
Cylinder propagation of length $s$ and rotation
angle $\theta$ is
\[
 e^{-s(E-c/12)+\ii\theta P}.
\]
All estimates are taken in local anomaly-line
trivializations. Transition factors are bounded above
and below on compact sets.

Sewing uses Hilbert superspaces with the Koszul
convention. Reflection identifies the two-point
pairing with the Hilbert scalar product, linear in
the second entry.

For chiral superalgebras we use the PCT convention
of \cite[Section 3]{CGH}.

Write $\cH^{(h,\bar h)}$ for a joint energy space
and $\cH^{\fin}$ for their algebraic direct sum.

An \emph{NS sphere theory} consists of the NS state
space, its positive invariant scalar product, stress
tensors, specified supercurrents and convergent sphere
operator products. The torus identities used for such
theories will be specified explicitly.

\subsection{Collar estimates}

For every finite-energy insertion $a$,
\begin{equation}
 \|e^{-sE}Y(a,1)e^{-tE}\|_{\mathrm{HS}}<\infty,
 \qquad s,t>0.
 \label{eq:HS}
\end{equation}
Indeed, the squared Hilbert--Schmidt norm is obtained
by sewing an inserted cylinder to its reflection.

\begin{lemma}[Collar estimate]
\label{lem:collar}
Consider a finite sewing diagram with locally bounded
collared Hilbert tensors at its vertices.

On every internal edge $e$ suppose
\[
 E_e=L_{0,e}+\bar L_{0,e},\qquad
 \Tr e^{-tE_e}<\infty\quad(t>0).
\]
On a compact subset $K$ of a strict sewing domain
the energy expansion is absolutely and locally
normally convergent, uniformly in energy truncations
and orthogonal projections satisfying
\[
 [\Pi_e,L_{0,e}]=[\Pi_e,\bar L_{0,e}]=0.
\]
In adapted orthonormal joint energy bases the
absolute sum is bounded by
\begin{equation}
 C_K\prod_e\Tr e^{-\delta_KE_e}
 \label{eq:collarbound}
\end{equation}
for some $C_K<\infty$ and $\delta_K>0$.
\end{lemma}

\begin{proof}
Reserve a propagation interval of length at least
$\delta_K$ on every internal edge, leaving positive
collars on both sides. A finite cover by strict
sewing charts permits a uniform choice.

Include the remaining collars in the vertex tensors
$T_v$. Their norms are uniformly bounded on $K$.
Choose orthonormal joint energy bases adapted to the
projections. Each coefficient of $T_v$ has absolute
value at most $\|T_v\|$.

A term indexed by internal basis vectors $w_e$ is
bounded by
\[
 C_K\prod_e e^{-\delta_KE_e(w_e)}.
\]
The vacuum-energy shifts are included in $C_K$.
For independent propagation take the smaller
available width.

Summation gives \eqref{eq:collarbound}. The
projections and truncations remove terms from
the same majorant. The Weierstrass test proves
the assertions.
\end{proof}

\subsection{The four spin amplitudes}

Set
\[
 q=e^{2\pi\ii\tau},\qquad
 \bar q=e^{-2\pi\ii\bar\tau},\qquad
 \cQ=q^{L_0-1/16}\bar q^{\bar L_0-1/16}.
\]
Write
\begin{align}
 Z_3&=\Tr_{\cH_{\NS}}\cQ,
 &Z_4&=\Tr_{\cH_{\NS}}(-1)^F\cQ,\\
 Z_2&=\Tr_{\cH_{\Ram}}\cQ,
 &Z_1&=\Tr_{\cH_{\Ram}}(-1)^F\cQ.
\end{align}

The three even spin structures form a modular orbit:
\begin{equation}
 Z_3|_S=Z_3,\qquad Z_3|_T=Z_4,\qquad Z_4|_S=Z_2.
 \label{eq:spinmodular}
\end{equation}
The spin-amplitude topology is induced by
\begin{equation}
 \cX\longmapsto(Z_3,Z_4,Z_2,Z_1)\in C(\HH)^4,
 \label{eq:amplitudetopology}
\end{equation}
with uniform convergence on compact subsets.

\begin{lemma}
\label{lem:index}
The fourth amplitude is the constant integer
\[
 Z_1=I=\Str_{\cH_{\Ram}^0}\id,\qquad
 \cH_{\Ram}^0=
 \ker(L_0-1/16)\cap\ker(\bar L_0-1/16).
\]
Writing $N_{\Ram}^0=\dim\cH_{\Ram}^0$, one has
\[
 |I|\leq N_{\Ram}^0,\qquad I\equiv N_{\Ram}^0\pmod2.
\]
\end{lemma}

\begin{proof}
The Ramond zero modes satisfy
\[
 G_0^2=L_0-\frac1{16},\qquad
 \bar G_0^2=\bar L_0-\frac1{16}.
\]
On each joint energy space above either lower bound,
an invertible odd zero mode pairs opposite parities.
\end{proof}

\section{The reduced spectral measure}
\label{sec:growth}

\subsection{Chiral fields and formal products}

\begin{lemma}[Chiral formalization]
\label{lem:formalization}
The left chiral space
\[
 \cV=\bigoplus_h\cH_{\NS}^{(h,0)}
\]
is a grading-restricted unitary vertex operator
superalgebra of CFT type. Its even part is a
unitary vertex operator algebra.
The analogous assertions hold on the right.

Projected products of chiral submodules give
intertwining operators for the common conformal
chiral algebra.

An even chiral subalgebra acts on the algebraic
finite-energy spaces of both sectors by untwisted
weak module actions.

For a left chiral VOA sharing the full left
conformal vector, restriction to a fixed right
conformal weight gives a grading-restricted
ordinary module.

For commuting left and right conformal VOAs sharing
the two stress tensors, the finite-energy space
is a grading-restricted module for their tensor
product with conformal Hamiltonian $E$.
\end{lemma}

\begin{proof}
For $a\in\cH_{\NS}^{(h,0)}$, positivity gives
\[
 \bar L_na=0\quad(n>0),\qquad
 \|\bar L_{-1}a\|^2=2\langle a,\bar L_0a\rangle=0.
\]
The field of $a$ is holomorphic and products of such
fields remain chiral.

Spin-statistics gives
\[
 h\in\tfrac12\ZZ_{\geq0},\qquad (-1)^{F_a}=(-1)^{2h}.
\]
The homogeneous spaces are finite-dimensional and
the weight-zero space is the vacuum line.

For the vertex expansion
\[
 Y(a,z)b=\sum_{n\in\ZZ}a_{(n)}b\,z^{-n-1},
\]
integral powers follow from NS locality.
Dilation covariance gives
\[
 \operatorname{wt}(a_{(n)}b)
 =\operatorname{wt}(a)+\operatorname{wt}(b)-n-1.
\]
Positive energy gives lower truncation.

For homogeneous $a,b$, choose an integer
$N>\operatorname{wt}(a)+\operatorname{wt}(b)$.
Multiplication by $(z-w)^N$ removes the diagonal
singularity. Graded locality identifies the two
radial expansions.
Taking Laurent coefficients gives formal locality.

The vacuum and translation identities give the
Jacobi identity by reconstruction of local fields
\cite[Chapter 4]{Kac}. Reflection supplies the
invariant scalar product and PCT involution.

Restriction and projection to chiral submodules
give the intertwining Jacobi identities by the
same contour argument. Translation supplies the
derivative identity.

An even chiral field has trivial parity monodromy
in both sectors. Lower truncation and the contour
identities give untwisted weak module actions.

For fixed $\bar h$, the space
$\bigoplus_h\cH^{(h,\bar h)}$ is preserved by
the left modes and has finite-dimensional left
weight spaces, giving an ordinary module
\cite[Definition 2.2]{DJX}.

For the tensor product the two weak actions commute.
The total conformal grading is bounded below and
has finite-dimensional eigenspaces.
\end{proof}

\subsection{Characters}

Define
\begin{equation}
 K(p;\tau)=\frac{q^{p^2/2}}{\eta(\tau)}
 \sqrt{\frac{\vartheta_3(\tau)}{\eta(\tau)}}.
 \label{eq:Fockcharacter}
\end{equation}

The unitary NS representations at $c=3/2$ have
highest weights $p^2/2$, $p\geq0$.
Their irreducible characters are
\begin{equation}
 \chi_p=
 \begin{cases}
 K(p),&p\notin\ZZ_{\geq0},\\
 K(p)-K(p+1),&p\in\ZZ_{\geq0}.
 \end{cases}
 \label{eq:NScharacters}
\end{equation}
We use \cite[Section 3.3, Corollary 3.14]{CMOHY}.

Orthogonal highest-weight decomposition gives
\[
 Z_3=\sum_{p,\bar p\geq0}
 D_{p,\bar p}\chi_p\overline{\chi_{\bar p}},
 \qquad D_{p,\bar p}\in\ZZ_{\geq0}.
\]
Expanding the characters,
\begin{equation}
 Z_3=\cP_3\sum_{p,\bar p\geq0}
 d_{p,\bar p}q^{p^2/2}\bar q^{\bar p^2/2},
 \qquad\cP_i=\frac{|\vartheta_i|}{|\eta|^3}.
 \label{eq:reducedpartition}
\end{equation}

The coefficients $d_{p,\bar p}$ are integers.
For two nonintegral coordinates $d=D$.
Otherwise,
\begin{align}
 d_{j,\bar p}
 &=D_{j,\bar p}-D_{j-1,\bar p},
 \quad\bar p\notin\ZZ,
 \label{eq:singledifference}\\
 d_{j,k}
 &=D_{j,k}-D_{j-1,k}-D_{j,k-1}+D_{j-1,k-1}.
 \label{eq:doubledifference}
\end{align}
The other single difference is symmetric.
Negative indices have coefficient zero.

Set $e_p=(\delta_p+\delta_{-p})/2$ and define
\begin{equation}
 \rho=\sum_{p,\bar p\geq0}
 d_{p,\bar p}\,e_p\otimes e_{\bar p}.
 \label{eq:rho}
\end{equation}
Its atomic coefficients belong to $\frac14\ZZ$.

A momentum is degenerate if its absolute value is
integral and generic otherwise. Write $gg,dg,gd,dd$
for the four types.

\subsection{Thermal estimates}

For $t,u>0$ set
\[
 \Theta(t,u)=\int_{\RR^2}
 e^{-\pi(tp^2+u\bar p^2)}\dd\rho(p,\bar p).
\]
Define
\[
 a_p(t)=
 \begin{cases}
 e^{-\pi tp^2},&p\notin\ZZ,\\
 e^{-\pi tp^2}(1-e^{-\pi t(2p+1)}),&p\in\ZZ.
 \end{cases}
\]
Then
\begin{equation}
 \Theta(t,u)=\sum_{p,\bar p\geq0}
 D_{p,\bar p}a_p(t)a_{\bar p}(u).
 \label{eq:positiveTheta}
\end{equation}

Introduce independent variables
$\tau_L,\tau_R\in\HH$ with physical locus
$(\tau_L,\tau_R)=(\tau,-\bar\tau)$.

On a compact subset of $\HH\times\HH$, let
$\delta>0$ be the minimum of both imaginary parts.
After removing the fixed vacuum-energy factors,
the absolute trace is bounded by
$\Tr e^{-2\pi\delta E}$.
The zero-insertion trace is therefore holomorphic
throughout the product domain.

The variables
\[
 z_1=(\tau_L-\tau_R)/2,\qquad
 z_2=(\tau_L+\tau_R)/(2\ii)
\]
identify the physical locus with an open subset
of $\RR^2$. The identity theorem applied successively
in the two variables extends the modular identity.

The transformations of $\eta,\vartheta_3$ give
\begin{equation}
 \Theta(t,u)=(tu)^{-1/2}\Theta(t^{-1},u^{-1}).
 \label{eq:ThetaS}
\end{equation}

\begin{lemma}
\label{lem:thermal}
For $0<t,u\leq1$,
\[
 0\leq\Theta(t,u)\ll(tu)^{-1/2}.
\]
\end{lemma}

\begin{proof}
For $s,v\geq1$,
$a_p(s)a_{\bar p}(v)\leq e^{-\pi(p^2+\bar p^2)}$.
The sum of the latter against irreducible
multiplicities converges. Apply \eqref{eq:ThetaS}.
\end{proof}

Let $V_{ab}(X,Y)$ denote the total variation of
the type-$ab$ restriction in $[-X,X]\times[-Y,Y]$,
and let $V_{ab}(R)=V_{ab}(R,R)$.

\begin{proposition}
\label{prop:rough}
For $X,Y\geq1$,
\begin{align*}
 V_{gg}(X,Y)&\ll XY,
 &V_{dg}(X,Y)&\ll X^2Y,\\
 V_{gd}(X,Y)&\ll XY^2,
 &V_{dd}(X,Y)&\ll X^2Y^2.
\end{align*}
The same estimates hold for the corresponding
sums of irreducible multiplicities.
In particular $\rho$ is tempered.
\end{proposition}

\begin{proof}
On a dyadic block $p\asymp X$ take $t=X^{-2}$.
There $a_p(t)\asymp1$ for generic momenta and
$a_p(t)\asymp X^{-1}$ for integral momenta.
Use $t=1$ on a bounded initial block.

Apply \cref{lem:thermal} to dyadic rectangles and
sum the resulting geometric bounds.
The finite differences
\eqref{eq:singledifference}--\eqref{eq:doubledifference}
give the variation estimates.
\end{proof}

\subsection{Fourier self-duality}

Use the Lorentzian form
\[
 B((p,\bar p),(p',\bar p'))=pp'-\bar p\bar p'
\]
and Fourier transform
\begin{equation}
 (\sF_Bf)(x)=
 \int_{\RR^2}e^{-2\pi\ii B(x,y)}f(y)\dd y.
 \label{eq:Fourier}
\end{equation}

\begin{proposition}
\label{prop:selfdual}
The reduced measure satisfies
\begin{equation}
 \sF_B\rho=\rho,\qquad
 \supp\rho\subseteq\{x:B(x,x)\in\ZZ\}.
 \label{eq:selfdual}
\end{equation}
\end{proposition}

\begin{proof}
The Fourier transform of the product Gaussian is
\[
 (tu)^{-1/2}e^{-\pi(p^2/t+\bar p^2/u)}.
\]
Equation \eqref{eq:ThetaS} gives equality of the
pairings of $\rho$ and $\sF_B\rho$ against all
product Gaussians.

The Gaussian depends smoothly on $t,u$ as a
Schwartz function. Differentiating distributional
pairings at $t=u=1$ gives equality against
\[
 p^{2m}\bar p^{2n}e^{-\pi(p^2+\bar p^2)},
 \qquad m,n\geq0.
\]
Their span is dense in the separately even Schwartz
subspace by Hermite expansion.
Both distributions are separately even.

Spin-statistics gives $p^2-\bar p^2\in\ZZ$ on
highest weights. The integral shifts preserve this
condition since $(j+1)^2-j^2=2j+1$.
\end{proof}

\subsection{Quadratic growth}

\begin{lemma}
\label{lem:dd}
For $R\geq1$,
\[
 V_{dd}(R)\ll R^2+V_{gg}(R+1)
 +V_{dg}(R+1)+V_{gd}(R+1).
\]
\end{lemma}

\begin{proof}
Choose $\phi\in C_c^\infty((-1/3,1/3)^2)$ with
$\phi(0)=1$. For $z\in\ZZ^2$, self-duality gives
\[
 |\langle\rho,\phi(\cdot-z)\rangle|
 \leq\int|\sF_B\phi|\dd|\rho|\ll1.
\]
Each translated support contains at most one
integral grid point. Isolate its coefficient and
sum over the grid points in $[-R,R]^2$.
\end{proof}

\begin{theorem}
\label{thm:growth}
The reduced spectral measure satisfies
\[
 |\rho|([-R,R]^2)=O(R^2).
\]
\end{theorem}

\begin{proof}
The mixed estimate
$V_{dg}(R)+V_{gd}(R)\ll R^2$ is proved in
\cref{app:mixed}. Combine it with
\cref{prop:rough,lem:dd}.
\end{proof}

\section{Integral unimodular lattices}
\label{sec:arithmetic}

For a discrete subgroup $\Lambda\subseteq\RR^2$,
write
\[
 \delta_{v+\Lambda}
 =\sum_{\lambda\in\Lambda}\delta_{v+\lambda}.
\]

The crystalline-measure theorem
\cite[Theorem 3.1]{EL} applies to an integral
tempered atomic measure whose Fourier transform
has upper bounded density in centered balls.

By \cref{prop:selfdual,thm:growth} it applies to
$4\rho$, since the Lorentzian transform differs
from the Euclidean one by reflection. Hence
\begin{equation}
 \rho=\sum_{\alpha=1}^N
 a_\alpha\delta_{v_\alpha+\Lambda_\alpha},
 \qquad a_\alpha\in\tfrac14\ZZ.
 \label{eq:cosets}
\end{equation}

\subsection{Commensurability classes}

Define $L^\vee=\{x:B(x,L)\subseteq\ZZ\}$.
Two rank-two lattices are commensurable if their
intersection has rank two.

\begin{lemma}
\label{lem:period}
The measure $\rho$ is a finite sum of self-dual
measures $\mu$, each with a full period lattice
$K$ satisfying
\begin{equation}
 K\subseteq K^\vee,\qquad
 \langle\supp\mu\rangle_{\ZZ}=K^\vee,\qquad
 B(x,x)\in\ZZ\quad(x\in\supp\mu).
 \label{eq:period}
\end{equation}
\end{lemma}

\begin{proof}
Use the decomposition of
\cite[Sections 3.3--3.4]{EL}.

The Fourier transforms of rank-zero and rank-one
combs are atomless, whereas those of full-rank
combs are atomic. The sum of lower-rank terms
therefore has vanishing transform and can be removed.

Group the remaining terms by commensurability class,
choose a common period lattice $L$ in each class,
combine identical cosets and symmetrize under
simultaneous inversion.

An intersection of cosets from distinct classes
is empty or a coset of rank at most one.
A finite union of these cannot cover a full-rank
coset, by counting points in centered balls.

Fix $\lambda,\nu\in L$ and a nonzero coset of a
class contribution $\mu$. Choose $x$ in this coset
so that
\[
 x,\quad x+\lambda,\quad x+\nu,\quad x+\lambda+\nu
\]
avoid every other class. Writing $Q(x)=B(x,x)$,
the second difference gives
\[
 2B(\lambda,\nu)
 =Q(x+\lambda+\nu)-Q(x+\lambda)-Q(x+\nu)+Q(x)
 \in\ZZ.
\]
Thus $2L\subseteq L^\vee$ and $L,L^\vee$ are
commensurable.

Set $\Delta=\sF_B\mu-\mu$. Poisson summation
expresses it as a finite sum of character-weighted
full-rank combs in the same class.

The sum of the class differences vanishes.
Hence $\Delta$ is supported on a finite union of
lower-rank intersections $C_1,\ldots,C_s$.
For $C_J=\bigcap_{j\in J}C_j$, inclusion--exclusion
gives
\[
 \Delta=\sum_{\varnothing\ne J\subseteq\{1,\ldots,s\}}
 (-1)^{|J|+1}\Delta|_{C_J}.
\]
Restriction of a character-weighted comb to such
an intersection is zero or the same character times
a lower-rank comb. Its transform is atomless.

Inversion symmetry gives $\sF_B\Delta=-\Delta$.
Thus $\Delta$ is both atomic and atomless and
vanishes.

Let $K$ be the full period group of a nonzero class
and $M=\langle\supp\mu\rangle_{\ZZ}$.
Then $L\subseteq K$, and $x+K\subseteq\supp\mu$
for every support point $x$. Thus $K$ is discrete
and $K\subseteq M$.

Self-duality and periodicity give $M\subseteq K^\vee$.
Multiplication by the character of any
$\lambda\in M^\vee$ fixes $\mu$.
Fourier transformation gives $M^\vee\subseteq K$,
hence $M=K^\vee$.

Finally, for $x\in\supp\mu$, choose $\lambda\in L$
such that $x+\lambda$ avoids all other classes.
Then
\[
 Q(x)=Q(x+\lambda)-2B(x,\lambda)-Q(\lambda)\in\ZZ
\]
because $x\in K^\vee$ and $\lambda\in K$.
\end{proof}

\subsection{The finite Fourier problem}

Let $A=K^\vee/K$ with its induced nondegenerate
symmetric pairing $b:A\times A\to\QQ/\ZZ$.

Poisson summation and $\covol K=\sqrt{|A|}$ give
a function $f:A\to\RR$ satisfying
\begin{align}
 f(y)&=\frac1{\sqrt{|A|}}
 \sum_{x\in A}e^{-2\pi\ii b(x,y)}f(x),
 \label{eq:finiteS}\\
 f(x)&=0\quad\text{if }b(x,x)\ne0,
 \label{eq:finiteT}\\
 \langle\supp f\rangle&=A.
 \label{eq:finitegen}
\end{align}

\begin{lemma}
\label{lem:hyperbolic}
For some positive integer $N$,
\[
 A\cong\ZZ_N^2,\qquad
 b((a,w),(c,d))=\frac{ad+wc}{N}\pmod1.
\]
\end{lemma}

\begin{proof}
A rank-two discriminant group requires at most two
generators. By \eqref{eq:finiteT}--\eqref{eq:finitegen}
it is generated by self-isotropic elements.

The primary projections of these elements are
self-isotropic, by orthogonality of the primary
components and uniqueness of primary decomposition
in $\QQ/\ZZ$.

On $A_p$ choose at most two whose images span
$A_p/pA_p$. They generate $A_p$ since a finite
$p$-group $D$ satisfying $D=pD$ is zero.

A nonzero nondegenerate primary component cannot
have one self-isotropic generator.
Combine the chosen pairs over all primary components
to obtain self-isotropic generators $x_1,x_2$.

Let $N$ be the order of $b(x_1,x_2)$.
Nondegeneracy gives order $N$ for both generators.
Pairing $ux_1+vx_2=0$ with $x_1,x_2$ gives
$N\mid u,v$.

Rescale one generator by a unit modulo $N$.
For the trivial discriminant group take $N=1$.
\end{proof}

The partial Fourier transform
\[
 F(a,b)=\sum_{w\bmod N}f(a,w)e^{2\pi\ii bw/N}
\]
satisfies
\begin{equation}
 F(a,b)=F(b,-a),\qquad F(a,b+2a)=F(a,b).
 \label{eq:thetaaction}
\end{equation}

\begin{lemma}
\label{lem:finitebasis}
The invariant functions in \eqref{eq:thetaaction}
have basis
\begin{align*}
 P_g(a,b)&=\id_{g\mid a}\id_{g\mid b},
 &&g\mid N,\\
 Q_g(a,b)&=\id_{g\mid a}\id_{g\mid b}
 (-1)^{(a/g)(b/g)},
 &&g\mid N/2,
\end{align*}
where the second family occurs for even $N$.
\end{lemma}

\begin{proof}
Put $d=\gcd(a,b,N)$ and $n=N/d$.
The stratum of fixed $d$ reduces to primitive
vectors modulo $n$.

The group $\Gamma_\theta$ contains $\Gamma(2)$,
generated by $T^2,ST^2S^{-1},-1$.
Its reduction modulo two is generated by coordinate
interchange.

For odd $n$, the Chinese remainder theorem and
surjectivity of reduction from $\mathrm{SL}_2(\ZZ)$
give a single orbit.

For even $n$, primitive vectors of the same parity
can be completed to determinant-one matrices having
the same reduction modulo two.
Their quotient lifts to $\Gamma(2)$.
Thus the two orbits have parity $(1,1)$ and
$(1,0)$ or $(0,1)$.

The displayed functions are invariant.
In divisibility order, the new functions $P_d,Q_d$
separate the two parity types on each even stratum.
On an odd stratum $P_d$ suffices.
Triangular elimination proves the result.
\end{proof}

Inverse partial Fourier transformation gives
\begin{align}
 P_g&\longmapsto g^{-1}\id_{H_g},
 &H_g&=\langle(g,0),(0,N/g)\rangle,
 \label{eq:Hg}\\
 Q_g&\longmapsto g^{-1}\id_{H'_g},
 &H'_g&=\left\langle
 (g,N/(2g)),(0,N/g)
 \right\rangle.
 \label{eq:Hpg}
\end{align}

The subgroup $H_g$ has order $N$ and trivial
pairing. For $H'_g$, set $u=(g,N/(2g))$,
$v=(0,N/g)$.
Projection to the first coordinate has image of
order $N/g$ and kernel of order $g$ because
\[
 (N/g)u=(N/(2g))v.
\]
The rational representatives of the pairings are
\[
 b(u,u)=1,\qquad b(u,v)=1,\qquad b(v,v)=0.
\]
Hence every subgroup has order $N$ and vanishing
pairing modulo one. Nondegeneracy gives
$H=H^\perp$.

\begin{theorem}[Unimodular normal form]
\label{thm:normalform}
The reduced measure is a finite real linear
combination of independently sign-symmetrized
integral unimodular lattice combs of signature
$(1,1)$. Equivalently,
\begin{equation}
 Z_3=\cP_3\sum_\Lambda c_\Lambda\Theta_\Lambda,
 \qquad
 \Theta_\Lambda=\sum_{\lambda\in\Lambda}
 q^{p_L(\lambda)^2/2}\bar q^{p_R(\lambda)^2/2}.
 \label{eq:normalform}
\end{equation}
\end{theorem}

\begin{proof}
For $\pi:K^\vee\to A$, the lattice
$\Lambda_H=\pi^{-1}(H)$ is integral and has
\[
 \covol\Lambda_H=\frac{\sqrt{|A|}}{|H|}=1.
\]
The finite Fourier basis expresses each class
measure as a finite linear combination of these
real lattice combs. Independence of the basis
makes the coefficients real.
Sum the classes and average under the two momentum
reflections.
\end{proof}

\subsection{Embedded unimodular lattices}

In light-cone coordinates,
\[
 B(\lambda,\lambda)=xy,\qquad
 B(\lambda,\mu)=\frac{xy'+yx'}2.
\]

\begin{lemma}
\label{lem:lattices}
Up to independent momentum sign changes, the
integral unimodular lattices of signature $(1,1)$
are precisely $E_t$, $t\geq\sqrt2$, and $O_r$,
$r\geq1$. The unrestricted parameters are
identified by $t\sim2/t$ and $r\sim1/r$.
\end{lemma}

\begin{proof}
An integral binary form of determinant $-1$ has
rational isotropic directions.
Choose a primitive isotropic vector $e$ and, by
unimodularity, $f$ with $B(e,f)=1$.
They form a basis.

In the even case replace $f$ by $f-B(f,f)e/2$,
obtaining the hyperbolic plane.
In the odd case arrange $B(f,f)=1$ by adding an
integral multiple of $e$. The basis $f,e-f$ then
has Gram matrix $\operatorname{diag}(1,-1)$.

Connected Lorentz boosts act by
$(x,y)\mapsto(e^sx,e^{-s}y)$, giving
\eqref{eq:Et}--\eqref{eq:Or}.
A sign change of one physical momentum exchanges
$x,y$, yielding the dualities.
\end{proof}

\section{Classification of Neveu--Schwarz spectra}
\label{sec:spectra}

Combine identical theta functions in
\eqref{eq:normalform} using the fundamental ranges.

\begin{lemma}
\label{lem:coefficient}
For every lattice term $\Lambda\ne O_1$,
\[
 2c_\Lambda\in\ZZ_{\geq0}.
\]
The distinct lattice theta functions are linearly
independent in every finite linear relation.
\end{lemma}

\begin{proof}
For $O_r$, $r>1$, choose an odd prime $\ell$ and
the probe $(x,y)=(r,\ell/r)$.
Its norm $\ell$ excludes even lattices.

The parameters of odd lattices representing the
same folded point belong to
\[
 r,\quad r^{-1},\quad r/\ell,\quad\ell/r.
\]
A fixed finite set of competitors excludes only
finitely many primes.

For irrational $r$, two integral values of either
$(r\pm\ell/r)/2$ at distinct primes would imply
that $1/r$ is rational.

For $r=A/B>1$ in lowest terms, choose $\ell$
coprime to $A$. Then
\[
 (A^2\pm\ell B^2)/(2AB)\notin\ZZ.
\]
After excluding the exchanged or zero-coordinate
coincidences, the only representatives are the
probe and its negative.
Its irreducible multiplicity is $2c_{O_r}$.

For $E_t$, $t>\sqrt2$, use the probe
$(t,2\ell/t)$. Its norm is two modulo four,
impossible in an odd lattice.
The competing even parameters belong to
$2/t,t/\ell,2\ell/t$.

If $t=A/B$ is rational, integrality of a physical
momentum requires $A\mid2\ell$.
After excluding primes dividing $A$, the residual
possibility is $t=2$, where both probe momenta are
half-integral. For irrational $t$ the difference
argument applies. The multiplicity is $2c_{E_t}$.

For $E_{\sqrt2}$ use $(p_L,p_R)=(\sqrt2,0)$.
An even representation of this norm-two point
requires $mn=1$, and $p_R=0$ forces $t=\sqrt2$.
Its multiplicity is $2c_{E_{\sqrt2}}$.

Applying these probes to a finite linear relation
eliminates every lattice except $O_1$, whose
coefficient is detected at $(1,0)$.
\end{proof}

Put
\[
 n_L=\dim\cH_{\NS}^{(1/2,0)},\qquad
 n_R=\dim\cH_{\NS}^{(0,1/2)}.
\]

\begin{lemma}
\label{lem:fermionnumber}
One has
\begin{equation}
 \sum_\Lambda c_\Lambda=1,\qquad
 n_L=n_R=1+2c_{O_1}.
 \label{eq:fermionnumber}
\end{equation}
\end{lemma}

\begin{proof}
The constant coefficient of every theta function
is one. Vacuum uniqueness gives the first equality.

An integral unimodular lattice containing $(1,0)$
splits along this norm-one vector and is $O_1$.
Character inversion gives
$D_{1,0}=d_{1,0}+d_{0,0}=2c_{O_1}+1$.
The other chirality is identical.
\end{proof}

\subsection{The fermionless spectra}

Define
\begin{equation}
 \cS(\Lambda_1,\Lambda_2,\Lambda_3)
 =\frac12\left(\sum_{i=1}^3\Theta_{\Lambda_i}
 -\Theta_{O_1}\right).
 \label{eq:triple}
\end{equation}

\begin{theorem}
\label{thm:fermionless}
If $n_L=n_R=0$, then
$Z_3=\cP_3\cS(\Lambda_1,\Lambda_2,\Lambda_3)$
with one of the unordered triples
\begin{equation}
\begin{array}{c|ccc}
\text{Spectrum}&\Lambda_1&\Lambda_2&\Lambda_3\\ \hline
\ReSpec(t)&E_2&E_2&E_t\\
\RoSpec(r)&E_2&E_2&O_r\\
\Tet&E_2&O_3&O_3\\
\Octe&E_2&O_3&E_4\\
\Octo&E_2&O_3&O_2\\
\Ico&E_2&O_3&O_5
\end{array}
\label{eq:spectraltable}
\end{equation}
where $t\geq\sqrt2$ and $r>1$.
\end{theorem}

\begin{proof}
By \cref{lem:coefficient,lem:fermionnumber},
\[
 c_{O_1}=-\tfrac12,\qquad
 \sum_{\Lambda\ne O_1}c_\Lambda=\tfrac32.
\]
The remaining coefficients give three terms of
coefficient $1/2$, allowing repetitions.

Let $k_i$ be the least positive integer $j$ with
$(j,0)\in\Lambda_i$, or $\infty$ if none exists.
Each $k_i\geq2$.

Character inversion on the integral chiral axis gives
\begin{equation}
 D_{j,0}=1-j+\sum_{i=1}^3
 \left\lfloor\frac j{k_i}\right\rfloor.
 \label{eq:floor}
\end{equation}

Order $k_1\leq k_2\leq k_3$.
Positivity at $j=2,3$ gives $k_1=2$, $k_2\leq3$.
If $k_2=3$, positivity at $j=5$ implies $k_3\leq5$.

The possible shapes are
\[
 (2,2,k),\quad(2,3,3),\quad(2,3,4),\quad(2,3,5).
\]

Solving $x=y=k$ gives
\[
\begin{array}{c|cccc}
 k&2&3&4&5\\ \hline
 \Lambda&E_2&O_3&E_4\text{ or }O_2&O_5.
\end{array}
\]
Indeed, even lattices require $2mn=k^2$.
For $k=2$ the solutions give $E_2$ up to duality.
For $k=4$ they give $E_4,E_2$, of which the latter
already has a smaller integral chiral vector.

Odd lattices require $ab=k^2$ with the same parity.
For $k=2$ the only solution gives $O_1$.
For $k=3,5$ the possibilities are $O_1,O_k$.
For $k=4$ the pairs $(2,8),(4,4),(8,2)$ give
$O_2,O_1$ up to duality.
Remove $O_1$ by minimality.

For $(2,2,k)$ the third lattice is unrestricted
except for $O_1$. This gives \eqref{eq:spectraltable}.
\end{proof}

\subsection{Ramond ground states}

For an integral unimodular lattice $\Lambda$, choose
a characteristic vector $w_\Lambda$ with
\[
 B(w_\Lambda,\lambda)\equiv B(\lambda,\lambda)\pmod2.
\]
Unimodularity gives existence and uniqueness modulo
$2\Lambda$.

\begin{proposition}
\label{prop:Rshift}
The modular transformation from $Z_3$ to $Z_2$ sends
\[
 \cP_3\Theta_\Lambda
 \longmapsto\cP_2\Theta_{\Lambda+w_\Lambda/2}.
\]
\end{proposition}

\begin{proof}
The $T$ transformation inserts
$(-1)^{B(\lambda,\lambda)}
=e^{2\pi\ii B(w_\Lambda/2,\lambda)}$.
Fourier transformation translates the comb by
$w_\Lambda/2$. Apply Poisson summation.
\end{proof}

The characteristic coset contains the origin exactly
for even lattices. Since $\cP_2=2+o(1)$ at the cusp,
\begin{equation}
\begin{array}{c|cccccccc}
\text{Spectrum}&E_t&O_r&\ReSpec&\RoSpec&
\Tet&\Octe&\Octo&\Ico\\ \hline
N_{\Ram}^0&2&0&3&2&1&2&1&1
\end{array}
\label{eq:Rcounts}
\end{equation}

\section{Reconstruction from correlation functions}
\label{sec:rigidity}

\subsection{Traces with insertions}

\begin{lemma}[Trace reconstruction]
\label{lem:trace}
Let $M,N$ be positive-energy unitary representations,
possibly twisted by the same automorphism, of a
local sphere field algebra $\cA$.

Suppose that their joint energies are discrete with
finite multiplicities, their thermal traces converge,
and their inserted fields satisfy \eqref{eq:HS} and
the same radial adjoint formulas.

If their ordinary cylinder traces with arbitrary
finite-energy insertions agree in all strict
radial-ordering domains with common coordinate lifts,
then $M,N$ are unitarily equivalent by an
energy-preserving intertwiner.
\end{lemma}

\begin{proof}
Consider
\[
 \Tr\prod_{j=1}^k
 \left(e^{-t_jE+\ii\theta_jP}Y(a_j,1)\right),
 \qquad t_j>0.
\]
The successive propagation lengths and angular
displacements are independent cylinder coordinates.

Set $\delta=\frac14\min_jt_j$ and
$A_j=e^{-\delta E}Y(a_j,1)e^{-\delta E}$.
The absolute sum of the energy expansion is bounded by
\[
 \left(\prod_j\|A_j\|_{\mathrm{HS}}\right)
 \prod_j\Tr e^{-(t_j-2\delta)E}.
\]
This bound is locally uniform.

The zero-insertion trace determines the joint energy
multiplicities. Laplace uniqueness in the $t_j$
separates the successive total energies.
At fixed total energy there are only finitely many
momenta, so exponential-sum uniqueness in the
$\theta_j$ separates the joint energies.

Writing $P_\lambda$ for joint energy projections,
the two representations have identical values of
\begin{equation}
 \Tr\left(P_{\lambda_1}Y(a_1,1)
 P_{\lambda_2}Y(a_2,1)\cdots
 P_{\lambda_k}Y(a_k,1)P_{\lambda_1}\right)
 \label{eq:matrixtrace}
\end{equation}
for every ordered list of joint energies.

Choose finitely many energy spaces and field matrices,
including their adjoints and energy projections.
Radial conjugation and \eqref{eq:matrixtrace} give
equality of traces of all words in these matrices.

For the resulting representations $\pi_M,\pi_N$
of the free unital $*$-algebra,
\[
 \|\pi_M(w)\|_{\mathrm{HS}}^2
 =\Tr\pi_M(w^*w)
 =\Tr\pi_N(w^*w)
 =\|\pi_N(w)\|_{\mathrm{HS}}^2.
\]
Their kernels agree.

The common finite-dimensional quotient is a direct
sum of matrix algebras. The trace determines the
multiplicity of each simple representation.
Hence there is a simultaneous unitary intertwiner
preserving the included energy projections.

Choose preliminary identifications of corresponding
energy spaces and form the compact product
\[
 \cK=\prod_\lambda U(\dim M_\lambda).
\]
Each projected intertwining equation defines a closed
subset. The finite-dimensional argument gives the
finite intersection property.

Compactness supplies a simultaneous unitary
$U=\bigoplus_\lambda U_\lambda$.
Covariance and continuation recover the full
field action.
\end{proof}

\subsection{Extension rigidity}

\begin{lemma}
\label{lem:irreducible}
Suppose a unitary local sphere algebra with unique
vacuum has an orthogonal PCT-stable decomposition
$\cX=\cA\oplus M$ satisfying
\[
 \cA\cA\subseteq\cA,\qquad
 \cA M\subseteq M,\qquad MM\subseteq\cA.
\]
If $\cA$ contains both stress tensors, a nonzero
$M$ is irreducible as a unitary $\cA$-representation.
\end{lemma}

\begin{proof}
Suppose $M=M_1\oplus M_2$ is a nontrivial invariant
orthogonal decomposition. Choose nonzero finite-energy
vectors $x\in M_1$, $y\in M_2$ of lowest total
energy in their respective subspaces.

For $a\in\cA$,
$\langle x,Y(a,z,\bar z)y\rangle=0$.
Three-point covariance and radial conjugation imply
that $Y(x^\dagger,z,\bar z)y$ pairs trivially with
$\cA$. Its output lies in $\cA$ and hence vanishes.

The four-point function
\[
 \langle y^\dagger(\infty)y(1)x^\dagger(z,\bar z)x(0)\rangle
\]
has a nonzero vacuum contribution at $z\to0$
proportional to $\|x\|^2\|y\|^2$.
Its channel at $z\to1$ vanishes by the mixed OPE,
contradicting crossing.
\end{proof}

\begin{lemma}[Extension rigidity]
\label{lem:extension}
For two extensions $\cA\oplus M$, $\cA\oplus M'$
as in \cref{lem:irreducible}, a unitary equivalence
of the $\cA$-representations extends, after a constant
rephasing, to an isomorphism of the sphere algebras.
\end{lemma}

\begin{proof}
For a unitary intertwiner $U$, the map
$\Theta'U\Theta^{-1}$ is another unitary intertwiner.
Irreducibility makes it $\lambda U$, $|\lambda|=1$.
Rephase $U$ to intertwine the conjugations.

The invariant pairings are then identified.
Three-point covariance determines every matrix
element of the $M\times M$ product against $\cA$
from the $\cA$-action and the invariant pairing.
Nondegeneracy determines the product.
\end{proof}

\subsection{Bosonization and Ramond reconstruction}

Use the bosonization convention
\begin{equation}
 \cH_{\cB}=\cH_{\NS}^+\oplus\cH_{\Ram}^+,
 \qquad Q|_{\cH_{\NS}^+}=1,\quad
 Q|_{\cH_{\Ram}^+}=-1.
 \label{eq:bosonization}
\end{equation}
Here $Q$ is the quantum $\ZZ_2$ symmetry.
The amplitudes are
\begin{align}
 Z_{\cB}&=\tfrac12(Z_3+Z_4+Z_2+I),
 \label{eq:Bpartition}\\
 Z_{\cB}^{Q}&=\tfrac12(Z_3+Z_4-Z_2-I).
 \label{eq:Btwining}
\end{align}

Bosonization is the normalized finite spin-structure
sum \cite{KTT,GK,FTZ}. On a connected genus-$g$
surface it is
\[
 2^{-g}\sum_{\rho\in\operatorname{Spin}(\Sigma)}
 Z_{\cX}(\Sigma,\rho).
\]
The two boundary lift identifications give the
parity projections. The quantum-twisted state space
is $\cH_{\NS}^-\oplus\cH_{\Ram}^-$.

\begin{lemma}
\label{lem:Rirreducible}
The Ramond space is graded-irreducible as a twisted
representation of the NS sphere algebra.
\end{lemma}

\begin{proof}
Put $\cA=\cH_{\NS}^+$.
The Ramond sector is nonzero by modular covariance.
Both parity subspaces occur since
\[
 \{G_n,G_{-n}\}=2L_0+\frac c3(n^2-\tfrac14)
\]
is strictly positive for sufficiently large $n$.

The bosonization has unique vacuum by the Ramond
weight bounds. Apply \cref{lem:irreducible} to
$\cA\oplus\cH_{\Ram}^+$.
The bosonization of the Arf stack gives the same
result for $\cH_{\Ram}^-$.

A graded invariant subspace is a sum of invariant
subspaces in these two irreducible components.
Odd modes connect them, proving the assertion.
\end{proof}

\begin{lemma}
\label{lem:Rpairing}
Two even nondegenerate invariant Ramond pairings
on a graded-irreducible unitary twisted representation
with finite joint energy multiplicities, compatible
with the same scalar product, differ by a phase.
\end{lemma}

\begin{proof}
Their ratio is an even energy-preserving endomorphism
$A$ commuting with all projected field matrices
on the finite-energy space.

Choose an eigenvalue $\lambda$ on a nonzero energy
space. The kernel of $A-\lambda\one$ is graded
invariant. Its closure is the full representation,
and its intersection with each finite-dimensional
energy space is closed. Thus $A=\lambda\one$.

Compatibility with the Hilbert scalar product makes
both conjugations antiunitary, so $|\lambda|=1$.
\end{proof}

\begin{theorem}[Ramond rigidity]
\label{thm:Ramondrigidity}
Two compact unitary spin SCFTs with isomorphic NS
sphere algebras and the same specified superconformal
structures are isomorphic up to Arf stacking.
\end{theorem}

\begin{proof}
Identify the NS sphere algebras.
Sewing determines their NS inserted torus traces,
including temporal parity insertion.

Choose a simply connected coordinate chart of tori
with ordered parametrized NS punctures and specified
local spin lifts. The modular map
\[
 (\tau,z_1,\ldots,z_k)\mapsto
 (-1/\tau,z_1/\tau,\ldots,z_k/\tau)
\]
exchanges the parity-inserted traces with ordinary
Ramond traces.

Transport all spin coordinates by the same lift
in both theories. The common Virasoro actions
determine the coordinate operators.
Changing a lift at an insertion acts by its parity.
Mapping-class covariance and continuation identify
all ordinary inserted Ramond traces.

The hypotheses of \cref{lem:trace} hold by thermal
convergence, radial conjugation and the sewing bound
\eqref{eq:HS} in the Ramond sector.
Obtain an ungraded unitary intertwiner $U$.

For the Ramond parity operators $P_F,P_F'$, both
$U$ and $P_F'UP_F$ are ordinary intertwiners.
Their homogeneous parts
\[
 U_\pm=\tfrac12(U\pm P_F'UP_F)
\]
are respectively even and odd.
At least one is nonzero.

Its kernel and range closure are graded invariant,
so \cref{lem:Rirreducible} gives trivial kernel and
dense range. Polar decomposition supplies a
homogeneous unitary intertwiner.

The Arf theory has an even NS line and an odd
Ramond line. Placing its factor on the right
reverses the Ramond grading while preserving the
underlying NS action. Thus take the intertwiner
to be even.

By \cref{lem:Rpairing}, a constant rephasing
identifies the Ramond pairings. Three-point
covariance determines the Ramond--Ramond OPE from
these pairings and the twisted NS action.

A spin pair of pants has zero or two nonbounding
boundary components. Every three-point tensor is
now identified, including its spin lift data.
Sewing proves equality of all amplitudes.
\end{proof}

\section{The free-superfield theories}
\label{sec:free}

\subsection{Free-field reconstruction}

\begin{lemma}
\label{lem:freefield}
For a normalized Hermitian left chiral field $\psi$
of weight $1/2$, put $J=G_{-1/2}\psi$. Then
\begin{gather}
 \psi(z)\psi(0)\sim z^{-1},\qquad
 J(z)\psi(0)\sim0,\qquad J(z)J(0)\sim z^{-2},
 \label{eq:freeOPE}\\
 T=\tfrac12:JJ:-\tfrac12:\psi\partial\psi:,
 \qquad G=:\psi J:.
 \label{eq:freestress}
\end{gather}
\end{lemma}

\begin{proof}
Locality, the weight bound and vacuum uniqueness
fix the singular $\psi\psi$ product.

The vacuum multiple $G_{1/2}\psi$ vanishes because
$G_{-1/2}\id=0$. Thus $\psi$ is superprimary and
$\|J\|^2=2h_\psi=1$.

Applying $G_{-1/2}$ to the singular product gives
$J(z)\psi(0)-\psi(z)J(0)\sim0$.
Skew symmetry reverses the only possible simple
pole, so it vanishes.

The current has no simple self-pole and its norm
fixes the double pole.

The commuting Heisenberg and Majorana stress tensors
have total central charge $3/2$. The orthogonal
coset stress tensor has zero norm.
Finally $:\psi J:$ and $G$ have norm one and inner
product $\langle J,G_{-1/2}\psi\rangle=1$.
\end{proof}

\begin{theorem}
\label{thm:freeNS}
A compact NS sphere theory satisfying the NS
spectral identities of \cref{sec:growth} and
containing chiral fermions on both sides has the
free-superfield lattice algebra of precisely one
fundamental lattice $E_t$ or $O_r$.
\end{theorem}

\begin{proof}
Choose one normalized chiral fermion on each side.
Removing the Heisenberg and Majorana oscillators
gives multiplicity spaces $M_\lambda$ for charges
$\lambda=(p_L,p_R)$.

By \cref{lem:freefield}, the oscillator ground
weights are $(p_L^2/2,p_R^2/2)$ and $M_0=\CC$.

Heisenberg Ward identities determine the oscillator
products. Normalize the charge intertwiners by their
ground coefficient. Commuting their creation and
annihilation exponentials gives the scalar prefactor
\[
 z^{p_L(\lambda)p_L(\mu)}
 \bar z^{p_R(\lambda)p_R(\mu)}
\]
and identifies the product and iterate on the
positive radial branch \cite[Section 4.2]{EL}.
The remaining multiplication
$M_\lambda\otimes M_\mu\to M_{\lambda+\mu}$
is associative.

For $0\ne u\in M_\lambda$, its conjugate
$u^\dagger\in M_{-\lambda}$ has nonzero vacuum
product $u^\dagger u$. Since
$u^\dagger(uv)=(u^\dagger u)v$, multiplication by
$u$ is injective and occupied charges are closed
under addition.

Applying the conjugate injection to $M_\lambda$
gives $\dim M_\lambda=1$.

The charges form a discrete subgroup $\Lambda$
by compactness. Monodromy gives
$B(\lambda,\mu)\in\ZZ$.

For rank $k$, the charge heat trace has asymptotic
$t^{-k/2}/\covol\Lambda$ as $t\downarrow0$.
Equation \eqref{eq:ThetaS} gives $t^{-1}$.
Thus $\Lambda$ has rank two and covolume one.

The ground-state OPE is
\begin{equation}
 V_\lambda(z,\bar z)V_\mu(0)\sim
 \epsilon(\lambda,\mu)
 z^{p_L(\lambda)p_L(\mu)}
 \bar z^{p_R(\lambda)p_R(\mu)}
 V_{\lambda+\mu}(0).
 \label{eq:latticeOPE}
\end{equation}
Associativity gives the cocycle identity.
For unit ground states, the radial adjoint and
vacuum channel give $L_\lambda^\dagger L_\lambda=\one$
on the reduced charge algebra. Thus $\epsilon$ is
phase-valued.

Graded locality fixes
\[
 \frac{\epsilon(\lambda,\mu)}{\epsilon(\mu,\lambda)}
 =(-1)^{B(\lambda,\mu)+F_\lambda F_\mu},
 \qquad F_\lambda=B(\lambda,\lambda)\pmod2.
\]
The ratio of two such cocycles is symmetric.
Its abelian extension of $\ZZ^2$ splits by lifts
of a basis, so the ratio is a coboundary.
Apply \cref{lem:lattices}.
\end{proof}

\subsection{Free fields and finite gauge sums}

The compact boson of parameter $t>0$ has target
$\RR/(2\pi t\ZZ)$ and action
\begin{equation}
 S(X)=\frac1{8\pi}\int_\Sigma|dX|^2.
 \label{eq:Gaussianbosonaction}
\end{equation}
The allowed background transformations are inversion
and half-period translation.

We also use $d$ nonchiral Majorana fields coupled
to flat real orthogonal bundles of finite holonomy.

The Gaussian construction of
\cref{thm:Gaussiansewing} gives their Hilbert spaces,
collared tensors, invariant pairings and sewing maps.
The untwisted boson charges are
\begin{equation}
 p_L=\frac nt+\frac{tm}2,\qquad
 p_R=\frac{tm}2-\frac nt,\qquad m,n\in\ZZ.
 \label{eq:circlecharges}
\end{equation}

\begin{lemma}[Finite gauging]
\label{lem:gauging}
A unitary sewing theory coupled naturally to flat
bundles of a finite group $G$, possibly tensored
with a unitary invertible background theory, has
a normalized gauge sum.

On a closed connected surface its amplitude is
\begin{equation}
 |G|^{\chi(\Sigma)/2}
 \sum_{[A]}\frac{Z(\Sigma;A)}{|\Aut(A)|}.
 \label{eq:normalizedgauging}
\end{equation}
Its circle space is the direct sum of
centralizer-invariant twisted sectors, including
the background lines.
\end{lemma}

\begin{proof}
A boundary bundle represented by $g$ has automorphism
group $C_G(g)$. Summation over identifications gives
the orthogonal projection
\[
 |C_G(g)|^{-1}\sum_{h\in C_G(g)}U_h.
\]
The groupoid scalar product is
$\sum_{[g]}|C_G(g)|^{-1}\langle u_g,v_g\rangle$.
Rescaling the components by $|C_G(g)|^{-1/2}$
identifies it with an ordinary Hilbert direct sum.

Gluing bundles consists of choosing restrictions
and an identification on each seam. Summing these
identifications gives the preceding projection
with inverse-automorphism weights.

The Euler factor is multiplicative under circle
sewing and gives the normalized sphere amplitude
when the background vacuum is invariant.
Reflection takes the adjoint projections.
The convergence and covariance identities follow
by finite summation.
\end{proof}

\subsection{Construction of the two families}

Let $\cC(E_t)$ denote the compact boson and $\Maj$
the nonchiral Majorana theory. Define
\begin{equation}
 \Ce(t)=\cC(E_t)\otimes\Maj.
 \label{eq:Ce}
\end{equation}

For a spin structure $\rho$ and flat $\ZZ_2$ field $a$
write
\begin{equation}
 q_\rho(a)=\Arf(\rho+a)+\Arf(\rho)\pmod2.
 \label{eq:quadraticrefinement}
\end{equation}
The corresponding invertible background theory is
denoted $\cQ_\rho(a)$. The quadratic refinement obeys
\begin{equation}
 q_\rho(a+b)=q_\rho(a)+q_\rho(b)+\int_\Sigma a\smile b.
 \label{eq:quadraticidentity}
\end{equation}

Use fermionization by the normalized gauge sum
weighted by $\cQ_\rho(a)$ \cite{KTT,GK,FTZ}.
For the half-period translation $s$ put
\begin{equation}
 \cD(r)=\operatorname{Ferm}_s(\cC(E_{2r})),
 \qquad\Co(r)=\cD(r)\otimes\Maj.
 \label{eq:Co}
\end{equation}
The specified supercurrents are $G=:\psi J:$ and
the right-moving counterpart.

\begin{lemma}
\label{lem:oddconstruction}
The NS charge lattice of $\cD(r)$ is $O_r$.
At $r=1$ the NS algebra of $\Co(1)$ is that of
three nonchiral Majoranas.
\end{lemma}

\begin{proof}
For spatial and temporal holonomies $a,b\in\ZZ_2$
the twisted charges satisfy
\[
 x=2r(m+a/2),\qquad y=n/r,
\]
and the temporal insertion is $(-1)^{bn}$.
The NS quadratic factor is $(-1)^{ab}$.
Summing over $b$ gives $n\equiv a\pmod2$,
hence $O_r$.

At $r=1$ the physical lattice is $\ZZ^{1,1}$.
The two chiral charge fields of momenta $\pm1$
give a complex fermion in each chirality.
The spectator supplies the third Majorana.
\end{proof}

At this point one may choose
\[
 J=\ii\psi^1\psi^2,\qquad G=\ii\psi^1\psi^2\psi^3.
\]
Changing $r$ acts by the Lorentz boost
$(x,y)\mapsto(rx,y/r)$, the abelian current-current
deformation \cite{FR}.

\subsection{Majorana parity reversal}

\begin{lemma}
\label{lem:MajArf}
There is a unitary spin sewing isomorphism
$\Maj\cong\Maj\otimes\Arf$ changing the sign of
the left Majorana and fixing the right Majorana
in the NS sector.

For a parity background $a$ it gives
\[
 \Maj(\rho+a)\cong\Maj(\rho+a)\otimes\Arf(\rho+a).
\]
\end{lemma}

\begin{proof}
On the Ramond ground space the zero modes obey
\[
 \psi_0^2=\bar\psi_0^2=\tfrac12,\qquad
 \{\psi_0,\bar\psi_0\}=0.
\]
The odd unitary $\sqrt2\,\bar\psi_0$ conjugates
$\psi_0$ to $-\psi_0$ and fixes $\bar\psi_0$.

Extend it by
\[
 U\psi_{-n}=-\psi_{-n}U,\qquad
 U\bar\psi_{-n}=\bar\psi_{-n}U,\qquad n>0.
\]
The Clifford relations give an odd unitary
implementing the NS sign transformation.

Tensoring the target with the odd Arf Ramond line
makes the map even. The Ramond Clifford representation
is graded irreducible. By \cref{lem:Rpairing} choose
a phase identifying its pairings.

The NS action determines the two-Ramond three-point
functions and sewing proves the isomorphism.
Pullback along $\rho\mapsto\rho+a$ gives the
background identity.
\end{proof}

\begin{theorem}
\label{thm:fullfree}
Every SCFT with $n_L>0$ or $n_R>0$ is isomorphic
to exactly one of $\Ce(t)$, $t\geq\sqrt2$, or
$\Co(r)$, $r\geq1$.
Both families are Arf self-equivalent and have
index zero.
\end{theorem}

\begin{proof}
The chiral fermion multiplicities coincide by
\cref{lem:fermionnumber}.
Apply \cref{thm:freeNS} and the constructions
\eqref{eq:Ce}--\eqref{eq:Co}.

The spectator isomorphism of \cref{lem:MajArf}
changes only the left supercurrent sign.
Apply \cref{thm:Ramondrigidity}.

The spectator zero mode is odd and invertible,
so $I=0$.
Separation follows from \cref{lem:coefficient}.
\end{proof}

In particular $\Co(1)\cong\cF_3$, the spin theory
of three Majoranas.

\section{The degenerate chiral algebra}
\label{sec:chiral}

Let $U$ be the chiral three-Majorana superalgebra,
with rotation group $K=SO(3)$.
Write $V_n$ for the spin-$n$ representation of
dimension $d_n=2n+1$ and
$D_n=\Pi^n\cS_{2n+1,1}$ for the degenerate
super-Virasoro module of weight $h_n=n^2/2$.

The concrete braided tensor embedding
\cite[Theorems 3.15--3.16]{CMOHY} is
\begin{equation}
 \Phi:\Rep K\longrightarrow\cO^{\fin}_{3/2},
 \qquad\Phi(W)=(W\otimes U)^K.
 \label{eq:Phi}
\end{equation}
It satisfies
\begin{align}
 \Phi(V_n)&\cong D_n,\qquad
 U\cong\bigoplus_{n\geq0}V_n\otimes D_n,\\
 D_m\boxtimes D_n&\cong
 \bigoplus_{k=|m-n|}^{m+n}D_k.
 \label{eq:degfusion}
\end{align}

For the maximal left chiral superalgebra $\cV$, put
\[
 \cV_{\mathrm{deg}}=\bigoplus_{n\geq0}M_n\otimes D_n.
\]

\begin{lemma}
\label{lem:degclosed}
The space $\cV_{\mathrm{deg}}$ is a PCT-stable
chiral subalgebra containing the specified
super-Virasoro algebra.
\end{lemma}

\begin{proof}
By \cref{lem:formalization} the chiral products give
intertwining operators. The image of an intertwining
operator with two $C_1$-cofinite inputs is
$C_1$-cofinite \cite[Proposition 2.22]{CMOHY}.
The tensor-product property and \eqref{eq:degfusion}
allow only degenerate outputs.
PCT preserves the isotypic components, and $D_0$
contains the specified generators.
\end{proof}

\subsection{Real tensor transport}

For a representation $W$, let $c_W:W\to\overline W$
be canonical conjugation. Conjugate modules over
$S=U^K$ are defined by
\[
 Y_{\overline D}(a,z)c_Dx
 =c_DY_D(\Theta_Sa,\bar z)x.
\]

\begin{lemma}
\label{lem:realPhi}
The linear maps
\[
 R_W:\overline{\Phi(W)}\longrightarrow\Phi(\overline W),
 \qquad R_Wc_{\Phi(W)}=(c_W\otimes\Theta_U)|_{\Phi(W)}
\]
are natural and compatible with the tensor
constraints $J_{W_1,W_2}$ of $\Phi$.
\end{lemma}

\begin{proof}
The PCT conjugation of $U$ commutes with rotations.
Thus the maps are well-defined $S$-module
isomorphisms. Naturality is
$R_{W'}\overline{\Phi(f)}=\Phi(\bar f)R_W$.

The intertwiner $\cJ_{W_1,W_2}$ defining the tensor
constraint is induced by restricting
\[
 (w_1\otimes u_1,w_2\otimes u_2)
 \longmapsto w_1\otimes w_2\otimes Y_U(u_1,z)u_2
\]
to invariants. PCT compatibility of $Y_U$ gives
\begin{align*}
 &R_{W_1\otimes W_2}c_{\Phi(W_1\otimes W_2)}
 \cJ_{W_1,W_2}(x,z)y\\
 &\quad=\cJ_{\overline W_1,\overline W_2}
 (R_{W_1}c_{\Phi(W_1)}x,\bar z)
 R_{W_2}c_{\Phi(W_2)}y.
\end{align*}
Taking representing morphisms proves tensor
compatibility. The vacuum gives the unit identity.
\end{proof}

\begin{proposition}
\label{prop:positive}
The chiral multiplication transports to a commutative
associative unital $K$-algebra
\[
 A=\bigoplus_{n\geq0}M_n\otimes V_n
\]
with a $K$-equivariant involution $*$ and invariant
vacuum projection $\omega$ satisfying
\[
 \omega(a^*a)>0\qquad(a\ne0).
\]
\end{proposition}

\begin{proof}
Spin-statistics makes the multiplicity spaces purely
even. Put $A_n=M_n\otimes V_n$.

The notation $\Phi(A)$ denotes the algebraic direct
sum $\bigoplus_n\Phi(A_n)$.
All tensor constraints and transported morphisms
are interpreted componentwise on finite inputs.
These have finite fusion outputs by
\eqref{eq:degfusion}.

Full faithfulness gives a unique equivariant map
\[
 m_{r,s}:A_r\otimes A_s\longrightarrow
 \bigoplus_{k=|r-s|}^{r+s}A_k
\]
whose image composed with the tensor constraint
represents the chiral product.
Associativity and braided commutativity transport
to ordinary associativity and commutativity.
The vacuum gives $A_0=\CC\id$.

Choose the invariant real structure $j_n$ on $V_n$
and an orthonormal real basis $e_i$.
In the lowest spin-$n$ subspace of $U$ choose the
corresponding orthonormal PCT-real rotation basis
$u_i$. Then
\[
 t_n=d_n^{-1/2}\sum_i e_i\otimes u_i
\]
is a unit highest vector of $\Phi(V_n)$.

Choose scalar products on $M_n$ so that
\[
 \iota:\bigoplus_nM_n\otimes\Phi(V_n)
 \longrightarrow\cV_{\mathrm{deg}}
\]
is unitary.
PCT determines antiunitary involutions $\kappa_n$
by
\[
 \Theta_{\cV}\iota(m\otimes t_n)
 =\iota(\kappa_nm\otimes t_n).
\]
The highest-vector identity determines the
conjugation on all descendants.

Set
\[
 (m\otimes v)^*=\kappa_nm\otimes j_nv,
 \qquad r:\overline A\to A,\quad r(c_Aa)=a^*.
\]
The linearized conjugation on $\Phi(A)$ is
$\Phi(r)R_A$.
By \cref{lem:realPhi} and PCT compatibility,
\[
 \Phi(r\circ\overline m)J_{\overline A,\overline A}
 =
 \Phi(m\circ(r\otimes r))J_{\overline A,\overline A}
\]
on every finite input.
Cancelling the tensor constraints and using
faithfulness gives $(ab)^*=a^*b^*$.

Put $b_n(v,w)=\langle j_nv,w\rangle$.
By Schur's lemma,
\[
 \omega((m\otimes v)(m'\otimes w))
 =\beta_n(m,m')b_n(v,w)
\]
on equal isotypes and zero between unequal ones.

For equal-weight primaries let $C(u,v)$ be their
vacuum coefficient. In the convention of
\cite[Section 3]{CGH},
\[
 C(\Theta u,v)=s(h)\langle u,v\rangle,
 \qquad s(h)=(-1)^{2h^2+h}.
\]
Use that convention in both algebras.

The concrete tensor constraint gives
\begin{align*}
 &C_{\cV}(\iota(m\otimes t_n),\iota(m'\otimes t_n))\\
 &\quad=\frac{\beta_n(m,m')}{d_n}
 \sum_{i,j}b_n(e_i,e_j)C_U(u_i,u_j)\\
 &\quad=s(h_n)\beta_n(m,m').
\end{align*}
Applying PCT to the first entry gives
$\beta_n(\kappa_nm,m')=\langle m,m'\rangle$.
Consequently
\[
 \omega((m\otimes v)^*(m'\otimes w))
 =\langle m,m'\rangle\langle v,w\rangle.
\]
Orthogonality yields
\begin{equation}
 \omega(a^*a)=\sum_n\|a_n\|^2.
 \label{eq:transportednorm}
\end{equation}
\end{proof}

\subsection{Compact homogeneous spaces}

\begin{lemma}
\label{lem:compactalgebra}
Let a compact group $K$ act locally finitely and
continuously by $*$-automorphisms on a commutative
unital $*$-algebra $A$ with finite isotypic
multiplicities and $A^K=\CC\id$.
If the invariant projection satisfies
$\omega(a^*a)>0$ for $a\ne0$, then
\[
 A\cong\Fun_{\fin}(K/H)
\]
for a closed subgroup $H\subseteq K$.
\end{lemma}

\begin{proof}
Use $\langle a,b\rangle=\omega(a^*b)$.
For an orthonormal basis $a_1,\ldots,a_m$ of a
finite-dimensional invariant subspace, invariance
gives $\sum_i a_i^*a_i=m\id$.
Hence $\sum_i\|a_ib\|^2=m\|b\|^2$.

Every multiplication operator is bounded, with
adjoint multiplication by the conjugate element.
The faithful regular representation has commutative
unital $C^*$-closure $C(X)$.

The action extends continuously and averaging gives
$C(X)^K=\CC$. Invariant continuous functions separate
distinct compact-group orbits, so $X=K/H$.

Continuous isotypic projection of the dense
subalgebra $A$ gives the full isotypic components
because each is finite-dimensional.
\end{proof}

\begin{theorem}
\label{thm:chiral}
For a closed subgroup $H\subseteq SO(3)$,
\[
 \cV_{\mathrm{deg}}\cong U^H,\qquad
 \dim M_n=\dim V_n^H.
\]
The isomorphism is unitary and preserves the
specified super-Virasoro algebra.
\end{theorem}

\begin{proof}
Apply \cref{prop:positive,lem:compactalgebra}.
Peter--Weyl decomposition gives
\[
 A=\Fun_{\fin}(K/H)
 \cong\bigoplus_nV_n\otimes(V_n^*)^H.
\]
Evaluation at $H$ identifies invariant $U$-valued
representative functions with $U^H$.
The inverse sends $u$ to $kH\mapsto ku$.

The transported vertex operation is pointwise
application of $Y_U$ and evaluation preserves PCT.
The invariant functional is normalized integration,
and
\[
 \int_{K/H}\langle f(kH),g(kH)\rangle\dd(kH)
 =\langle f(H),g(H)\rangle.
\]
Together with \eqref{eq:transportednorm} this gives
unitarity. Evaluation fixes the trivial isotype.
\end{proof}

\subsection{Determination of the rotation group}

The spin-$n$ character on a rotation of angle
$\theta$ is $1+2\sum_{j=1}^n\cos(j\theta)$.
Averaging gives
\begin{equation}
\begin{array}{c|l}
H&\dim V_n^H\\ \hline
O(2)&(1+(-1)^n)/2\\
D_k&(1+(-1)^n)/2+\lfloor n/k\rfloor\\
A_4&1-n+\lfloor n/2\rfloor+2\lfloor n/3\rfloor\\
S_4&1-n+\lfloor n/2\rfloor+\lfloor n/3\rfloor+
\lfloor n/4\rfloor\\
A_5&1-n+\lfloor n/2\rfloor+\lfloor n/3\rfloor+
\lfloor n/5\rfloor
\end{array}
\label{eq:invariants}
\end{equation}
where $D_k$ has order $2k$ and $O(2)$ denotes
the axial normalizer in $SO(3)$.

For $D_k$ the axial subgroup retains magnetic weights
divisible by $k$ and a transverse half-turn pairs
opposite weights. The polyhedral rotation
multiplicities are
\begin{align*}
 A_4:&\ (0,\pi,2\pi/3):(1,3,8),\\
 S_4:&\ (0,\pi,2\pi/3,\pi/2):(1,9,8,6),\\
 A_5:&\ (0,\pi,2\pi/3,2\pi/5,4\pi/5):(1,15,20,12,12).
\end{align*}

\begin{corollary}
\label{cor:chiral}
For $\Tet,\Octe,\Octo,\Ico$ the maximal left and
right chiral superalgebras are respectively
$U^{A_4},U^{S_4},U^{S_4},U^{A_5}$.

For either reflection spectrum the chiral algebras
contain
\begin{equation}
 \cU=(\cF(1)\otimes M(1))^\gamma,\qquad
 \gamma(\psi,J)=(-\psi,-J),
 \label{eq:universal}
\end{equation}
where $\cF(1)$ is the Majorana superalgebra and
$M(1)$ the Heisenberg VOA.
The specified supercurrent is $:\psi J:$.
\end{corollary}

\begin{proof}
All exceptional chiral momenta are integral, so
the maximal chiral algebra is degenerate.
Equations \eqref{eq:floor}, \eqref{eq:invariants}
and the classification of closed rotation subgroups
identify the groups by \cref{thm:chiral}.

For a reflection triple $(E_2,E_2,\Lambda)$ the
multiplicities are
\[
 \dim M_n=(1+(-1)^n)/2+\lfloor n/k\rfloor,
\]
where $k$ is the least positive integral chiral
momentum of $\Lambda$ or $\infty$.

There are no spin-one invariants and there is a
nonzero invariant traceless quadratic form.
Two equal eigenvalues place the group in the axial
normalizer. Three distinct eigenvalues place it in
a Klein four subgroup.
The multiplicities give $O(2)$ or $D_k$.
Thus $U^{O(2)}\subseteq U^H$.

The neutral algebra of the complex fermion formed
by $\psi^1,\psi^2$ is the Heisenberg algebra with
$J=\ii\psi^1\psi^2$. The transverse half-turn acts
by $\gamma$, and the cubic supercurrent becomes
$:\psi J:$.
\end{proof}

\section{Reflection reconstruction}
\label{sec:reflection}

\subsection{The Ising decomposition}

Let $\cX$ be a compact unitary spin SCFT with
a reflection spectrum.
By \cref{cor:chiral} its left chiral algebra contains
commuting conformal vectors
\[
 T_{\Is}=-\tfrac12:\psi\partial\psi:,\qquad
 T_C=\tfrac12:JJ:,\qquad T=T_{\Is}+T_C.
\]
Write
\[
 I_0=L(1/2,0),\quad I_1=L(1/2,1/2),\quad
 I_\sigma=L(1/2,1/16).
\]

The Ising VOA is rational, $C_2$-cofinite and of
CFT type \cite[Example 4.20]{DJX}.
It is regular by \cite[Theorem 4.5]{ABD}.
Its weak module on the NS finite-energy space
therefore decomposes algebraically into ordinary
irreducible Ising modules.

The Ising modes are closed under radial adjoints
and commute with the spectator Virasoro actions.
Orthogonal completion gives
\begin{equation}
 \cH_{\NS}=(I_0\otimes D_0)\oplus(I_1\otimes D_1)
 \oplus(I_\sigma\otimes D_\sigma).
 \label{eq:Isingdecomposition}
\end{equation}
In this section $D_i$ denote Ising multiplicity
spaces.

The fusion rules are
\[
 I_1^2=I_0,\qquad I_1I_\sigma=I_\sigma,\qquad
 I_\sigma^2=I_0\oplus I_1.
\]
Set
\[
 \cA_a=I_a\otimes D_a,\quad
 \cA=\cA_0\oplus\cA_1,\quad
 M=I_\sigma\otimes D_\sigma.
\]
Then $\cA_a\cA_b\subseteq\cA_{a+b}$,
$\cA M\subseteq M$ and $MM\subseteq\cA$.

The two relevant involutions are
\[
 Q_{\Is}|_{\cA}=1,\quad Q_{\Is}|_M=-1,\qquad
 \kappa|_{\cA_a}=(-1)^a.
\]
The first acts on $\cX_{\NS}$ and the second on
$\cA$. The supercurrents satisfy
$G\in\cA_1$, $\bar G\in\cA_0$.

\subsection{Compressed sewing}

Choose $v_0=\id$, $v_1=\psi$, $h_a=a/2$ and write
\[
 \jmath_ax=v_a\otimes x,\quad
 \Pi_a=\jmath_a\jmath_a^\dagger,\quad
 E_D=L_0^C+\bar L_0.
\]

The spectator Virasoro representation is unitary
with nonnegative lowest weights since a lowest vector
satisfies $2h_C\|w\|^2=\|L_{-1}^Cw\|^2$.
The lowest-weight decomposition follows by using
the total energy bound together with the commuting
Ising grading.

\begin{lemma}
\label{lem:compressedsewing}
Suppose spectator three-point products are obtained
by compressing the three-point tensors of $\cA$
to the lowest Ising lines and dividing by their
nonzero Ising coefficients.

For every finite sphere sewing tree and compact
strict sewing domain $K$, the absolute sum of the
spectator expansion is bounded by
\begin{equation}
 C_K\prod_e\Tr_{D_{a_e}}e^{-\delta_KE_D}
 \label{eq:spectatorbound}
\end{equation}
uniformly in all internal energy truncations.
\end{lemma}

\begin{proof}
The inclusions satisfy
\begin{equation}
\begin{gathered}
 L_0^{\cA}\jmath_a=\jmath_a(L_0^C+h_a),\qquad
 \bar L_0^{\cA}\jmath_a=\jmath_a\bar L_0,\\
 [\Pi_a,L_0^{\cA}]=[\Pi_a,\bar L_0^{\cA}]=0.
\end{gathered}
\label{eq:projectionenergy}
\end{equation}
In particular,
\[
 \Tr_{D_a}e^{-tE_D}
 \leq e^{th_a}\Tr_{\cA_a}e^{-tE_{\cA}}<\infty.
\]

Reserve positive propagation intervals on all edges.
The compressed vertex tensor is the restriction of
a collared $\cA$ tensor through three isometries,
multiplied by the inverse lowest-line Ising
coefficient, fixed collar factors and a Koszul sign.

The Ising coefficients are nonzero primary
three-point monomials and their coordinate factors
are bounded away from zero on compact strict charts.
Thus every compressed tensor has locally bounded
Hilbert norm.

Apply \cref{lem:collar} in the bases obtained from
the lowest-line inclusions.
This gives \eqref{eq:spectatorbound} and justifies
exchanges of projections, sums and matrix elements.

Finite-energy descendants follow by contour
extraction or the Ward identities and Cauchy
estimates on slightly larger strict charts.
\end{proof}

\subsection{Ising simple-current factorization}

\begin{theorem}
\label{thm:stripping}
The spectator space $D=D_0\oplus D_1$ carries a
unitary local sphere algebra of central charges
$(1,3/2)$.
The graded tensor product
\[
 \cY=\cF(1)\widehat\otimes D
\]
is an NS sphere theory with unique vacuum and
\[
 \cY^g=\cA,\qquad
 g=(-1)^{F_{\Is}}\otimes(-1)^{\deg_D},
 \qquad\deg_D|_{D_a}=a.
\]
\end{theorem}

\begin{proof}
Use the restrictions $\cI_{a,b}$ of the actual
Majorana vertex operator as Ising intertwiners.
For homogeneous $x\in D_a$ put
$p(x)=F_{\cA}(u\otimes x)-a\bmod2$.

We establish
\begin{equation}
\begin{split}
 &Y_{\cA}(u\otimes x;z,\bar z)(v\otimes y)\\
 &\qquad=(-1)^{p(x)b}\cI_{a,b}(u,z)v
 \otimes Y_D(x;z,\bar z)y
\end{split}
\label{eq:factorizedY}
\end{equation}
for $u\in I_a$, $v\in I_b$, $x\in D_a$, $y\in D_b$.

Pair the spectator output with a homogeneous vector
$w$ and multiply by
\[
 z^{h_x+h_y-h_w}\bar z^{\bar h_x+\bar h_y-\bar h_w},
\]
using spectator weights.
The Ising contour identities give the intertwining
Jacobi identity.

The spectator Ward identity
\[
 [L_0^C,Y_{\cA}(u\otimes x)]
 =h_xY_{\cA}(u\otimes x)
 +zY_{\cA}(u\otimes L_{-1}^Cx)
\]
accounts for the derivative of the extracted power.
Since $L_{-1}=L_{-1}^{\Is}+L_{-1}^C$, the remaining
derivative is the Ising derivative.
The right Ward identity removes antiholomorphic
dependence.

The intertwining space is one-dimensional.
The scalar coefficients for all spectator matrix
elements define $Y_D$ in \eqref{eq:factorizedY}.

The normalization
$\langle v_{a+b},\cI_{a,b}(v_a,z)v_b\rangle=z^{-ab}$
gives
\begin{equation}
 Y_D(x;z,\bar z)y
 =(-1)^{p(x)b}z^{ab}
 \jmath_{a+b}^\dagger
 Y_{\cA}(\jmath_ax;z,\bar z)\jmath_by.
 \label{eq:compression}
\end{equation}
On the block $D_b\to D_{a+b}$,
\begin{align*}
 &\|e^{-sE_D}Y_D(x,1)e^{-tE_D}\|_{\mathrm{HS}}\\
 &\quad\leq e^{sh_{a+b}+th_b}
 \|e^{-sE_{\cA}}Y_{\cA}(\jmath_ax,1)
 e^{-tE_{\cA}}\|_{\mathrm{HS}}.
\end{align*}

Apply \cref{lem:compressedsewing} to every finite
sphere sewing tree. This gives local normal
convergence of spectator products and iterates.

For ordered spectator insertions $x_i$ of total
degree zero, the intermediate Ising labels are
uniquely determined.
Using \eqref{eq:factorizedY} at every vertex and
absolute convergence, the full correlation function
factors as
\[
 (-1)^{\sum_{i<j}p(x_i)a_j}
 \cG_{\cF(1)}(u_1,\ldots,u_k)\,
 \cG_D(x_1,\ldots,x_k).
\]
The sign is independent of parenthesization.

For four lowest-line insertions the Majorana
correlator is not identically zero by its vacuum
or two-point channel.
Its two expansions are analytic continuations of
the same normalized Majorana function.

Associativity of $\cA$ identifies the spectator
functions wherever this factor is nonzero.
The identity theorem extends equality across its
zeros. At a zero, a finite derivative of the
Majorana block is nonzero; Ising translation
descendants realize that derivative without
changing the spectator vectors.

This proves crossing. Four-point moves generate
all reparenthesizations, with convergence controlled
by \cref{lem:compressedsewing}.

The spectator exchange sign has exponent
\[
 (a+p(x))(b+p(y))+ab+p(x)b+p(y)a
 =p(x)p(y)\pmod2.
\]
Spin-statistics follows from
\[
 (-1)^{p(x)}
 =(-1)^ae^{2\pi\ii(h_a+h_C(x)-\bar h(x))}
 =e^{2\pi\ii(h_C(x)-\bar h(x))}.
\]

The scalar products are inherited through $\jmath_a$.
Radial conjugation preserves the Ising lowest lines
and splits according to the commuting conformal
vectors.

Writing $(\jmath_ax)^\sharp=\jmath_ar_a(x)$ in
the Majorana radial convention, the adjoint of
\eqref{eq:compression} gives the relative sign
$(-1)^{p(x)b+p(x)(a+b)}=(-1)^{ap(x)}$.
Thus $x^{\sharp_D}=(-1)^{ap(x)}r_a(x)$ independently
of $b$. This gives reflection positivity.

The vacuum and creation identities follow by
Ising vacuum insertion.
The spectator stress tensors are $T_C,\bar T$.
The graded tensor product has the required central
charges and its invariant algebra is
\eqref{eq:factorizedY}.

A zero-energy vector in $D_1$ would give a chiral
fermion in $\cA_1$, excluded by the spectrum.
The $D_0$ vacuum is unique.

Compactness and thermal convergence follow from
\cref{lem:compressedsewing}.
The specified supercurrents retain their OPEs.
\end{proof}

\subsection{Branching covariance}

Let $\chi_0,\chi_1,\chi_\sigma$ be the Ising
characters. Define
\[
 B_i=\Tr_{D_i}q^{L_0^C-1/24}\bar q^{\bar L_0-1/16},
 \qquad Z_3=\sum_i\chi_iB_i.
\]
The Ising modular matrix is
\begin{equation}
 S_{\Is}=\frac12
 \begin{pmatrix}
 1&1&\sqrt2\\
 1&1&-\sqrt2\\
 \sqrt2&-\sqrt2&0
 \end{pmatrix}.
 \label{eq:IsingS}
\end{equation}

\begin{lemma}
\label{lem:branching}
For $\mathbf B=(B_0,B_1,B_\sigma)^t$,
\[
 \mathbf B|_S=S_{\Is}\mathbf B.
\]
The identity also holds with arbitrary insertions
from $\id\otimes D_0$, incorporating the spectator
coordinate transformation in the slash operation.
\end{lemma}

\begin{proof}
The Ising vacuum intertwiner identity gives
$Y_{\cX}(\id\otimes d)|_{I_i\otimes D_i}
=\one_{I_i}\otimes Y_i(d)$ in the ordinary Ising
module decomposition, with the induced spectator
action denoted by $Y_i$.

In flat coordinates insert $m=0,1,2$ copies of
$T_{\Is}$ at separated points in addition to
fixed spectator insertions $\mathbf d$.
Writing $\mathbf C^{(m)}$ for the Ising trace
vector, the full amplitude is
$\sum_iC_i^{(m)}B_i[\mathbf d]$.

Set $D_\tau=(2\pi\ii)^{-1}\partial_\tau$.
For $m=0$ the transformation is
$\boldsymbol\chi(-1/\tau)=S_{\Is}\boldsymbol\chi(\tau)$.

For $m=1$ the cylinder zero mode gives
$\mathbf C^{(1)}=(2\pi\ii)^2D_\tau\boldsymbol\chi$.
Differentiating the character transformation gives
the weight-two transformation with matrix $S_{\Is}$.

For $m=2$ apply the modular covariance theorem
\cite[Theorem 7.3]{Huang} to the geometrically
modified conformal vectors.
The Ising VOA satisfies its rationality and
$C_2$-cofiniteness hypotheses.

Both inserted modules are the vacuum module,
whose intertwiners preserve each simple module
and are multiples of the module action.
There is therefore a constant matrix $A$ with
\[
 \tau^{-4}\mathbf C^{(2)}
 (z_1/\tau,z_2/\tau;-1/\tau)
 =A\mathbf C^{(2)}(z_1,z_2;\tau).
\]
Taking the coefficient of $(z_1-z_2)^{-4}$ in
the stress-tensor OPE gives
\[
 A\boldsymbol\chi(\tau)
 =\boldsymbol\chi(-1/\tau)=S_{\Is}\boldsymbol\chi(\tau).
\]
The three characters are linearly independent,
so $A=S_{\Is}$.

Thus
\[
 \mathbf C^{(m)}(\mathbf z/\tau;-1/\tau)
 =\tau^{2m}S_{\Is}\mathbf C^{(m)}(\mathbf z;\tau)
\]
for all three values of $m$.

Spin mapping-class covariance of the full amplitudes
gives
\[
 \sum_i C_i^{(m)}
 \left((S_{\Is}^t\mathbf B[\mathbf d]|_S)_i
 -B_i[\mathbf d]\right)=0.
\]
Integrate the stress tensors along separated
horizontal circles. The resulting coefficient rows
are proportional to
\[
 (\chi_i)_i,\qquad(D_\tau\chi_i)_i,\qquad
 (D_\tau^2\chi_i)_i.
\]
Their determinant has leading coefficient the
Vandermonde determinant of the exponents
$-1/48,23/48,1/24$, which is nonzero.

The equations separate the components for generic
$\tau$. Continuation and $S_{\Is}^t=S_{\Is}^{-1}$
prove the assertion.
\end{proof}

\begin{corollary}
\label{cor:branching}
One has
\begin{align}
 (B_0+B_1)|_S&=B_0+B_1,\\
 B_\sigma[\mathbf d]
 &=2^{-1/2}(B_0[\mathbf d]-B_1[\mathbf d])|_S.
 \label{eq:Bsigma}
\end{align}
The NS amplitude of $\cY$ is invariant under
$S,T^2$, and $D_\sigma\ne0$.
\end{corollary}

\begin{proof}
The identities follow from \eqref{eq:IsingS}.
The amplitude of $\cY$ is
$(\chi_0+\chi_1)(B_0+B_1)$, giving $S$ invariance.
Its $T^2$ invariance follows from spin-statistics.
If $D_\sigma=0$, then $B_0=B_1$, contradicting
the vacuum multiplicities.
\end{proof}

\subsection{Uniqueness of the Ising extension}

\begin{theorem}
\label{thm:sigmaextension}
Let $\cA\oplus M$ and $\cA\oplus M'$ be the NS
sphere algebras of two compact unitary spin SCFTs
with the same marked Ising subalgebra, the same
$\cA_0\oplus\cA_1$ products and the branching
covariance of \cref{lem:branching}.

Then the two NS sphere algebras are isomorphic.
The restriction to $\cA$ can be chosen as the
identity or $\kappa$.
\end{theorem}

\begin{proof}
Equation \eqref{eq:Bsigma} identifies all spectator
traces on $D_\sigma,D_\sigma'$ with $D_0$ insertions.
The Ising vacuum intertwiner identifies the traces
on $M,M'$ of arbitrary products of $\cA_0$ fields.

For insertions in $\cA_{b_j}$ with $\sum_jb_j=0$
modulo two, fuse them inside a contractible disk.
The disk OPE has outputs in $\cA_0$.
The one-point traces of these outputs agree on
each external joint energy space by Boltzmann
uniqueness.

The common disk products and \cref{lem:collar}
therefore identify the thermal traces of all
even-total-degree products.
Continuation extends the identity to all strict
radial domains.

Let $M^\kappa$ have action $Y_M(\kappa a)$.
The inserted trace on $M\oplus M^\kappa$ is the
trace on $M$ multiplied by
$1+(-1)^{\sum_jb_j}$.
Thus all ordinary inserted traces agree on
$M\oplus M^\kappa$ and $M'\oplus M'^\kappa$.

The thermal, adjoint and Hilbert--Schmidt hypotheses
of \cref{lem:trace} follow by compression and
are preserved by $\kappa$. Hence
\[
 M\oplus M^\kappa\cong M'\oplus M'^\kappa.
\]
Irreducibility by \cref{lem:irreducible} gives
$M\cong M'$ or $M\cong M'^\kappa$.
Apply \cref{lem:extension} with the corresponding
identification of $\cA$.
\end{proof}

\subsection{The free mother theory}

\begin{proposition}
\label{prop:motherreflection}
The theory $\cY$ is a free-superfield lattice sphere
theory. Its involution $g$ is conjugate to
simultaneous charge inversion and sign reversal
of the neutral Majoranas.
\end{proposition}

\begin{proof}
The theory contains the left Majorana of $\cF(1)$.
By \cref{cor:branching}, its NS amplitude satisfies
the modular identities used in
\cref{sec:growth,sec:arithmetic,sec:spectra}.
Hence $n_L=n_R>0$ and \cref{thm:freeNS} applies.

Since $\cY^g=\cA$ has no chiral fermion, $g$ acts
by $-1$ on every chiral weight-$1/2$ vector.

The lattice $O_1$ gives three chiral Majoranas
whose weight-$3/2$ primary space is spanned by
their cubic product. The transformation $-\one$
reverses it, contradicting $g(G)=G$.

Thus there is exactly one neutral fermion on each
side. Since $J=G_{-1/2}\psi$ and similarly on
the right, the two currents change sign under $g$.
The charge action is inversion.

Two lifts of inversion with fixed oscillator action
differ by a character of $\Lambda$.
Every character of $\ZZ^2$ has a square root, so
charge rephasing conjugates the lifts.
\end{proof}

\subsection{Reference reflection theories}

For $\Ce(t)$ use simultaneous circle inversion and
sign reversal of the two Majoranas.
Let $\Refl^+(t)$ denote its positive-index orbifold
and $\Refl^-(t)=\Refl^+(t)\otimes\Arf$.

For $\Co(r)$ use charge conjugation on $\cD(r)$ and
sign reversal of the spectator Majorana.
Circle inversion commutes with the half-translation
in \eqref{eq:Co}. Denote this orbifold by $\SRef(r)$.

These constructions use
\cref{thm:Gaussiansewing,lem:gauging}.
The nontrivial reflection twist has positive
ground weights, so the vacuum is unique.

\begin{lemma}
\label{lem:reflectiontrace}
The reflection NS amplitude is
\begin{equation}
 Z_{\mathrm{ref},3}(\Lambda)
 =\frac{\cP_3}{2}
 (\Theta_\Lambda+|\vartheta_4|^2+|\vartheta_2|^2).
 \label{eq:reflectiontrace}
\end{equation}
The quantum-twined amplitude reverses the sign of
the last term.
\end{lemma}

\begin{proof}
Put $x_i=|\vartheta_i/\eta|$, so $x_2x_3x_4=2$.
Temporal reflection retains only zero charge.
The bosonic oscillator trace is $2/x_2$ and the
Majorana trace is $x_4$, giving
$2x_4/x_2=\cP_3|\vartheta_4|^2$.

Its $S$ transform gives $\cP_3|\vartheta_2|^2$.
The sector with both holonomies nontrivial contains
a Majorana zero mode and vanishes.
Average the four sectors.
\end{proof}

Separating integer and half-integer momenta gives
\begin{equation}
 2\Theta_{E_2}-\Theta_{O_1}
 =|\vartheta_4|^2+|\vartheta_2|^2.
 \label{eq:thetaidentity}
\end{equation}

\begin{theorem}
\label{thm:reflectionNS}
Let $\cX$ be a compact unitary spin SCFT satisfying
\cref{def:SCFT}, whose NS spectrum is one of the
reflection spectra in \eqref{eq:spectraltable}.

Then its NS sphere field algebra is isomorphic to
the corresponding reference reflection orbifold,
preserving the specified supercurrents up to
independent signs:
\begin{align*}
 \ReSpec(t)&\longmapsto\Refl^+(t)_{\NS},
 \qquad t\geq\sqrt2,\\
 \RoSpec(r)&\longmapsto\SRef(r)_{\NS},
 \qquad r>1.
\end{align*}
\end{theorem}

\begin{proof}
By \cref{prop:motherreflection}, $\cA$ is the
fixed algebra of a free superfield with standard
reflection.

The neutral Majorana stress tensor identifies the
marked Ising subalgebra. In the reference theory
the invariant untwisted sector has Ising labels
$0,1$, and the reflection-twisted sector has
periodic Majorana and Ising label $\sigma$.

Thus the common marked algebra is precisely $\cA$
with its distinguished conformal vectors and
simple-current grading.

Both theories satisfy inserted spin mapping-class
covariance. Their multiplicity traces obey
\cref{lem:branching}, and the collar bounds on
reducing subspaces follow by orthogonal compression.

Apply \cref{thm:sigmaextension}.
Its possible $\kappa$ changes only the left
supercurrent sign.

Finally \eqref{eq:reflectiontrace} and
\eqref{eq:thetaidentity} give
\[
 Z_{\mathrm{ref},3}(\Lambda)=
 \frac{\cP_3}2(2\Theta_{E_2}+\Theta_\Lambda-\Theta_{O_1}).
\]
The remaining lattice is determined by
\cref{lem:coefficient}.
\end{proof}

\subsection{Reflection indices and Arf equivalence}

\begin{lemma}
\label{lem:evenindex}
The even reflection indices are
$I(\Refl^\pm(t))=\pm3$.
\end{lemma}

\begin{proof}
On the odd-spin torus the trivial gauge sector has
a Majorana zero mode. In each nontrivial background
the Majorana determinant is $x_i$ and the reflected
boson amplitude is $2/x_i$ by the reflection
oscillator trace and modular covariance.
The gauge sum gives $(0+2+2+2)/2=3$.
Arf stacking reverses the sign.
\end{proof}

\begin{lemma}[Affine circle backgrounds]
\label{lem:affinecircle}
Let $a,b\in H^1(\Sigma;\ZZ_2)$ specify inversion
and half-translation backgrounds of a circle of
period one. Write $\ZZ_a$ for the integral sign
local system.

The obstruction to a section is
\[
 \beta_a(b)\in H^2(\Sigma;\ZZ_a)
\]
for the connecting map of
\[
 0\longrightarrow\ZZ_a\xrightarrow{\times2}\ZZ_a
 \longrightarrow\ZZ_2\longrightarrow0.
\]
If it vanishes, section homotopy classes form a
torsor for $H^1(\Sigma;\ZZ_a)$.

For a prescribed boundary section $f_\partial$
the obstruction is
\[
 \mathfrak o(a,b;f_\partial)
 \in H^2(\Sigma,\partial\Sigma;\ZZ_a).
\]
When it vanishes the extension classes form a
torsor for $H^1(\Sigma,\partial\Sigma;\ZZ_a)$.

On a connected closed oriented surface,
\[
 \beta_a(b)=0\quad\Longleftrightarrow\quad
 \int_\Sigma a\smile b=0.
\]
\end{lemma}

\begin{proof}
Local real lifts satisfy
\[
 \widetilde X_i=(-1)^{a_{ij}}\widetilde X_j+n_{ij}/2,
 \qquad n_{ij}\equiv b_{ij}\pmod2.
\]
Consistency is the twisted cocycle relation
$n_{ik}=n_{ij}+(-1)^{a_{ij}}n_{jk}$.

For an integral lift $B$ the class of
$\delta_aB/2$ is the obstruction to finding
$n=B+2k$ with $\delta_an=0$.
Such a cocycle defines an affine real line bundle
which has a section by contractibility of its
fibres. Reduction modulo one gives the required
circle section.

Two admissible lifts differ by twice a twisted
integral cocycle, modulo twice a twisted coboundary.
This gives the torsor.

For a fixed boundary section choose local real
lifts with translation cocycle $n_\partial$.
Use a cellular decomposition with boundary a
subcomplex and choose $B$ lifting $b$ with
$B|_{\partial\Sigma}=n_\partial$.
Then define
\[
 \mathfrak o(a,b;f_\partial)
 =\left[\frac12\delta_aB\right].
\]
The cochain is relative since $\delta_an_\partial=0$.
Changing $B$ by twice a relative cochain preserves
its class. Changing the boundary lifts adds twice
a boundary coboundary, whose zero-cochain extends
to the interior.

Vanishing of the relative class gives a relative
$k$ with $\delta_a(B+2k)=0$.
The affine real bundle admits a section extending
the prescribed boundary lifts. Differences of
extensions give the relative torsor.

For $a=0$ the closed-surface obstruction vanishes.
For $a\ne0$, Poincar\'e duality gives
$H^2(\Sigma;\ZZ_a)\cong\ZZ_2$, with reduction
modulo two an isomorphism.

Choose an ordinary integral cocycle $B$ lifting $b$,
possible on a closed oriented surface. Then
\[
 (\delta_aB)_{ijk}
 =B_{ij}+(-1)^{a_{ij}}B_{jk}-B_{ik}
 =-2a_{ij}B_{jk}.
\]
Reduction of $\delta_aB/2$ modulo two gives
$a\smile b$.
\end{proof}

Denote the invertible background theory of response
$(-1)^{\int a\smile b}$ by $\mathcal B(a,b)$.
The quadratic refinement gives
\begin{equation}
 \cQ_\rho(a+b)\simeq
 \cQ_\rho(a)\otimes\cQ_\rho(b)\otimes\mathcal B(a,b).
 \label{eq:quadraticlineidentity}
\end{equation}
We use the boundary-line identity \cite{GK}.
The quotient is invertible with all closed
amplitudes one. Its circle lines are even by
the periodic temporal trace.
Gluing a bordism to the reflection of another
with the same boundary identifies their maps.
The compatible unit vectors form an abelian
extension of the one-dimensional bordism group
by $U(1)$, which splits by divisibility of $U(1)$.

\begin{lemma}
\label{lem:quartershift}
For the compact boson with inversion background $a$
and half-translation background $b$,
\begin{align}
 \cC(E_{2r};a,b)&\simeq\cC(E_{2r};a,b+a),
 \label{eq:quartershift}\\
 \cC(E_{2r};a,b)\otimes\mathcal B(a,b)
 &\simeq\cC(E_{2r};a,b).
 \label{eq:cuptrivialization}
\end{align}
Both maps preserve the local derivative fields.
\end{lemma}

\begin{proof}
In a target coordinate of period one, translation by
$1/4$ centralizes $s(X)=X+1/2$ and conjugates
$R(X)=-X$ to $sR(X)$.

The group of real lifts is $\widetilde G=\ZZ\rtimes\ZZ_2$
with multiplication
\[
 (n,a)(m,c)=(n+(-1)^am,a+c).
\]
It projects to $(a,n\bmod2)$.
For $\lambda(n,a)=\ii^n$,
\[
 \delta\lambda((n,a),(m,c))
 =\ii^{(1-(-1)^a)m}=(-1)^{am}.
\]
The pulled-back cup-product action is a coboundary
on compatible lifted field sectors.

For boundary holonomy $g=(n,a)$ and change of
trivialization $h=(m,c)$,
\[
 hgh^{-1}=((1-(-1)^a)m+(-1)^cn,a).
\]
Writing $b=n\bmod2$, $d=m\bmod2$ gives
\[
 \frac{\lambda(hgh^{-1})}{\lambda(g)}
 =(-1)^{am+cn}=(-1)^{ad+cb}.
\]
This is the transgression character of
$\omega((a,b),(c,d))=(-1)^{ad}$.
For a change of real lift alone, $m=2k,c=0$,
the factor is one.

The boundary phase trivializes the transgressed
line on the circle-field space.
Use the dual trivialization on a reversed circle.
The phases cancel under sewing and are constant
on lifted winding components.
\end{proof}

\begin{lemma}
\label{lem:oddArf}
For every $r>0$,
$\SRef(r)\otimes\Arf\cong\SRef(r)$.
\end{lemma}

\begin{proof}
Keep the reflection background $a$ fixed. Write
\[
 \cD(r;\rho,a)=\operatorname{Gauge}_b
 (\cC(E_{2r};a,b)\otimes\cQ_\rho(b)).
\]
Changing $b\mapsto b+a$, using
\eqref{eq:quartershift}, \eqref{eq:quadraticlineidentity}
and \eqref{eq:cuptrivialization}, gives
\begin{align*}
 \cD(r;\rho,a)&\simeq
 \cQ_\rho(a)\otimes\operatorname{Gauge}_b
 (\cC(E_{2r};a,b)\otimes\cQ_\rho(b)
 \otimes\mathcal B(a,b))\\
 &\simeq\cQ_\rho(a)\otimes\cD(r;\rho,a).
\end{align*}

The spectator Majorana sees $\rho+a$.
By \cref{lem:MajArf}, its sign transformation gives
$\Arf(\rho+a)$.
The product background factor is
$\cQ_\rho(a)\otimes\Arf(\rho+a)\simeq\Arf(\rho)$.

The boundary identifications are gauge covariant
and descend through gauging $a$.
They fix the charged currents and reverse only
the left spectator Majorana.
\end{proof}

\begin{theorem}
\label{thm:fullreflection}
The complete reflection theories are
$\Refl^\pm(t)$ for $t\geq\sqrt2$ and $\SRef(r)$
for $r>1$. Their indices are respectively $\pm3$
and zero.
\end{theorem}

\begin{proof}
Apply \cref{thm:reflectionNS,thm:Ramondrigidity}
and \cref{lem:evenindex,lem:oddArf}.
Arf self-equivalence gives $I=-I$ in the odd case.
\end{proof}

\section{Exceptional theories and graph algebras}
\label{sec:exceptional}

Let
\[
 V=U^+=L_{\mathfrak{sl}_2}(2,0),\qquad
 A_H=V^H,\qquad H=A_4,S_4,A_5.
\]
The exceptional chiral superalgebra is
$U^H=A_H\oplus J_H$, with $J_H=(U^-)^H$.
The Ramond lower bounds exclude additional chiral
fields upon bosonization.

Set $\sC_H=\Rep A_H$ and $\sB=\Rep V$.
The positive-integral-level affine VOA $V$ is
strongly rational. The rotation action is faithful
on its weight-one currents.

By \cite[Theorems 1.4--1.5]{Riesen} and
\cite{McRaeTwisted}, $A_H$ is strongly rational and
\begin{equation}
 \sC_H\simeq(\sD_H)^H,\qquad
 \sD_H=\bigoplus_{g\in H}\sD_g,\qquad\sD_e=\sB,
 \label{eq:equivariantization}
\end{equation}
where $\sD_H$ is the braided crossed category of
twisted $V$-modules.

The three simple affine modules $W_j$ have
\[
 h_0=0,\qquad h_{1/2}=3/16,\qquad h_1=1/2.
\]

\begin{lemma}
\label{lem:positiveweights}
Every nonvacuum simple $A_H$-module has strictly
positive lowest conformal weight.
\end{lemma}

\begin{proof}
For a nontrivial rotation through $2\pi a$,
$0<a<1$, the inner-twist construction
\cite{Li,vEMS} gives the twisted modules with grading
\begin{equation}
 L_0^{(a)}=L_0-aJ_0^3+a^2/2.
 \label{eq:innergrading}
\end{equation}
The inverse twist recovers ordinary modules, so all
homogeneous components are nonzero.

At affine grade $N$, charge is bounded above by
$j+N$. The lower bound is
$h_j-aj+a^2/2+(1-a)N$.
The three grade-zero bounds are
\[
 a^2/2,\qquad 1/16+(a-1/2)^2/2,\qquad(1-a)^2/2.
\]
All are positive.

The untwisted vacuum is the unique weight-zero
vector and is invariant. Every simple $A_H$-module
occurs in a twisted or untwisted restriction by
\eqref{eq:equivariantization}.
\end{proof}

Let $S$ be the modular transformation matrix.
The double-braiding trace identity in
\cite[Theorem 4.5]{HuangRigidity}, with one input
the tensor unit, and the character quantum dimension
theorem \cite[Section 4]{DJX} give
\begin{equation}
 d_X=\dim_{\mathrm{cat}}X
 =\frac{S_{X0}}{S_{00}}=\FPdim X>0.
 \label{eq:quantumdimensions}
\end{equation}
Positivity uses \cref{lem:positiveweights} and
uniqueness of the positive dimension character.
Since $S^2$ is charge conjugation,
$\Dim\sC_H=\sum_Xd_X^2=S_{00}^{-2}$.

\subsection{Full field algebras}

\begin{proposition}
\label{prop:fullalgebra}
A compact unitary bosonic CFT with unique vacuum
and maximal chiral VOAs $A_H$ on both sides
determines a connected Lagrangian algebra
$L\in\sC_H\boxtimes\sC_H^{\rev}$ encoding its
sphere products and invariant pairing.
\end{proposition}

\begin{proof}
By \cref{lem:formalization}, the commuting weak
actions give a grading-restricted module over
$A_H\otimes A_H$ for the total energy grading.

Rationality and compactness give the finite
decomposition
\[
 \cH_{\cB}^{\fin}=\bigoplus_{i,j}
 M_{ij}\otimes X_i\otimes\bar X_j,\qquad
 Z_{ij}=\dim M_{ij}.
\]
Set $L=\bigoplus_{i,j}Z_{ij}X_i\boxtimes X_j$,
using the right-module convention with reverse
braiding.

Extracting left intertwiners by the chiral Jacobi
identities and applying the right Jacobi identities
to the coefficient maps gives
\[
 Y_{\cB}|_{(i,j),(k,l)}^{(m,n)}
 =\sum_{\alpha,\beta}C_{\alpha,\beta}
 \cY^\alpha_{i,k}{}^m\otimes
 \overline{\cY^\beta_{j,l}{}^n}.
\]
The intertwining spaces are finite-dimensional.

The vacuum gives identity and creation.
Ward identities give grading covariance and both
derivatives. Integral spin gives single-valuedness,
and locality gives skew symmetry with opposite
left and right continuations.
Analytic sewing gives convergence and associativity.
These are the conditions of \cite[Theorem 2.11]{HK}.

The sphere pairing in the inversion coordinates of
\cite[Section 2]{Kong} is invariant by three-point
sewing and nondegenerate by reflection positivity.

Strong rationality supplies the hypotheses of
\cite[Theorem 4.5]{Kong}.
By \cite[Theorem 4.15]{Kong}, the sphere algebra
is a commutative Frobenius algebra
$(L,m,\eta,\Delta,\epsilon)$ with trivial twist.

Vacuum uniqueness gives $\Hom(\id,L)=\CC$.
The Frobenius identity makes $m\Delta$ a regular
bimodule endomorphism and
\[
 \End_{L|L}(L)\subseteq\End_L(L)\cong\Hom(\id,L).
\]
Thus $m\Delta=\lambda\one_L$.

Normalize $\epsilon\eta=1$.
The Frobenius duality maps are $\epsilon m$ and
$\Delta\eta$. Commutativity and trivial twist
give the symmetric ribbon self-duality, so
\[
 \lambda=\epsilon m\Delta\eta=\dim_{\mathrm{cat}}L>0.
\]
Consequently $\lambda^{-1}\Delta$ is a bimodule
splitting of $m$ and $L$ is connected \'etale.

At $t\downarrow0$, modular invariance and
\cref{lem:positiveweights} give
\[
 Z_{\cB}(\ii t)\sim e^{\pi c/(6t)},\qquad
 \chi_i(\ii t)\sim S_{i0}e^{\pi c/(12t)}.
\]
Thus $\sum_{i,j}Z_{ij}S_{i0}\overline{S_{j0}}=1$,
and
\[
 \FPdim L=\sum_{i,j}Z_{ij}d_id_j
 =S_{00}^{-2}=\Dim\sC_H.
\]
This is the Lagrangian dimension condition.
\end{proof}

\begin{theorem}[Graph-algebra rigidity]
\label{thm:graph}
With fixed chiral markings the complex sphere
algebra is determined by the monoidal natural
isomorphism class of a braided autoequivalence
$F$ of $\sC_H$. Its algebra object is
\begin{equation}
 L_F=\bigoplus_{X\in\Irr(\sC_H)}
 X^\vee\boxtimes F(X).
 \label{eq:graphalgebra}
\end{equation}
\end{theorem}

\begin{proof}
Maximality gives $Z_{i0}=Z_{0i}=\delta_{i0}$.
Both chiral intersections are trivial.
By \cite[Theorem 3.6]{DNO}, the connected \'etale
algebra is a graph algebra of a braided equivalence
between fusion subcategories $\sC_1,\sC_2$.

Its dimension is $\Dim\sC_1$ by
\cite[Lemma 3.5]{DNO}.
The preceding proposition and positivity imply
$\sC_1=\sC_2=\sC_H$.

The classification identifies the multiplication
as an algebra object. The invariant pairing is
fixed by its normalized vacuum counit since
$\dim\Hom(L,\id)=1$.
\end{proof}

\begin{lemma}[Unitarization]
\label{lem:unitarization}
The unitary polar factor of a complex sphere
algebra isomorphism preserving the stress tensors
and vacuum normalization is a sphere algebra
isomorphism. It agrees with the original map on
any PCT-stable subalgebra identified unitarily.
\end{lemma}

\begin{proof}
The isomorphism $W$ acts on finite-dimensional
joint energy spaces. Preservation of the invariant
bilinear pairing gives
$W^\dagger=\Theta W^{-1}\Theta'$.
The coordinate factors commute with $W$.
Thus $W^\dagger$ is a reverse algebra isomorphism.

Put $P=W^\dagger W$. For eigenvectors of eigenvalues
$\lambda,\mu$, every energy component of their product
has eigenvalue $\lambda\mu$.
Hence $P^s$ is an algebra automorphism for every
real $s$ by finite-dimensional spectral calculus.

The polar factor $WP^{-1/2}$ is an algebra
isomorphism and an isometry on every energy space.
It extends to a unitary.
On a PCT-stable subalgebra identified unitarily,
the adjoint formula gives $P=\one$.
\end{proof}

Let
\[
 \Gamma_H=\im(\Aut(A_H)\to\Aut^{\br}(\sC_H)),
\]
with tensor functors taken up to monoidal natural
isomorphism.

\begin{corollary}
\label{cor:doublecoset}
The bosonic CFT isomorphism classes inject into
\[
 \Gamma_H\backslash\Aut^{\br}(\sC_H)/\Gamma_H.
\]
\end{corollary}

\begin{proof}
Changing the markings replaces $F$ by
$\alpha_R^*F(\alpha_L^*)^{-1}$.
Equal double cosets give isomorphic sphere algebras
by \cref{thm:graph}, hence unitary isomorphisms
by \cref{lem:unitarization}. Sewing identifies
all higher-genus amplitudes.
\end{proof}

\section{Counting the exceptional operator algebras}
\label{sec:count}

\subsection{The electric subcategory}

The extension $A_H\subset V$ determines the
symmetric subcategory $\Rep H\subseteq\sC_H$
\cite{McRae} through
\[
 V=\bigoplus_{\rho\in\Irr H}\rho^*\otimes A_\rho.
\]

\begin{lemma}
\label{lem:electric}
The simple objects of trivial twist in $\sC_H$
are exactly the simple objects of $\Rep H$.
\end{lemma}

\begin{proof}
For a rotation of order $n$ and angle $2\pi m/n$,
\eqref{eq:innergrading} gives
\[
 nh\equiv nh_j-mj+\frac{m^2}{2n}\pmod1.
\]
The residues are
\begin{equation}
\begin{array}{c|ccc}
(n,m)&j=0&j=1/2&j=1\\ \hline
(2,1)&1/4&1/8&1/4\\
(3,1)&1/6&11/48&2/3\\
(4,1)&1/8&3/8&1/8\\
(5,1)&1/10&43/80&3/5\\
(5,2)&2/5&27/80&9/10
\end{array}
\label{eq:residues}
\end{equation}
with inverse rotations giving the same spectra.
None vanishes modulo one.

Thus twisted sectors contain no integral-weight
simple module. The untwisted spin-$1/2,1$ modules
have nonintegral weights.
The remaining objects are exactly the electric ones.
\end{proof}

Every braided autoequivalence preserves the positive
spherical structure. The ratio of the transported
and original pivotal structures is a monoidal natural
automorphism of the identity whose simple scalars
are the ratios of their equal positive dimensions.
Thus the twist and electric subcategory are preserved.

\begin{lemma}
\label{lem:outer}
After chiral relabelling, every braided
autoequivalence restricts to the identity on
$\Rep H$ up to symmetric monoidal isomorphism.
\end{lemma}

\begin{proof}
A symmetric tensor autoequivalence of $\Rep H$
determines an outer automorphism of $H$ by
Tannakian duality.

For $A_4$ the nontrivial outer automorphism is
implemented by the rotational normalizer $S_4$,
hence by a VOA automorphism.
Every automorphism of $S_4$ is inner.

The nontrivial outer automorphism of $A_5$ exchanges
the two order-five conjugacy classes.
For a component of degree $g$, the normalized
partial trace of monodromy with an electric object
$W$ gives $\chi_W(g)/\dim W$ by equivariantization.
Irreducible characters separate conjugacy classes.

An autoequivalence inducing this outer automorphism
would exchange the two order-five flux classes.
Their fifth powers of twists have disjoint exponent
sets by \eqref{eq:residues}, contradicting twist
preservation.
\end{proof}

\begin{lemma}
\label{lem:Isingaut}
For $\sB=\Rep L_{\mathfrak{sl}_2}(2,0)$,
\[
 \Inv(\sB)\cong\ZZ_2,\qquad\Aut^{\br}(\sB)=1.
\]
\end{lemma}

\begin{proof}
The simples $\id,\epsilon,\sigma$ satisfy
$\epsilon^2=\id$, $\epsilon\sigma=\sigma$,
$\sigma^2=\id+\epsilon$. Every autoequivalence
fixes their classes.

Identify its linear functor with the identity and
normalize the unit tensorators. The remaining
braided tensorator entries are
\[
 a=f_{\epsilon,\epsilon}^{\id},\quad
 b=f_{\epsilon,\sigma}^\sigma=f_{\sigma,\epsilon}^\sigma,
 \quad c=f_{\sigma,\sigma}^{\id},\quad
 d=f_{\sigma,\sigma}^\epsilon.
\]
Coherence for $(\epsilon,\epsilon,\sigma)$ and
$(\epsilon,\sigma,\sigma)$ gives $a=b^2$, $c=bd$.

Choose $\lambda_{\id}=1$, $\lambda_\epsilon=b$,
$\lambda_\sigma^2=c$. Then
$f_{X,Y}^Z=\lambda_X\lambda_Y/\lambda_Z$
in every allowed channel.
\end{proof}

\subsection{Marked crossed equivalences}

\begin{definition}
\label{def:markedcross}
For a braided $H$-crossed extension
$\sD=\bigoplus_{g\in H}\sD_g$, $\sD_e=\sB$,
let $\sE_H(\sD;\sB)$ be the groupoid of
grading-preserving braided crossed autoequivalences
$F$ equipped with a braided tensor identification
$\alpha:F|_{\sB}\to\one_{\sB}$.

Morphisms are crossed monoidal natural isomorphisms
$u:F\to F'$ satisfying $\alpha'u|_{\sB}=\alpha$.
\end{definition}

Transport through the neutral identification gives
the normalized description with $F|_{\sB}=\one$
and $u|_{\sB}=\one$, using the relative convention
of \cite[Definitions 8.2 and 8.10]{DN}.

\begin{lemma}
\label{lem:componentclasses}
Suppose $\Inv(\sB)\cong\ZZ_2$.
For an invertible $\sB$-module category $\cM$,
the group of module autoequivalence classes is
canonically $\ZZ_2$.
The class of $F\boxtimes_{\sB}G$ is the sum of
the two classes.
\end{lemma}

\begin{proof}
Tensoring with an inverse module category identifies
the endomorphism category with that of the regular
module. Its equivalences are given by right
multiplication by invertible objects.
The identification on classes is independent of
choices since $\Aut(\ZZ_2)=1$.

Tensoring with the identity on an invertible
category induces an isomorphism on these groups.
In the canonical coordinates this is the identity.

The interchange constraint
\[
 F\boxtimes_{\sB}G\simeq
 (F\boxtimes_{\sB}\one)(\one\boxtimes_{\sB}G)
\]
gives addition.
\end{proof}

\begin{proposition}
\label{prop:crosscount}
For a braided $H$-crossed extension of a
nondegenerate braided fusion category $\sB$ with
$\Inv(\sB)\cong\ZZ_2$,
\begin{equation}
 |\pi_0\sE_H(\sD;\sB)|
 \leq|\Hom(H,\ZZ_2)|\,|H^2(H,U(1))|.
 \label{eq:crosscount}
\end{equation}
\end{proposition}

\begin{proof}
Use the equivalences of extension $2$-groupoids
\cite[Proposition 8.11 and Theorem 8.13]{DN}.
The central extension is represented by a monoidal
$2$-functor $H\to\Pic(\sB)$ with invertible
components $\sD_g$ and multiplication equivalences
\[
 M_{g,h}:\sD_g\boxtimes_{\sB}\sD_h\to\sD_{gh}.
\]

A normalized relative equivalence consists of module
equivalences $F_g$, $F_e=\one$, and module natural
isomorphisms
\[
 \eta_{g,h}:F_{gh}M_{g,h}
 \Longrightarrow M_{g,h}(F_g\boxtimes_{\sB}F_h)
\]
satisfying coherence and unit diagrams.
Morphisms are compatible module natural isomorphisms
with identity component at $e$.

Let $a_g=[F_g]\in\ZZ_2$ relative to the identity.
Conjugation by $M_{g,h}$ preserves the canonical
coordinates. By \cref{lem:componentclasses},
compatibility gives $a_{gh}=a_g+a_h$.

Fix such a homomorphism and representatives $F_g$.
Every system in its fibre can be transported to
these representatives.

Two compatibility systems differ by
$\eta'_{g,h}=c(g,h)\eta_{g,h}$, since a module
equivalence between invertible indecomposable
module categories has endomorphism algebra $\CC$.
This follows by composing with its inverse and
tensoring with an inverse module category.

Taking the ratio of the coherence equations cancels
the associativity modifications and gives
\[
 c(g,h)c(gh,k)=c(h,k)c(g,hk).
\]
The unit normalizations give $c(e,g)=c(g,e)=1$.

Scalar module natural isomorphisms $b(g)$ with
$b(e)=1$ change the ratios by
\[
 c(g,h)\longmapsto c(g,h)b(g)b(h)/b(gh).
\]
Conversely this is exactly their compatibility
condition.

Each nonempty fibre thus embeds into
$H^2(H,\CC^\times)$. For finite $H$ this equals
$H^2(H,U(1))$ since the positive-real factor has
vanishing higher cohomology by logarithm and
averaging. Counting the fibres proves the bound.
\end{proof}

\begin{lemma}
\label{lem:polycohomology}
The polyhedral groups have
\[
\begin{array}{c|cc}
H&\Hom(H,\ZZ_2)&H^2(H,U(1))\\ \hline
A_4&0&\ZZ_2\\
S_4&\ZZ_2&\ZZ_2\\
A_5&0&\ZZ_2
\end{array}
\]
with nontrivial multiplier represented by the spin
double cover.
\end{lemma}

\begin{proof}
Their abelianizations are $\ZZ_3,\ZZ_2,0$.
Restriction to a Sylow subgroup is injective on
the corresponding primary part by corestriction.
Odd Sylow subgroups are cyclic, with trivial
$U(1)$ multiplier by rescaling a generator lift.

The Sylow two-subgroups are $V_4,D_4,V_4$.
For $V_4$ normalize generator lifts to square to one.
Their commutator is $\pm1$ and determines the
extension.

For $D_4$ normalize lifts so that
$u^4=v^2=1$, $vuv^{-1}=\zeta u^{-1}$.
Then $\zeta^4=1$ and rescaling $u$ by a fourth
root changes $\zeta$ by its square.
There are at most two classes.

Each group contains a rotational $V_4$ whose
independent generators have anticommuting spin
lifts. This supplies a nontrivial class.
\end{proof}

\begin{lemma}
\label{lem:forgetmarkings}
Equivariantization and forgetting the markings give
a surjection
\[
 \pi_0\sE_H(\sD_H;\sB)\twoheadrightarrow
 \Gamma_H\backslash\Aut^{\br}(\sC_H)/\Gamma_H.
\]
\end{lemma}

\begin{proof}
Fix the equivalence $\Xi:(\sD_H)^H\to\sC_H$
with its electric embedding.
Send $[(F,\alpha)]$ to the double coset of
$\Xi F^H\Xi^{-1}$. This respects crossed natural
isomorphisms.

By \cref{lem:electric,lem:outer}, each double coset
has a representative $T$ with specified symmetric
tensor identification $T|_{\Rep H}\simeq\one$.
The equivariantization $2$-equivalence
\cite[Theorem 4.44]{DGNO} lifts it to a
grading-preserving braided crossed equivalence $F$.

Its neutral restriction is braided, hence admits
a tensor identification with the identity by
\cref{lem:Isingaut}. This gives a marked preimage
of the given coset.
\end{proof}

\begin{theorem}
\label{thm:polybound}
The numbers $N_H$ of compact unitary bosonic
theories with unique vacuum and maximal chiral
VOAs $A_H$ on both sides satisfy
\[
 N_{A_4}\leq2,\qquad N_{S_4}\leq4,\qquad N_{A_5}\leq2.
\]
\end{theorem}

\begin{proof}
Combine \cref{cor:doublecoset,lem:forgetmarkings}
with \cref{prop:crosscount,lem:polycohomology}.
\end{proof}

\section{Spin reconstruction of exceptional theories}
\label{sec:exceptionalspin}

\begin{lemma}
\label{lem:Junique}
The module $J_H=(W_1)^H$ is the unique invertible
simple $A_H$-module of lowest weight $3/2$.
Its lowest space is one-dimensional and
$J_H^2=\id$.
\end{lemma}

\begin{proof}
The affine simple current $W_1$ has its rotation
equivariant structure from $U$.
The forgetful tensor functor preserves dimensions,
so $J_H$ is invertible.
Its supercurrent has nonzero vacuum product, hence
$J_H^2=\id$.

Any invertible equivariant object forgets to a
single invertible simple in some component $\sD_g$.
Equivariance forces $g$ central. All three groups
have trivial center.

The neutral invertibles are $W_0,W_1$.
Equivariant structures on $W_0$ give integral weights.
Those on $W_1$ differ by linear characters.
The first two nonzero weight spaces are
\[
 (W_1)_{1/2}=\mathbf3,\qquad
 (W_1)_{3/2}=\mathbf3\oplus\id.
\]
The three-dimensional rotation representation is
irreducible, and the trivial line at weight $3/2$
is the cubic supercurrent.
\end{proof}

Every conformal VOA automorphism preserves $J_H$,
since it preserves lowest weights.

For an invertible simple $J$ put
\[
 \mu_J(X)=\frac{\theta_{J\boxtimes X}}{\theta_J\theta_X}.
\]

\begin{proposition}
\label{prop:Qintrinsic}
On a summand $X\boxtimes\bar Y$ of an exceptional
bosonization the quantum symmetry acts by
\[
 Q=\mu_{J_H}(X)\one=\mu_{J_H}(Y)\one.
\]
Its graph autoequivalence satisfies $F(J_H)\cong J_H$.
\end{proposition}

\begin{proof}
The supercurrent action has output type
$J_H\boxtimes X$. Its powers are congruent modulo
integers to $h_{J_H\boxtimes X}-h_{J_H}-h_X$.
The balancing identity identifies its monodromy
with $\mu_{J_H}(X)$.

The NS supercurrent expansion has integral powers,
and the Ramond expansion half-integral powers.
The supercurrent anticommutator ensures a nonzero
mode action on every nonzero state.
Thus monodromy is $+1$ on NS and $-1$ on Ramond
summands, giving exactly the quantum symmetry.
The same argument applies on the right.

The NS-even field $G\bar G$ supplies the summand
$J_H\boxtimes J_H$ in the graph algebra.
Self-duality gives $F(J_H)\cong J_H$.
\end{proof}

\begin{lemma}[Cyclic matrix elements]
\label{lem:cyclicmatrix}
Let $M,M'$ be irreducible positive-energy unitary
representations of a sphere algebra $\cE$ with
convergent module products, common radial adjoints
and the analytic bounds of \cref{lem:trace}.

Let $v,v'$ be normalized vectors of the same joint
weights. If
\[
 \langle v,Y_M(a,z,\bar z)v\rangle
 =\langle v',Y_{M'}(a,z,\bar z)v'\rangle
\]
for every finite-energy $a\in\cE$, there is a
unitary intertwiner sending $v$ to $v'$.
\end{lemma}

\begin{proof}
Fuse a finite collection of insertions inside a
disk disjoint from the external punctures.
The common convergent OPE identifies their
matrix elements. Continue to strict radial domains.

Independent Laplace--Fourier expansion as in
\cref{lem:trace} identifies matrix elements with
prescribed intermediate joint energies.
For words $A,B$ of projected field matrices,
\[
 \langle Av,Bv\rangle
 =\langle v,A^\dagger Bv\rangle
 =\langle v',(A')^\dagger B'v'\rangle
 =\langle A'v',B'v'\rangle.
\]
Thus $Av\mapsto A'v'$ is isometric on the cyclic
span. Its closure and the closure of its image
are full by irreducibility.
\end{proof}

\begin{proposition}
\label{prop:exceptionalNS}
Exceptional spin theories with isomorphic
bosonizations have isomorphic NS sphere algebras
preserving the specified supercurrents up to sign.
\end{proposition}

\begin{proof}
By \cref{lem:Junique,prop:Qintrinsic}, a bosonic
isomorphism preserves the quantum symmetry.
Identify its positive eigenspace
$\cE=\cH_{\NS}^+$ in both theories.

The odd spaces $M,M'$ are irreducible
$\cE$-representations by \cref{lem:irreducible}.
Take their normalized left supercurrents $G,G'$.

For homogeneous $a\in\cE$ of positive right weight,
$\langle G,Y(a,z,\bar z)G\rangle$ vanishes:
right translation makes it independent of $\bar z$,
whereas right dilation assigns negative degree.
The same holds for $G'$.

For right weight zero, $a\in A_H$.
The matrix element is determined by the common
module $J_H$ and its normalized one-dimensional
lowest space. Its module isomorphism can be chosen
unitary by normalizing the lowest vectors and
applying irreducibility to its adjoint times itself.

The analytic bounds and radial adjoints are
inherited by compression from the NS representations.
Apply \cref{lem:cyclicmatrix} and then
\cref{lem:extension}. The one-dimensional left and
right supercurrent spaces and their normalized
self-OPEs fix their images up to sign.
\end{proof}

\begin{theorem}
\label{thm:exceptionalupper}
Two exceptional spin theories with isomorphic
bosonizations and nonzero index are isomorphic.
For fixed $H$, the number of such theories is
at most $|\Hom(H,\ZZ_2)|\,|H^2(H,U(1))|$.
\end{theorem}

\begin{proof}
Their NS algebras agree by \cref{prop:exceptionalNS}.
The NS amplitude determines $Z_4,Z_2$, and
\begin{equation}
 I=2Z_{\cB}-Z_3-Z_4-Z_2.
 \label{eq:indexrecovery}
\end{equation}
The indices agree. By \cref{thm:Ramondrigidity}
only Arf stacking is possible, and it reverses a
nonzero index. Apply \cref{thm:polybound}.
\end{proof}

\section{Polyhedral spin orbifolds}
\label{sec:polyhedral}

Let $H\subset SO(3)$ act diagonally on $\cF_3$
with invariant supercurrents
\[
 G=\ii\psi^1\psi^2\psi^3,\qquad
 \bar G=\ii\bar\psi^1\bar\psi^2\bar\psi^3.
\]
For $\chi\in\Hom(H,\ZZ_2)$ let $\cT_\chi$ be
the background spin theory of response
$(-1)^{q_\rho(\chi(A))}$ on a flat $H$-bundle $A$.

\begin{definition}
\label{def:XH}
Define
\[
 \cX(H,\chi)=(\cF_3\otimes\cT_\chi)/H.
\]
\end{definition}

Apply \cref{thm:Gaussiansewing} to the associated
flat bundle $A\times_H\RR^3$, tensor with $\cT_\chi$
and apply \cref{lem:gauging}.

For a spatial NS twist through $2\pi a$, the rotating
pair has a chiral ground weight increase
$\frac12\min_{k\in\ZZ}(k+a)^2$.
This is positive for a nonidentity twist.
The untwisted vacuum is invariant.

The projected twisted Fock spaces have discrete
joint energies, finite multiplicities and convergent
thermal traces. A full spatial NS rotation is the
spin automorphism times the spatial holonomy.
The latter acts trivially on the projected space,
including its background line.

The determinant-one rotation action preserves both
cubic supercurrents and their disk products.
The sewing and reflection identities follow from
the Gaussian construction and finite gauging.

For commuting torus holonomies,
\begin{equation}
 Z_{\cX(H,\chi)}[\rho]=
 \frac1{|H|}\sum_{\substack{g,h\in H\\gh=hg}}
 (-1)^{q_\rho(\chi(g),\chi(h))}
 Z_{\cF_3}[\rho;g,h].
 \label{eq:orbifoldsum}
\end{equation}
The relevant quadratic refinements are
\[
 q_{\NS,\NS}(a,b)=ab,\qquad
 q_{\Ram,\Ram}(a,b)=a+b+ab\pmod2.
\]

\subsection{Cyclic subgroups}

\begin{lemma}
\label{lem:cyclic}
For a cyclic rotation group $C_n$,
\[
 Z_{\cX(C_n,0),3}=
 \begin{cases}
 \cP_3\Theta_{O_n},&n\text{ odd},\\
 \cP_3\Theta_{E_n},&n\text{ even}.
 \end{cases}
\]
For the nontrivial character at orders two and four
the respective amplitudes are $\cP_3\Theta_{E_2}$
and $\cP_3\Theta_{O_2}$.
\end{lemma}

\begin{proof}
Bosonize the rotating pair. In a spatial twist
$a\in\ZZ_n$,
\[
 p_L=k+a/n,\qquad p_R=l-a/n,\qquad k,l\in\ZZ.
\]
The temporal insertion is $e^{2\pi\ii b(k+l)/n}$.
The oscillator algebras and neutral Majorana give
$\cP_3$.
With $\eps=0,1$ for trivial and nontrivial character,
projection gives
\[
 k+l\equiv\eps na/2\pmod n.
\]

For $\eps=0$ write $k+l=nm$.
Then $x=nm$, $ny=n^2m-2nl+2a$.
As $l,a$ vary, the latter runs exactly once through
the integers congruent to $n^2m$ modulo two.
This gives $O_n$ for odd $n$ and $E_n$ for even $n$.

For $n=2$, $\eps=1$, we have $x\equiv a\pmod2$
and $y=k-l+a$. Thus $x\in\ZZ$, $y\in2\ZZ$
independently, giving $E_1\sim E_2$.

For $n=4$, $\eps=1$, write $x=2A$,
$A\equiv a\pmod2$. Then $2y=4(A-l)+a$ runs
exactly once through the integers congruent to
$A$ modulo two. The lattice is $O_2$.
\end{proof}

\subsection{The exceptional partition functions}

\begin{proposition}
\label{prop:polyspectra}
The orbifolds $\cX(A_4,0)$, $\cX(S_4,0)$,
$\cX(S_4,\sgn)$ and $\cX(A_5,0)$ have spectra
$\Tet,\Octe,\Octo,\Ico$, respectively.
\end{proposition}

\begin{proof}
Commuting rotations either share an axis or
generate a rotational $V_4$.
Indeed, the centralizer of a rotation of angle
different from $0,\pi$ is axial. An element outside
the axial circle centralizing a half-turn is a
half-turn about a perpendicular axis.

For an independent generating pair of $V_4$ the
three fermions see holonomies
$(0,1),(1,0),(1,1)$ in an orthogonal basis.
In the NS--NS spin structure one has a zero mode.

All nonzero contributions come from cyclic pairs.
Distinct maximal cyclic rotation groups have
trivial intersection. Writing $\mathfrak C(H)$
for their set gives
\begin{align*}
 Z_{\cX(H,\chi),3}
 &=
 \frac1{|H|}\sum_{C\in\mathfrak C(H)}
 |C|Z_{\cX(C,\chi|_C),3}\\
 &\quad-\frac{|\mathfrak C(H)|-1}{|H|}Z_{\cF_3,3}.
\end{align*}

Their numbers are
\[
\begin{array}{c|ccc}
&A_4&S_4&A_5\\ \hline
C_2&3&6&15\\
C_3&4&4&10\\
C_4&0&3&0\\
C_5&0&0&6
\end{array}
\]
by counting elements of each order and removing
nonmaximal subgroups.

Substituting \cref{lem:cyclic} and
$Z_{\cF_3,3}=\cP_3\Theta_{O_1}$ gives
\begin{align*}
 Z_{\cX(A_4,0),3}&=\cP_3\cS(E_2,O_3,O_3),\\
 Z_{\cX(S_4,0),3}&=\cP_3\cS(E_2,O_3,E_4),\\
 Z_{\cX(A_5,0),3}&=\cP_3\cS(E_2,O_3,O_5).
\end{align*}

The sign character of $S_4$ is nontrivial on
the six maximal order-two groups and the three
order-four groups. It is trivial on order-three
groups. The cyclic calculation preserves $E_2$
and replaces $E_4$ by $O_2$. Thus
\[
 Z_{\cX(S_4,\sgn),3}=\cP_3\cS(E_2,O_3,O_2).
\]
\end{proof}

\begin{proposition}
\label{prop:polyindices}
In the vectorlike determinant convention,
\begin{align*}
 I(\cX(A_4,0))&=1,& I(\cX(S_4,0))&=2,\\
 I(\cX(S_4,\sgn))&=-1,& I(\cX(A_5,0))&=1.
\end{align*}
\end{proposition}

\begin{proof}
In the odd spin structure an axial pair preserves
a periodic fermion and gives zero.
An independent Klein four pair gives the three
even spin structures, with product
\[
 \left|\frac{\vartheta_2\vartheta_3\vartheta_4}{\eta^3}
 \right|=2.
\]
Each $V_4$ has six ordered generating pairs.
The numbers of such subgroups in $A_4,S_4,A_5$
are $1,4,5$. For $S_4$ these are the normal
subgroup and three generated by pairs of disjoint
transpositions. For $A_5$ they are the five Sylow
two-subgroups.

The trivial-character indices are therefore
$12/12=1$, $48/24=2$, $60/60=1$.

The sign character is trivial on the normal $V_4$
and nontrivial on the other three.
On a generating pair its values cannot both vanish
for a nontrivial restriction. The odd-spin quadratic
factor is then $-1$, giving $2(6-18)/24=-1$.
\end{proof}

Define
\begin{align*}
 \Tet^+&=\cX(A_4,0),&\Tet^-&=\Tet^+\otimes\Arf,\\
 \Octe^+&=\cX(S_4,0),&\Octe^-&=\Octe^+\otimes\Arf,\\
 \Octo^-&=\cX(S_4,\sgn),&\Octo^+&=\Octo^-\otimes\Arf,\\
 \Ico^+&=\cX(A_5,0),&\Ico^-&=\Ico^+\otimes\Arf.
\end{align*}

The four NS spectra are distinct by
\cref{lem:coefficient}, and within each pair the
indices are nonzero and opposite.
Their maximal chiral superalgebras are those of
\cref{cor:chiral}.

\section{Completeness of the exceptional list}
\label{sec:exceptionalcomplete}

For an exceptional bosonization define
\[
 x=\dim\cH_{\cB}^{(1/32,1/32)},\qquad
 y=\dim\cH_{\cB}^{(1/16,1/16)}.
\]

\begin{lemma}
\label{lem:lowxy}
The multiplicities satisfy
\[
\begin{array}{c|cc}
\text{NS spectrum}&x&y\\ \hline
\Tet&0&(1+I)/2\\
\Octe&1&(2+I)/2\\
\Octo&0&(1+I)/2\\
\Ico&0&(1+I)/2
\end{array}
\]
\end{lemma}

\begin{proof}
Weight $(1/32,1/32)$ occurs only in the NS sector.
It requires $|p_L|=|p_R|=1/4$, hence axial vectors
of light-cone length $1/2$.

The primitive axial lengths are $t,2/t$ for $E_t$
and $2r,2/r$ for $O_r$.
Among the exceptional terms only $E_4$ contains
such vectors: $(0,\pm1/2)$.
Its coefficient $1/2$ gives multiplicity one.
The corresponding states are NS even.

At weight $(1/16,1/16)$ a ground momentum would
have absolute value $1/(2\sqrt2)$.
The exceptional physical momenta are rational and
the oscillator increments are at least $1/2$,
so there is no NS contribution.

Thus $y=(N_{\Ram}^0+I)/2$.
Use \eqref{eq:Rcounts}.
\end{proof}

The tetrahedral and icosahedral reference pairs
have distinct bosonizations since $y=1,0$.
The octahedral reference multiplicities are
\begin{equation}
\begin{array}{c|cc}
\text{Theory}&x&y\\ \hline
\Octe^+&1&2\\
\Octe^-&1&0\\
\Octo^+&0&1\\
\Octo^-&0&0
\end{array}
\label{eq:xyreference}
\end{equation}

\begin{theorem}
\label{thm:exceptionalcomplete}
Every exceptional spin theory is isomorphic to
exactly one of
$\Tet^\pm,\Octe^\pm,\Octo^\pm,\Ico^\pm$.
\end{theorem}

\begin{proof}
The bosonization has maximal chiral VOAs $A_H$
by \cref{cor:chiral} and the Ramond lower bounds.
By \cref{thm:polybound}, the corresponding numbers
of possible bosonic algebras are bounded by $2,4,2$.

The reference models of \cref{sec:polyhedral}
have these maximal chiral algebras and their
bosonizations attain each bound by
\cref{lem:lowxy} and \eqref{eq:xyreference}.

Every bosonization is therefore isomorphic to
one of the reference bosonizations.

For $S_4$, $x$ distinguishes the two NS spectra.
An even octahedral theory with $I=0$ would have
$(x,y)=(1,1)$, absent from \eqref{eq:xyreference}.
All other exceptional spectra have one Ramond
ground state and hence nonzero index.

Apply \cref{prop:exceptionalNS} and
\eqref{eq:indexrecovery} to identify the NS
algebras and indices. The complete spin isomorphism
follows from \cref{thm:exceptionalupper}.
Distinct spectra and opposite indices give
uniqueness.
\end{proof}

\subsection{Ordinary discrete torsion}

\begin{proposition}
\label{prop:torsionArf}
For the nontrivial multiplier $[\omega_H]$,
\[
 \cX(H,\chi;\omega_H)\cong\cX(H,\chi)\otimes\Arf.
\]
\end{proposition}

\begin{proof}
For commuting holonomies the torsion factor is
$\omega(g,h)/\omega(h,g)$, the commutator of
their spin lifts by \cref{lem:polycohomology}.
It is one on axial pairs and $-1$ on independent
Klein four pairs.

Thus the NS spectrum is unchanged and the Ramond
index reverses by
\cref{prop:polyspectra,prop:polyindices}.
Apply \cref{thm:exceptionalcomplete}.
\end{proof}

\subsection{The marginal supermultiplet}

\begin{proposition}
Each exceptional theory contains exactly one
superprimary of weights $(1/2,1/2)$.
Its top component can be normalized to satisfy
\[
 \cO(z,\bar z)\cO(0)\sim
 \frac3{|z|^4}-\frac{2\cO(0)}{|z|^2}+\cdots.
\]
\end{proposition}

\begin{proof}
Character inversion gives
$D_{1,1}=d_{1,1}+d_{1,0}+d_{0,1}+d_{0,0}$.
Here $d_{0,0}=1$, $d_{1,0}=d_{0,1}=-1$.
At $|p_L|=|p_R|=1$, the folded multiplicities
of $E_2,O_1$ are four and those of
$O_3,E_4,O_2,O_5$ are two.
Thus $d_{1,1}=2$ and $D_{1,1}=1$.

The invariant primary is proportional to
$\sum_a\psi^a\bar\psi^a$.
Its top component is $\cO=\sum_aJ^a\bar J^a$
with
\[
 J^a(z)J^b(0)\sim
 \frac{\delta^{ab}}{z^2}
 +\frac{\ii\epsilon^{abc}J^c(0)}z.
\]
The double poles contribute three and the simple
poles give $-2\cO$ by
$\sum_{a,b}\epsilon^{abc}\epsilon^{abd}=2\delta^{cd}$.
The invariant disk OPE is independent of the
background counterterm.
\end{proof}

The projection of the integrated second-order
singularity onto this field is
\[
 -2\int_{\eps<|z|<R}\frac{d^2z}{|z|^2}\cO(0)
 =-4\pi\log(R/\eps)\cO(0).
\]
The quadratic conformal-perturbation coefficient
in this supersymmetric marginal direction is
nonzero.

\subsection{Isolation}

\begin{proposition}
\label{prop:isolation}
The eight exceptional theories are isolated in the
spin-amplitude topology.
\end{proposition}

\begin{proof}
The reconstruction theorems give all possible
spectral labels. The compact-open amplitude space
is metrizable.

A continuous-family parameter escaping to infinity
has unbounded NS partition function at $\tau=\ii$:
retaining the vectors with $x=0$ gives
\[
 \Theta_{E_t}(\ii)\geq\sum_{n\in\ZZ}e^{-2\pi n^2/t^2},
 \qquad
 \Theta_{O_r}(\ii)\geq\sum_{n\in\ZZ}e^{-2\pi n^2/r^2}.
\]
Both grow linearly by Poisson summation.
The reflection formula has the same property.

A convergent sequence approaching a compact
exceptional theory would thus admit a subsequence
in a fixed family with finite limiting parameter.

On compact positive parameter intervals the lattice
summands are bounded locally uniformly by
$e^{-c_K(m^2+n^2)}$ in an integral basis.
The limiting spectrum is consequently a free or
reflection spectrum, including $\cP_3\Theta_{E_2}$
at the odd reflection endpoint.

Free spectra contain chiral fermions and reflection
triples contain at least two copies of $E_2$,
whereas exceptional triples contain one.
Linear independence excludes equality.

The exceptional list consists of eight theories.
Their eight tuples of four spin amplitudes are
pairwise distinct, since different NS labels are
separated by $Z_3$ and the two completions of
each label have opposite nonzero Ramond indices.

A finite collection of distinct points in the
compact-open amplitude space is discrete.
Together with the exclusion of accumulation from
the continuous families, this proves isolation.
\end{proof}

\section{Identifications and proof of the classification}
\label{sec:proofmain}

\begin{proposition}
\label{prop:dualities}
For unrestricted positive parameters,
\begin{align*}
 \Ce(t)&\cong\Ce(2/t),&
 \Co(r)&\cong\Co(1/r),\\
 \Refl^\pm(t)&\cong\Refl^\pm(2/t),&
 \SRef(r)&\cong\SRef(1/r).
\end{align*}
\end{proposition}

\begin{proof}
The physical reflection $(p_L,p_R)\mapsto(p_L,-p_R)$
exchanges the light-cone coordinates.
It takes $E_t$ to $E_{2/t}$ and $O_r$ to $O_{1/r}$.

The Lorentzian pairing and charge parities are
preserved. The cocycle reconstruction of
\cref{thm:freeNS} gives an NS OPE isomorphism
including $\bar J\mapsto-\bar J$.
Apply \cref{thm:fullfree}.

For the reflection families use
\eqref{eq:reflectiontrace} and
\cref{thm:fullreflection}.
The signs of the even reflection theories are
preserved by the index.
\end{proof}

\begin{proposition}
\label{prop:endpoint}
There is an isomorphism $\SRef(1)\cong\Ce(2)$.
\end{proposition}

\begin{proof}
Equations \eqref{eq:reflectiontrace} and
\eqref{eq:thetaidentity} give
\[
 Z_{\SRef(1),3}
 =\frac{\cP_3}2
 (2\Theta_{E_2}+\Theta_{O_1}-\Theta_{O_1})
 =\cP_3\Theta_{E_2}.
\]
The spectrum contains one chiral fermion on each
side. Apply \cref{thm:fullfree}.
\end{proof}

\begin{lemma}
\label{lem:separationfinal}
Distinct NS spectral labels in the fundamental
ranges have distinct partition functions.
Within each continuous spectral family the NS
partition function determines the parameter.
\end{lemma}

\begin{proof}
Chiral fermion multiplicity separates free spectra
from fermionless spectra.
The free labels are separated by
\cref{lem:coefficient}.

Equality of fermionless spectra gives
\[
 \sum_{i=1}^3\Theta_{\Lambda_i}
 =\sum_{i=1}^3\Theta_{\Lambda_i'}.
\]
By linear independence the lattice multisets agree.

Reflection triples contain at least two copies
of $E_2$, whereas exceptional triples contain one.
Within the reflection triples the remaining
lattice determines the family and fundamental
parameter. The four exceptional multisets are
pairwise distinct.
\end{proof}

\begin{corollary}[Spectral determination]
\label{cor:spectraldetermination}
The pair $(Z_3,I)$ is a complete set of isomorphism
invariants. Equivalently, two compact unitary
spin SCFTs at $c=3/2$ are isomorphic if and only
if their four spin amplitudes agree.
\end{corollary}

\begin{proof}
By \cref{lem:separationfinal}, equality of $Z_3$
determines the NS label and parameter.
Apply \cref{thm:fullfree,thm:fullreflection,
thm:exceptionalcomplete}.
Whenever two completions occur, their nonzero
indices are opposite.
Finally $Z_4,Z_2$ are determined by $Z_3$ through
\eqref{eq:spinmodular}.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{thm:growth}, the reduced NS spectral
measure has quadratic total-variation growth.
The crystalline-measure theorem
\cite[Theorem 3.1]{EL} and the finite Fourier
classification give \cref{thm:normalform}.

By \cref{lem:fermionnumber} the chiral fermion
multiplicities coincide. If they are positive,
\cref{thm:fullfree} gives precisely $\Ce(t)$ or
$\Co(r)$.

Otherwise \cref{thm:fermionless} gives one of
the six triples of \eqref{eq:spectraltable}.

For a reflection triple the chiral reconstruction
of \cref{thm:chiral,cor:chiral} supplies the Ising
conformal vector. The factorization of
\cref{thm:stripping} gives a free extension.
Branching covariance and extension rigidity
determine the NS products.
By \cref{thm:fullreflection}, the complete
theories are $\Refl^\pm(t)$ and $\SRef(r)$.

For the exceptional triples the maximal chiral
superalgebras are $U^H$, and their bosonizations
have maximal chiral VOAs $A_H$.
The graph-algebra classification and marked
crossed-extension count give the bounds $2,4,2$
by \cref{thm:polybound}.

The constructions of \cref{sec:polyhedral} attain
these bounds. The intrinsic quantum symmetry and
cyclic supercurrent reconstruction identify the
spin algebras by \cref{thm:exceptionalcomplete}.
The exceptional theories are therefore
\[
 \Tet^\pm,\qquad\Octe^\pm,\qquad
 \Octo^\pm,\qquad\Ico^\pm.
\]

Existence of the reference models follows from
\cref{thm:Gaussiansewing,lem:gauging}.
Their indices were computed in
\cref{thm:fullfree,thm:fullreflection,prop:polyindices}.

The identifications follow from
\cref{prop:dualities,prop:endpoint}.
Separation and spectral determination follow from
\cref{lem:separationfinal,cor:spectraldetermination}.
The isolated nature of the exceptional theories
follows from \cref{prop:isolation}.

The Arf self-equivalences of the free families
follow from \cref{thm:fullfree} and that of the
odd reflection family from \cref{lem:oddArf}.
Arf stacking exchanges the two members of each
nonzero-index pair.

This proves the theorem.
\end{proof}

\appendix

\section{The mixed-degeneracy estimate}
\label{app:mixed}

In this appendix we establish the analytic estimate
used in \cref{thm:growth}.

\begin{theorem}
\label{thm:mixed}
Let $\rho$ be the reduced spectral measure
\eqref{eq:rho}, satisfying the bounds of
\cref{prop:rough}, the character difference
identities
\eqref{eq:singledifference}--\eqref{eq:doubledifference}
and the Fourier equations \eqref{eq:selfdual}.
Then
\begin{equation}
 V_{dg}(R)+V_{gd}(R)\ll R^2.
 \label{eq:mixedbound}
\end{equation}
\end{theorem}

We use the localization and square-root
equidistribution argument of
\cite[Sections 2.3--2.5]{EL}.

It suffices to establish the estimate for
$V_{dg}$. The other estimate follows by
interchanging the coordinates.

All implied constants are independent of $R$.
We work with the folded coefficients in the
positive momentum quadrant, whose total variation
agrees with that of the sign-symmetrized measure.

\subsection{The mixed support}

Take $R$ to be a sufficiently large positive
integer and put
\[
 W=V_{dg}(R).
\]
Define
\begin{equation}
 E_R=\left\{
 (a,b):2\leq a,b\leq R,\quad
 a\in\ZZ,\quad b\notin\ZZ,\quad d_{a,b}\ne0
 \right\}.
 \label{eq:ER}
\end{equation}

The two boundary rectangles with $a<2$ or $b<2$
have total variation $O(R^2)$ by
\cref{prop:rough}. Thus
\begin{equation}
 \sum_{(a,b)\in E_R}|d_{a,b}|=W+O(R^2).
 \label{eq:Wboundary}
\end{equation}

The support condition $a^2-b^2\in\ZZ$ implies
\[
 b=\sqrt m,\qquad m\in\ZZ_{>0},
\]
where $m$ is nonsquare.

For the integer $k$ nearest to $b$,
\[
 |b-k|=\frac{|m-k^2|}{b+k}\gg R^{-1}.
\]
Similarly, if $k$ is nearest to $2b$,
\[
 |2b-k|=\frac{|4m-k^2|}{2b+k}\gg R^{-1},
\]
since $4m$ is nonsquare.

Consequently
\begin{equation}
 \dist(b,\ZZ)\gg R^{-1},\qquad
 \dist(2b,\ZZ)\gg R^{-1}.
 \label{eq:rootdistance}
\end{equation}

Distinct positive values of $b$ in $E_R$ are
separated by at least $1/(2R)$.
Integrality of the folded coefficients gives
\begin{equation}
 \#E_R\leq W.
 \label{eq:ERcardinality}
\end{equation}

\subsection{A localized Fourier identity}

Choose an even function
\[
 \psi\in C_c^\infty((-1,1)),\qquad
 0\leq\psi\leq1,\qquad\psi(0)=1,
\]
and put $\beta=R^3$.

For $(a,b)\in E_R$, an integer $1\leq n\leq R$
and $\xi>0$, define
\begin{equation}
 G_{a,b}(x,y)=
 \psi(\beta(x-a))\psi(\beta(y-b))
 \cos(2\pi\xi(y-b)).
 \label{eq:Gtest}
\end{equation}

Let $c_0=1$, $c_{-1}=c_1=-1/2$ and form
\begin{equation}
 F_{a,b}(x,y)=
 \sum_{\sigma,\tau=\pm1}
 \sum_{s=0}^1\sum_{t=-1}^1
 (-1)^sc_t
 G_{a,b}(\sigma x-sn,\tau y-t).
 \label{eq:Ftest}
\end{equation}

For this computation use
\[
 (\sF_Lf)(u,v)=
 \int_{\RR^2}e^{2\pi\ii(xu-yv)}
 f(x,y)\dd x\dd y,
 \qquad
 \widehat\psi(u)=\int_{\RR}
 e^{2\pi\ii ux}\psi(x)\dd x.
\]
Since $\rho$ is invariant under simultaneous
inversion, $\sF_L\rho=\rho$.

The transform of \eqref{eq:Gtest} is
\begin{align*}
 \sF_LG_{a,b}(u,v)
 ={}&
 \frac{e^{2\pi\ii(au-bv)}}{2\beta^2}
 \widehat\psi(u/\beta)\\
 &\times
 \left[
 \widehat\psi((v-\xi)/\beta)
 +\widehat\psi((v+\xi)/\beta)
 \right].
\end{align*}

Summing the reflections and translations, using
\[
 \cos(2\pi au)-\cos(2\pi(a+n)u)
 =2\sin(\pi nu)\sin(\pi(2a+n)u)
\]
and $1-\cos(2\pi v)=2\sin^2(\pi v)$, gives
\begin{align}
 \sF_LF_{a,b}(u,v)
 ={}&
 \frac8{\beta^2}
 \sin(\pi nu)\sin(\pi(2a+n)u)
 \cos(2\pi bv)\sin^2(\pi v)
 \nonumber\\
 &\times\widehat\psi(u/\beta)
 \left[
 \widehat\psi((v-\xi)/\beta)
 +\widehat\psi((v+\xi)/\beta)
 \right].
 \label{eq:testtransform}
\end{align}

In particular,
\begin{equation}
 \sF_LF_{a,b}(u,v)=0
 \quad\text{if }u\in\ZZ\text{ or }v\in\ZZ.
 \label{eq:Fourierzeros}
\end{equation}
Only the generic--generic part contributes on
the Fourier side.

On the original side, the positive-quadrant bump
centers are
\[
 (a+sn,b+t),\qquad
 s=0,1,\quad t=-1,0,1.
\]

For $t=\pm1$ the central norm is
\[
 (a+sn)^2-(b+t)^2
 =(a+sn)^2-b^2-1-2tb.
\]
By \eqref{eq:rootdistance} its distance from
$\ZZ$ is $\gg R^{-1}$.

Across the support of a bump the Lorentzian norm
varies by
\[
 O(R\beta^{-1}+\beta^{-2})=O(R^{-2}).
\]
Thus the translated bumps with $t=\pm1$ contain
no point satisfying \eqref{eq:selfdual}.

For $t=0$, no point in a bump has integral
second coordinate. If its first coordinate is
integral, that coordinate must equal $a+sn$.
The support condition forces its second coordinate
to be the square root of an integer.

Separation of the square roots shows that the
only such point is $(a+sn,b)$.

The test functions are separately even, so the
pairings can be evaluated against the folded
coefficients.

Fourier self-duality gives
\begin{equation}
 d_{a,b}-d_{a+n,b}
 =
 \sum_{\substack{u,v\geq0\\gg}}
 d_{u,v}\sF_LF_{a,b}(u,v)-\mathcal E_{a,b},
 \label{eq:testidentity}
\end{equation}
where $\mathcal E_{a,b}$ is the contribution of
generic atoms to the original-side bumps.

For fixed $n$ the supports have bounded overlap:
the first centers are integral and the second
centers are separated by $\gg R^{-1}$ in each
of the finitely many translation families.

All supports lie in a rectangle of side $O(R)$.
The generic bound of \cref{prop:rough} gives
\begin{equation}
 \sum_{(a,b)\in E_R}|\mathcal E_{a,b}|\ll R^2,
 \label{eq:genericerror}
\end{equation}
uniformly in $n,\xi$.

\subsection{Choosing the translation}

The single-difference formula gives
\begin{equation}
 \sum_{n=1}^R d_{a+n,b}
 =D_{a+R,b}-D_{a,b}.
 \label{eq:telescoping}
\end{equation}

For complex numbers $x,y_1,\ldots,y_R$,
\[
 \frac1R\sum_{n=1}^R|x-y_n|
 \geq |x|-\frac1R\left|\sum_{n=1}^Ry_n\right|.
\]
Apply this with $x=d_{a,b}$ and $y_n=d_{a+n,b}$.

Summing over $E_R$ and using
\eqref{eq:telescoping} yields
\begin{align}
 &\frac1R\sum_{n=1}^R
 \sum_{(a,b)\in E_R}|d_{a,b}-d_{a+n,b}|
 \nonumber\\
 &\qquad\geq
 \sum_{(a,b)\in E_R}|d_{a,b}|
 -\frac1R\sum_{(a,b)\in E_R}
 (D_{a+R,b}+D_{a,b}).
 \label{eq:translationaverage}
\end{align}

The two sums of irreducible multiplicities in
the last term are $O(R^3)$ by \cref{prop:rough}.
Together with \eqref{eq:Wboundary}, this gives
an $n\in\{1,\ldots,R\}$ such that
\begin{equation}
 \sum_{(a,b)\in E_R}|d_{a,b}-d_{a+n,b}|
 \geq W-CR^2.
 \label{eq:goodtranslation}
\end{equation}

Fix this $n$ and put
\[
 \epsilon_{a,b}=\sgn(d_{a,b}-d_{a+n,b}),
 \qquad \sgn(0)=0.
\]
Define
\begin{equation}
 \Psi(u,v)=\sum_{(a,b)\in E_R}
 \epsilon_{a,b}
 \sin(\pi(2a+n)u)\cos(2\pi bv).
 \label{eq:Psi}
\end{equation}

The function is two-periodic in $u$, and
\begin{align}
 |\Psi(u,v)|&\leq W,
 \label{eq:Psitrivial}\\
 |\partial_u\Psi(u,v)|+
 |\partial_v\Psi(u,v)|&\ll RW
 \label{eq:Psiderivative}
\end{align}
by \eqref{eq:ERcardinality}.

Multiply \eqref{eq:testidentity} by
$\epsilon_{a,b}$ and sum over $E_R$.

The generic coefficients are nonnegative and
$\widehat\psi$ is rapidly decreasing.
For $v,\xi\geq0$,
\[
 1+\frac{v+\xi}{\beta}
 \geq1+\frac{|v-\xi|}{\beta}.
\]
Equations \eqref{eq:testtransform},
\eqref{eq:genericerror} and
\eqref{eq:goodtranslation} imply
\begin{equation}
\begin{split}
 W\leq{}&CR^2+
 C\beta^{-2}\sum_{\substack{u,v\geq0\\gg}}
 d_{u,v}\left(1+\frac u\beta\right)^{-5}\\
 &\hspace{17mm}\times
 \left(1+\frac{|v-\xi|}{\beta}\right)^{-5}
 |\Psi(u,v)|.
\end{split}
\label{eq:basicmixed}
\end{equation}
This holds for every $\xi>0$ with the same $\Psi$.

\subsection{Localization in the second Fourier coordinate}

Fix a sufficiently large constant $B\geq4$,
independent of $R$, and put
\[
 \xi_\ell=B\beta\ell,\qquad\ell\in\ZZ_{>0}.
\]
Define
\begin{equation}
 A_\ell=
 \sum_{\substack{u,v\geq0\\gg}}
 d_{u,v}
 \left(1+\frac u\beta\right)^{-3}
 \left(1+\frac{|v-B\beta\ell|}{\beta}\right)^{-3}.
 \label{eq:Al}
\end{equation}

\begin{lemma}
\label{lem:Alaverage}
Uniformly for integers $M\geq1$,
\[
 \sum_{\ell=1}^M A_\ell\ll MB\beta^2.
\]
\end{lemma}

\begin{proof}
For $v\leq2MB\beta$ the separated centers give
\[
 \sum_{\ell=1}^M
 \left(1+\frac{|v-B\beta\ell|}{\beta}\right)^{-3}
 \ll1.
\]
A dyadic decomposition in $u$ gives
\begin{align*}
 &\sum_{\substack{gg\\v\leq2MB\beta}}
 d_{u,v}(1+u/\beta)^{-3}\\
 &\qquad\ll
 \sum_{j\geq0}2^{-3j}(2^j\beta)(MB\beta)
 \ll MB\beta^2.
\end{align*}

For $v>2MB\beta$, we have
$|v-B\beta\ell|\geq v/2$ for all $1\leq\ell\leq M$.
Thus the summed weight is $\ll M(1+v/\beta)^{-3}$.

A double dyadic decomposition using the generic
rectangular bound gives
\[
 \sum_{gg}d_{u,v}
 (1+u/\beta)^{-3}(1+v/\beta)^{-3}
 \ll\beta^2.
\]
The tail contributes $O(M\beta^2)$.
\end{proof}

By \cref{lem:Alaverage}, there is a constant $C_1$
such that at least half the integers in every
initial interval $\{1,\ldots,M\}$ satisfy
\begin{equation}
 A_\ell\leq C_1 B\beta^2.
 \label{eq:goodheight}
\end{equation}
Call such indices good.

For a good $\ell$, split \eqref{eq:basicmixed}
into the strip
\[
 |v-\xi_\ell|\leq B\beta/4
\]
and its complement.

On the complement the two additional decay powers
and \eqref{eq:Psitrivial} bound the contribution by
\[
 C\beta^{-2}B^{-2}WA_\ell\ll B^{-1}W.
\]
Choose $B$ large enough to absorb this term.

On the strip, discard the additional decay powers
and use \eqref{eq:goodheight}. Periodicity in $u$
gives
\begin{equation}
 W\leq C_2R^2+C_3B
 \max_{\substack{0\leq u\leq2\\
 |v-\xi_\ell|\leq B\beta/4}}
 |\Psi(u,v)|.
 \label{eq:stripmaximum}
\end{equation}

We may assume
\begin{equation}
 W>2C_2R^2.
 \label{eq:largeW}
\end{equation}

For every good $\ell$ choose a point
$(u_\ell,v_\ell)$ attaining the strip maximum.
Then
\[
 |\Psi(u_\ell,v_\ell)|\geq\kappa W,
 \qquad \kappa=(2C_3B)^{-1}.
\]

By \eqref{eq:Psiderivative}, there exists $c_*>0$
such that $|\Psi(u,v)|\geq\kappa W/2$ whenever
\[
 |u-u_\ell|_{\RR/2\ZZ}\leq c_*R^{-1},
 \qquad |v-v_\ell|\leq c_*R^{-1}.
\]

These rectangles have area $\gg R^{-2}$.
They are disjoint for distinct good indices since
\[
 |v_\ell-v_{\ell'}|
 \geq B\beta|\ell-\ell'|-B\beta/2
 \geq B\beta/2.
\]

For $T\geq4B\beta$ take
\[
 M=\left\lfloor\frac{T}{B\beta}\right\rfloor-1.
\]
At least $M/2$ of the indices up to $M$ are good.
For sufficiently large $R$, their rectangles lie
in $(\RR/2\ZZ)\times[0,T]$.
Their total area is $\gg T/(B\beta R^2)$.

Since $B$ is fixed,
\begin{equation}
\begin{split}
 &\liminf_{T\to\infty}\frac1{2T}
 \vol\Bigl\{
 (u,v)\in[0,2]\times[0,T]:
 |\Psi(u,v)|\geq\kappa W/2
 \Bigr\}\\
 &\hspace{40mm}\gg
 \frac1{\beta R^2}=R^{-5}.
\end{split}
\label{eq:densitylower}
\end{equation}

\subsection{Equidistribution of the square roots}

Every second coordinate in $E_R$ has a unique
expression $b=j\sqrt s$, with $j\in\ZZ_{>0}$
and $s\geq2$ squarefree.

Let $\mathfrak S_R$ be the finite set of squarefree
parts occurring in $E_R$.
For each $s\in\mathfrak S_R$ define
\[
 \Phi_s(u,z)=
 \sum_{(a,j\sqrt s)\in E_R}
 \epsilon_{a,j\sqrt s}
 \sin(\pi(2a+n)u)\cos(2\pi jz).
\]
Then
\[
 \Psi(u,v)=\sum_{s\in\mathfrak S_R}
 \Phi_s(u,\sqrt s\,v).
\]

Distinct squarefree radicals are linearly independent
over $\QQ$. Indeed, in the multiquadratic extension
generated by the square roots of the primes dividing
the elements of $\mathfrak S_R$, the radicals belong
to distinct character spaces of the sign-change
Galois group.

Thus the flow
\[
 v\longmapsto(\sqrt s\,v\bmod1)_{s\in\mathfrak S_R}
\]
is equidistributed on $\TT^{\mathfrak S_R}$.

For every nonzero integer vector $(k_s)_s$,
\[
 \frac1T\int_0^T
 \exp\left(2\pi\ii v\sum_sk_s\sqrt s\right)
 \dd v\longrightarrow0.
\]
Uniform approximation by trigonometric polynomials
proves the statement for continuous functions.

Here $R$ is fixed when the averaging length tends
to infinity.

Let $(U_s)_{s\in\mathfrak S_R}$ be independent
uniform random variables on $\TT$.
For every bounded continuous real function $f$,
equidistribution and dominated convergence in $u$
give
\begin{equation}
\begin{split}
 &\lim_{T\to\infty}\frac1{2T}
 \int_0^2\dd u\int_0^T\dd v\,f(\Psi(u,v))\\
 &\qquad=
 \frac12\int_0^2
 \mathbb E f\left(\sum_s\Phi_s(u,U_s)\right)\dd u.
\end{split}
\label{eq:equidistribution}
\end{equation}

\subsection{Exponential concentration}

For fixed $u$ put $Y_s=\Phi_s(u,U_s)$.
These variables are independent and centered.

There are at most $R$ choices of $a$ and at most
$R$ choices of $j$ for a given squarefree part.
Thus
\begin{equation}
 |Y_s|\leq CR^2.
 \label{eq:variablebound}
\end{equation}

Cosine orthogonality gives
\[
 \mathbb EY_s^2
 =
 \frac12\sum_j
 \left(
 \sum_{\substack{a\\(a,j\sqrt s)\in E_R}}
 \epsilon_{a,j\sqrt s}\sin(\pi(2a+n)u)
 \right)^2.
\]
Cauchy--Schwarz and \eqref{eq:ERcardinality}
therefore imply
\begin{equation}
 \sum_s\mathbb EY_s^2\ll RW.
 \label{eq:variance}
\end{equation}

For any centered random variable $Y$ with
$|Y|\leq A$ and $t\geq0$,
\begin{equation}
 \mathbb Ee^{tY}\leq
 \exp\left[
 \frac{\mathbb EY^2}{A^2}(e^{tA}-1-tA)
 \right].
 \label{eq:exponential}
\end{equation}
Indeed, $|\mathbb EY^k|\leq A^{k-2}\mathbb EY^2$
for $k\geq2$, so expansion of the exponential
and $1+x\leq e^x$ give the result.

Take
\[
 A=C_4R^2,\qquad t=\frac{\log R}{A},
\]
with $C_4$ large enough for
\eqref{eq:variablebound}.

Exponential Markov inequality, independence and
\eqref{eq:exponential} give
\begin{align*}
 \mathbb P\left(\sum_sY_s\geq\frac{\kappa W}{4}\right)
 &\leq
 \exp\left[
 -\frac{\kappa tW}{4}
 +\frac{e^{tA}-1-tA}{A^2}
 \sum_s\mathbb EY_s^2
 \right]\\
 &\leq
 \exp\left[
 -\frac{\kappa W\log R}{4C_4R^2}
 +C_5\frac W{R^2}
 \right].
\end{align*}
Here $e^{tA}=R$ and we used \eqref{eq:variance}.

For sufficiently large $R$, applying the same
estimate to $-Y_s$ gives
\begin{equation}
 \mathbb P\left(
 \left|\sum_sY_s\right|\geq\frac{\kappa W}{4}
 \right)
 \leq2\exp\left[-c\frac W{R^2}\log R\right]
 \label{eq:tailbound}
\end{equation}
with a constant $c>0$ independent of $u,R$.

\subsection{Conclusion}

Choose a continuous $f:\RR\to[0,1]$ vanishing
on $[-\kappa W/4,\kappa W/4]$ and equal to one
outside $(-\kappa W/2,\kappa W/2)$.

By \eqref{eq:densitylower},
\[
 \liminf_{T\to\infty}\frac1{2T}
 \int_0^2\dd u\int_0^T\dd v\,f(\Psi(u,v))
 \gg R^{-5}.
\]
By \eqref{eq:equidistribution} and
\eqref{eq:tailbound} the same quantity is at most
\[
 2\exp\left[-c\frac W{R^2}\log R\right].
\]
Therefore
\[
 c_6R^{-5}
 \leq2\exp\left[-c\frac W{R^2}\log R\right].
\]
Taking logarithms,
\[
 c\frac W{R^2}\log R
 \leq5\log R+\log(2/c_6).
\]
Thus $W\ll R^2$.

This establishes the estimate under
\eqref{eq:largeW}. The complementary case already
satisfies the same bound.

Interchanging the coordinates gives
$V_{gd}(R)\ll R^2$.
The Fourier transform changes to its inverse under
this interchange, which has the same action on
the separately even measure.

Monotonicity extends the estimate from integral
$R$ to all real $R\geq1$.
This proves \cref{thm:mixed}.
\qed

\section{The spin amplitudes of the classified spectra}
\label{app:amplitudes}

For an integral unimodular lattice $\Lambda$ define
\begin{align}
 \Theta_\Lambda^{(3)}
 &=
 \sum_{\lambda\in\Lambda}
 q^{p_L(\lambda)^2/2}\bar q^{p_R(\lambda)^2/2},
 \label{eq:Theta3appendix}\\
 \Theta_\Lambda^{(4)}
 &=
 \sum_{\lambda\in\Lambda}
 (-1)^{B(\lambda,\lambda)}
 q^{p_L(\lambda)^2/2}\bar q^{p_R(\lambda)^2/2},
 \label{eq:Theta4appendix}\\
 \Theta_\Lambda^{(2)}
 &=
 \sum_{\lambda\in\Lambda+w_\Lambda/2}
 q^{p_L(\lambda)^2/2}\bar q^{p_R(\lambda)^2/2}.
 \label{eq:Theta2appendix}
\end{align}

For $i=2,3,4$, put
\begin{equation}
 \cS_i(\Lambda_1,\Lambda_2,\Lambda_3)
 =
 \frac12\left(
 \sum_{a=1}^3\Theta_{\Lambda_a}^{(i)}
 -\Theta_{O_1}^{(i)}
 \right).
 \label{eq:spintriples}
\end{equation}

The complete torus amplitudes are
\begin{equation}
\begin{array}{c|c|c}
\text{Theory}&Z_i/\cP_i,\quad i=2,3,4&Z_1\\ \hline
\Ce(t)&\Theta_{E_t}^{(i)}&0\\[1mm]
\Co(r)&\Theta_{O_r}^{(i)}&0\\[1mm]
\Refl^\pm(t)&\cS_i(E_2,E_2,E_t)&\pm3\\[1mm]
\SRef(r)&\cS_i(E_2,E_2,O_r)&0\\[1mm]
\Tet^\pm&\cS_i(E_2,O_3,O_3)&\pm1\\[1mm]
\Octe^\pm&\cS_i(E_2,O_3,E_4)&\pm2\\[1mm]
\Octo^\pm&\cS_i(E_2,O_3,O_2)&\pm1\\[1mm]
\Ico^\pm&\cS_i(E_2,O_3,O_5)&\pm1
\end{array}
\label{eq:allamplitudes}
\end{equation}
where $\cP_i=|\vartheta_i|/|\eta|^3$.

\subsection{Characteristic cosets}

The characteristic vector of an even lattice may
be chosen to vanish.

For the odd family $O_r$, an explicit characteristic
vector in light-cone coordinates is
\begin{equation}
 w_{O_r}=(2r,0).
 \label{eq:oddcharacteristic}
\end{equation}
Indeed, for $\lambda=(ra,b/r)$ with
$a\equiv b\pmod2$,
\[
 B(w_{O_r},\lambda)
 =b\equiv ab=B(\lambda,\lambda)\pmod2.
\]

Consequently
\begin{equation}
 O_r+w_{O_r}/2
 =
 \{(ra,b/r):a,b\in\ZZ,\quad
 a\not\equiv b\pmod2\}.
 \label{eq:oddshadow}
\end{equation}
The shifted parity condition excludes the origin.

The characteristic coset is independent of the
choice of representative of the characteristic
vector modulo $2\Lambda$.

\subsection{Reflection amplitudes}

For the reflection spectra write
\[
 x_i=|\vartheta_i/\eta|,\qquad
 A_\Lambda^{(i)}
 =\frac{\Theta_\Lambda^{(i)}}{|\eta|^2}.
\]

The even-spin amplitudes are
\begin{align}
 Z_3&=\frac12x_3A_\Lambda^{(3)}
 +\frac{x_4}{x_2}+\frac{x_2}{x_4},
 \label{eq:reflectionZ3}\\
 Z_4&=\frac12x_4A_\Lambda^{(4)}
 +\frac{x_3}{x_2}+\frac{x_2}{x_3},
 \label{eq:reflectionZ4}\\
 Z_2&=\frac12x_2A_\Lambda^{(2)}
 +\frac{x_3}{x_4}+\frac{x_4}{x_3}.
 \label{eq:reflectionZ2}
\end{align}

Equation \eqref{eq:reflectionZ3} follows from
\cref{lem:reflectiontrace} and $x_2x_3x_4=2$.

The $T$ transformation exchanges $x_3,x_4$,
preserves $x_2$ and inserts the characteristic
lattice sign, giving \eqref{eq:reflectionZ4}.

The $S$ transformation exchanges $x_2,x_4$ and
preserves $x_3$. The lattice contribution
transforms by \cref{prop:Rshift}, giving
\eqref{eq:reflectionZ2}.

\subsection{Ramond ground-state parities}

Let
\[
 N_{\Ram}^{0,+}=\dim(\cH_{\Ram}^0)^+,\qquad
 N_{\Ram}^{0,-}=\dim(\cH_{\Ram}^0)^-.
\]
By \cref{lem:index},
\[
 N_{\Ram}^{0,\pm}
 =\frac12(N_{\Ram}^0\pm I).
\]

In the fundamental parameter ranges,
\begin{equation}
\begin{array}{c|cc}
\text{Theory}&N_{\Ram}^{0,+}&N_{\Ram}^{0,-}\\ \hline
\Ce(t)&1&1\\
\Co(r)&0&0\\
\Refl^+(t)&3&0\\
\Refl^-(t)&0&3\\
\SRef(r)&1&1\\
\Tet^+,\ \Octo^+,\ \Ico^+&1&0\\
\Tet^-,\ \Octo^-,\ \Ico^-&0&1\\
\Octe^+&2&0\\
\Octe^-&0&2
\end{array}
\label{eq:groundparities}
\end{equation}
Arf stacking interchanges the two columns and
preserves the three even-spin amplitudes.

\section{Equivariant Gaussian sewing}
\label{app:Gaussian}

We construct the Gaussian theories used in
\cref{sec:free,sec:reflection,sec:polyhedral}.

All boundary coordinates are cylindrical
coordinates of circumference $2\pi$.
Metrics and flat connections have product
structure on the boundary collars.

Write $\det_\zeta'$ for the zeta determinant
with zero eigenvalues omitted and
$\det_{\mathrm F}$ for the Fredholm determinant.

\begin{theorem}[Equivariant Gaussian sewing]
\label{thm:Gaussiansewing}
The following Gaussian constructions give unitary
sewing theories with discrete positive-energy
circle spectra and convergent thermal traces.

\begin{enumerate}[label=(\roman*)]
\item
The compact boson of action
\eqref{eq:Gaussianbosonaction}, coupled to flat
affine circle bundles with transition functions
generated by half-period translation and inversion.

\item
The nonchiral real Majorana field with coefficients
in a flat real orthogonal bundle of rank $d$ with
finite holonomy on a spin surface.
\end{enumerate}

Their central charges are respectively $(1,1)$
and $(d/2,d/2)$.

The constructions are natural under isomorphisms
of the background bundles and parametrized surfaces.

They assign locally bounded Hilbert tensors to
collared surfaces, satisfy sewing and self-sewing,
and give locally normally convergent energy
expansions in strict sewing domains.

The fermionic construction includes bounding and
nonbounding spin boundaries and the Clifford zero
modes of the periodic directions.
\end{theorem}

\subsection{Bosonic boundary data}

Rescale the compact field by
\[
 \phi=\frac{X}{\sqrt{4\pi}},\qquad
 \ell=\sqrt\pi\,t.
\]
The period of $\phi$ is $\ell$ and its action is
\[
 S(\phi)=\frac12\int_\Sigma|d\phi|^2.
\]

Let $a,b$ denote inversion and half-translation
backgrounds. Write $L_a$ for the real sign line
and $\ZZ_a$ for its integral local system.

Local real representatives satisfy
\[
 \phi_i=(-1)^{a_{ij}}\phi_j+\frac{\ell}{2}n_{ij},
 \qquad n_{ij}\equiv b_{ij}\pmod2,
\]
with the twisted cocycle relation of
\cref{lem:affinecircle}.

On a parametrized boundary circle with holonomy
$(a,b)$, a real lift satisfies
\begin{equation}
 \phi(\theta+2\pi)
 =
 (-1)^a\phi(\theta)+\ell(k+b/2),
 \qquad k\in\ZZ.
 \label{eq:affineboundary}
\end{equation}

For $a=0$, choose the reference lift
\[
 \phi_{k,b}(\theta)
 =\frac{\ell}{2\pi}(k+b/2)\theta.
\]
The remaining fluctuation is periodic.
Its constant Fourier coefficient is defined modulo
$\ell\sqrt{2\pi}$ in the orthonormal Fourier basis.

For $a=1$, changing the real lift changes $k$ by
an even integer.
There are two components, labelled by $k\bmod2$.
Subtracting $\ell(k+b/2)/2$ leaves an antiperiodic
fluctuation.

Let $A=\sqrt{-\nabla_\theta^2}$ on the boundary
fluctuations. Choose a real orthonormal eigenbasis
on the complement of its kernel, with positive
eigenvalues $r$ counted with multiplicity.

The Gaussian boundary measure is
\begin{equation}
 d\nu_A(x)=
 \prod_{r>0}\left(\frac r\pi\right)^{1/2}
 e^{-rx_r^2}\,dx_r.
 \label{eq:boundaryGaussian}
\end{equation}
It is supported in $H^{-s}$ for every $s>0$ since
\[
 \sum_{r>0}\frac{(1+r^2)^{-s}}{2r}<\infty.
\]

Use $dx_0/\sqrt{2\pi}$ on each periodic
constant-mode circle and counting measure on the
discrete winding labels.

The boundary Hilbert space is the corresponding
$L^2$ space with orthogonal direct sum over the
components in \eqref{eq:affineboundary}.
The Hermite basis identifies the nonzero-mode
space with the symmetric oscillator Fock space.

\subsection{Relative harmonic representatives}

For a connected surface $\Sigma$ with nonempty
boundary and smooth boundary data $f$, the set
$\cW_\Sigma(f)$ of relative homotopy classes of
extending sections is empty or a torsor for
$H^1(\Sigma,\partial\Sigma;\ZZ_a)$.

For $w\in\cW_\Sigma(f)$, let $\phi_w(f)$ denote
its harmonic representative with prescribed
boundary values. In a fixed relative class the
difference of extensions is a single-valued
section of $L_a$ vanishing on the boundary.
Energy minimization is the invertible Dirichlet
problem for the flat Laplacian.

Put
\[
 S_w(f)=\frac12\|d\phi_w(f)\|_{L^2(\Sigma)}^2.
\]
Let $N_\Sigma$ be the Dirichlet-to-Neumann
operator on the boundary sign line.

For a reference boundary value $f_0$ and
single-valued fluctuation $x$,
\begin{equation}
 S_w(f_0+x)=
 S_w(f_0)+\langle l_w,x\rangle
 +\frac12\langle x,N_\Sigma x\rangle,
 \label{eq:harmonicenergy}
\end{equation}
where $l_w$ is the normal derivative of the
reference harmonic section.

The operator $N_\Sigma$ is nonnegative and
self-adjoint. Its kernel consists of restrictions
of parallel sections.

The product collars give
\begin{equation}
 N_\Sigma=A+K_\Sigma,\qquad
 K_\Sigma\text{ smoothing},
 \label{eq:DNsmoothing}
\end{equation}
where $A$ is the direct sum of the circle
operators.

Indeed, cutting a cylinder at distance $s>0$
gives the frequency-$r$ Dirichlet-to-Neumann
matrix
\[
 r\begin{pmatrix}
 \coth(sr)&-\operatorname{csch}(sr)\\
 -\operatorname{csch}(sr)&\coth(sr)
 \end{pmatrix}.
\]
The diagonal difference from $r$ and the
off-diagonal entries decay exponentially.
Taking the Schur complement with the remaining
surface gives \eqref{eq:DNsmoothing}.
Constant modes form a finite-dimensional summand.

The relative winding group is finitely generated.
In a basis of its free part the harmonic
differential depends affinely on the winding
coordinates. Its quadratic energy is positive
definite by uniqueness of relative harmonic
representatives in real cohomology.
Torsion classes are retained as separate summands.

\subsection{The bosonic surface tensor}

For a surface without closed components define
\begin{equation}
\begin{split}
 T_\Sigma(f_0+x)
 ={}&
 (\det_\zeta\Delta_{\Sigma,D})^{-1/2}
 (\det_\zeta'2A)^{-1/4}\\
 &\times
 \sum_{w\in\cW_\Sigma(f_0)}
 \exp\left\{-S_w(f_0+x)
 +\frac12\langle x,Ax\rangle\right\}.
\end{split}
\label{eq:bosonboundarytensor}
\end{equation}
Here $\Delta_{\Sigma,D}$ is the Dirichlet Laplacian
on $L_a$, $f_0$ contains the constant coordinates
and reference winding configuration, and $x$
has only nonzero modes.

The exponent means the finite expression
\begin{equation}
 -S_w(f_0)-\langle l_w,x\rangle
 -\frac12\langle x,K_\Sigma x\rangle.
 \label{eq:renormalizedGaussian}
\end{equation}
It is defined on distributional boundary data
because $K_\Sigma$ is smoothing and $l_w$ is smooth.

The linear term grows at most linearly in the
free winding coordinates. The positive quadratic
energy gives absolute convergence of the winding
sum. Changing real lifts permutes its summands.

For a closed connected surface define
\begin{equation}
 Z_\Sigma=v_\Sigma
 (\det_\zeta'\Delta_\Sigma)^{-1/2}
 \sum_{w\in\cW_\Sigma}e^{-S_w},
 \label{eq:closedboson}
\end{equation}
where the sum is zero for an obstructed background,
and
\begin{equation}
 v_\Sigma=
 \begin{cases}
 \ell\sqrt{\operatorname{Area}(\Sigma)/(2\pi)},
 &L_a\text{ trivial},\\
 1,&L_a\text{ nontrivial}.
 \end{cases}
 \label{eq:constantmodevolume}
\end{equation}
The first factor is the volume of the constant-mode
circle in the normalized real eigenfunction
coordinate.

For disconnected surfaces take tensor products
and products of the closed factors.

\begin{lemma}[Unfolding the winding sum]
\label{lem:windingunfolding}
Let $M=X\cup_\Gamma\overline Y$ be obtained by
identifying all boundary circles of surfaces
without closed components.

Fix compatible affine backgrounds and put
\[
 V_0=H^0(\Gamma;L_a),\qquad
 \Lambda_\Gamma=\ell H^0(\Gamma;\ZZ_a),
\]
using the boundary $L^2$ metric. Define
\[
 \Lambda_M=\ell\,\im\bigl(
 H^0(M;\ZZ_a)\to H^0(\Gamma;\ZZ_a)\bigr).
\]

For a fixed global section class, the compatible
pairs of relative classes at fixed boundary data
form a torsor for $\Lambda_\Gamma/\Lambda_M$.

For a representative integrand $F$ with the
nonconstant fluctuations fixed or integrated,
$F$ is $\Lambda_M$-periodic and
\begin{equation}
 \sum_{\lambda\in\Lambda_\Gamma/\Lambda_M}
 \int_{\mathcal D_\Gamma}F(x+\lambda)\,d\mu_0(x)
 =
 \int_{V_0/\Lambda_M}F(x)\,d\mu_0(x),
 \label{eq:windingunfolding}
\end{equation}
where $\mathcal D_\Gamma$ is a measurable
fundamental domain for $\Lambda_\Gamma$ and
$d\mu_0$ is normalized constant-coordinate measure.
The identity holds for nonnegative or absolutely
integrable integrands.
\end{lemma}

\begin{proof}
The cohomology sequence of $(M,\Gamma)$ and
excision give
\begin{align*}
 H^0(M;\ZZ_a)&\to H^0(\Gamma;\ZZ_a)
 \xrightarrow{\partial}
 H^1(X,\partial X;\ZZ_a)\\
 &\hspace{12mm}\oplus
 H^1(\overline Y,\partial\overline Y;\ZZ_a)\\
 &\to H^1(M;\ZZ_a)\to H^1(\Gamma;\ZZ_a).
\end{align*}

Choose a reference global section in a nonempty
affine sector. Differences of section classes
are described by this sequence.

The last map records the boundary winding
component, including the discrete components
on inversion-twisted circles.

For each fixed global class the fibre of the
relative-to-absolute map is a torsor for
$\im\partial$, canonically isomorphic to
$H^0(\Gamma;\ZZ_a)/\im H^0(M;\ZZ_a)$.

The connecting map is realized by changing the
real lift of a common boundary section by an
integral parallel boundary section.

This shifts its constant boundary coordinate by
$\lambda\in\Lambda_\Gamma$.
Choose the sign of $\partial$ so that the
integrand in the shifted class is $F(x+\lambda)$.

A shift by $\Lambda_M$ changes only the global
real lift and preserves the harmonic energy.

For a set of representatives of
$\Lambda_\Gamma/\Lambda_M$, the translates
$\mathcal D_\Gamma+\lambda$ are disjoint up to
null sets and their union is a fundamental domain
for $\Lambda_M$ in $V_0$.

Translation invariance of the measure and Tonelli's
theorem, or absolute convergence, give
\eqref{eq:windingunfolding}.

The exact sequence is taken over $\ZZ_a$.
Distinct torsion classes are therefore included
with their full multiplicities.
\end{proof}

\begin{lemma}[Gaussian boundary integration]
\label{lem:Gaussianintegration}
For compatible collared surfaces $X,Y$ with
identified parametrized boundaries,
\begin{equation}
 \langle T_Y,T_X\rangle
 =Z_{X\cup_{\partial}\overline Y}.
 \label{eq:bosoncompletegluing}
\end{equation}
In particular $T_X$ is a Hilbert tensor with
\[
 \|T_X\|^2=Z_{X\cup_{\partial}\overline X}.
\]
\end{lemma}

\begin{proof}
For fixed compatible relative winding labels, the
Hessian in the common boundary fluctuation is
\[
 R=N_X+N_{\overline Y}=2A+K
\]
with $K$ smoothing by \eqref{eq:DNsmoothing}.

The two factors $\exp(\langle x,Ax\rangle/2)$
cancel the Gaussian density in the boundary
integral.

First suppose $A,R$ are invertible. Put
\[
 B=(2A)^{-1/2}K(2A)^{-1/2}.
\]
Then $B$ is trace class and $\one+B$ is strictly
positive. Gaussian integration gives
\[
 \int e^{-\langle x,Kx\rangle/2}\,d\nu_A(x)
 =\det_{\mathrm F}(\one+B)^{-1/2}.
\]

Indeed, diagonalize the compact self-adjoint
operator $B$ in standard Gaussian coordinates.
The one-dimensional integrals converge in product
since $\sum_j|\lambda_j(B)|<\infty$ and the
numbers $1+\lambda_j(B)$ are bounded below by
a positive constant.

The smoothing-perturbation comparison is
\begin{equation}
 \frac{\det_\zeta(2A+uK)}{\det_\zeta(2A)}
 =\det_{\mathrm F}(\one+uB),
 \qquad0\leq u\leq1.
 \label{eq:smoothingdet}
\end{equation}
The interpolating operators are positive.
Since $K$ is smoothing,
\[
 \frac{d}{du}\log\det_\zeta(2A+uK)
 =\Tr((2A+uK)^{-1}K).
\]
On the Fredholm side,
\[
 \frac{d}{du}\log\det_{\mathrm F}(\one+uB)
 =\Tr((\one+uB)^{-1}B)
 =\Tr((2A+uK)^{-1}K).
\]
Both logarithmic ratios vanish at $u=0$.
Taking the inverse square root at $u=1$ gives
\[
 (\det_\zeta2A)^{-1/2}
 \det_{\mathrm F}(\one+B)^{-1/2}
 =(\det_\zeta R)^{-1/2}.
\]

When $A$ has a kernel, perform this calculation
on its orthogonal complement and retain the
finite-dimensional Schur complement on its kernel.

The smooth linear terms in \eqref{eq:harmonicenergy}
give a Gaussian mean shift. Their contribution is
the difference between the initial harmonic energy
sum and its minimum over common boundary values.

At this minimum the normal derivatives match with
opposite signs. The minimizing sections therefore
glue to the harmonic section on the sewn surface.

For an invertible glued Laplacian, the BFK formula
\cite[Corollary 1.3]{LeeBFK} gives
\begin{equation}
 \det_\zeta\Delta_M
 =
 \det_\zeta\Delta_{X,D}
 \det_\zeta\Delta_{\overline Y,D}
 \det_\zeta R.
 \label{eq:BFKboson}
\end{equation}
The local gluing constant is one because the
cutting manifold is one-dimensional.

For each common boundary winding component choose
real lifts and perform the nonconstant-mode
Gaussian integration.

For every compatible global winding class,
\cref{lem:windingunfolding} replaces the sum over
relative lifts and compact constant-mode integrals
by a single integral on $V_0/\Lambda_M$.

Let
\[
 V_M=\im\bigl(H^0(M;L_a)\to H^0(\Gamma;L_a)\bigr).
\]
The orthogonal decomposition of $V_0$ gives
\[
 V_0/\Lambda_M
 =
 V_M^\perp\times(V_M/\Lambda_M).
\]
The first factor is integrated using the remaining
finite-dimensional Gaussian Schur complement.
Its quadratic form is positive definite because
the kernel of the full interface operator consists
of restrictions of global parallel sections.

The second factor is the compact space of global
constant coordinates. On a connected component
with nontrivial sign line this space is zero.

The resulting sum is over precisely the global
section classes, with torsion retained.
For an obstructed global background the compatible
relative sector sets are empty.

Finally, suppose that the glued sign line is
trivial on a connected component.
The kernel of $R$ is the common constant line.
Apply \eqref{eq:BFKboson} to $\Delta+\varepsilon$
and take $\varepsilon\downarrow0$.

On the normalized constant boundary function the
derivative of the small eigenvalue of
$R(\varepsilon)$ is
\[
 \frac{\operatorname{Area}(M)}
 {\operatorname{Length}(\Gamma)}.
\]
This follows by differentiating the harmonic
energy with mass term
$\varepsilon\|\phi\|^2/2$ at its minimizing
extension.

The small eigenvalue of the closed Laplacian is
$\varepsilon$. Thus
\begin{equation}
 \det_\zeta'\Delta_M=
 \frac{\operatorname{Area}(M)}
 {\operatorname{Length}(\Gamma)}
 \det_\zeta\Delta_{X,D}
 \det_\zeta\Delta_{\overline Y,D}
 \det_\zeta'R.
 \label{eq:BFKzero}
\end{equation}
The common constant boundary coordinate has volume
$\ell\sqrt{\operatorname{Length}(\Gamma)/(2\pi)}$.
Combining it with \eqref{eq:BFKzero} gives
\eqref{eq:constantmodevolume}.

For disconnected surfaces the calculation applies
separately to each connected component.

The vacuum Gaussian integrands are nonnegative,
so Tonelli's theorem justifies sector summation.
The result is finite by the positive winding form
and finiteness of the torsion subgroup.
Taking $Y=X$ proves the Hilbert norm assertion.
\end{proof}

\subsection{The bosonic cylinder}

Let $C_s$ be a cylinder of length $s>0$.
For a nonzero real frequency $r$, its classical
boundary action is
\[
 \frac{r}{2\sinh(rs)}
 \left((x^2+y^2)\cosh(rs)-2xy\right).
\]
The interval determinants are
\[
 \det_\zeta(-\partial_u^2+r^2)_D
 =\frac{2\sinh(rs)}r,\qquad
 \det_\zeta(-\partial_u^2)_D=2s.
\]

Put $k=\dim\ker A$. Separating variables gives
\begin{equation}
\begin{split}
 \log\det_\zeta\Delta_{C_s,D}
 ={}&k\log(2s)+s\zeta_A(-1)
 -\log\det_\zeta'A\\
 &+\sum_{r>0}\log(1-e^{-2rs}).
\end{split}
\label{eq:bosoncylinderdeterminant}
\end{equation}
Here $\zeta_A$ omits the zero modes.

Indeed, the Dirichlet interval heat trace is
\[
 \sum_{j\geq1}e^{-\pi^2j^2u/s^2}
 =
 \frac{s}{2\sqrt{\pi u}}-\frac12
 +\frac{s}{\sqrt{\pi u}}
 \sum_{m\geq1}e^{-m^2s^2/u}.
\]
Insert this into the Mellin representation of
the product heat trace and separate the zero
tangential modes.
The first two terms give
$s\zeta_A(-1)-\log\det_\zeta'A$ upon continuation.
The remaining integral gives the convergent
logarithmic series in
\eqref{eq:bosoncylinderdeterminant}.

Since $\zeta_A(0)=-k$ on a circle,
$\det_\zeta'2A=2^{-k}\det_\zeta'A$.
Combining the boundary normalizations in
\eqref{eq:bosonboundarytensor} with the cylinder
determinant gives the Mehler kernels with
nonzero-frequency factor
\[
 \exp\left(-\frac s2\zeta_A(-1)\right)
 \prod_{r>0}(1-e^{-2rs})^{-1/2}
\]
and zero-mode normalization $s^{-k/2}$ in the
measure $dx_0/\sqrt{2\pi}$.

The oscillator energies are $r(N_r+1/2)$ with
the vacuum sum zeta regularized.

For periodic fluctuations the two real modes of
each positive integer frequency give vacuum
energy
\[
 \sum_{n\geq1}^{\mathrm{reg}}n=-\frac1{12}.
\]
For antiperiodic fluctuations the vacuum energy is
\[
 \sum_{n\geq0}^{\mathrm{reg}}(n+\tfrac12)=\frac1{24}.
\]
The difference is $1/8$, giving chiral twisted
ground weights $1/16$.

In winding component $m+b/2$, the classical
winding energy is $t^2(m+b/2)^2/4$.
The constant-coordinate heat kernel gives momentum
energy $n^2/t^2$ for $n\in\ZZ$.

The untwisted energies and momenta are therefore
\[
 \frac{n^2}{t^2}+\frac{t^2m^2}{4}
 +N_L+N_R-\frac1{12},
 \qquad nm+N_L-N_R.
\]
The ground charges are \eqref{eq:circlecharges}
and the cylinder propagation operator is
$e^{-s(E-1/12)+\ii\theta P}$.

The thermal trace is finite for every $s>0$.

\subsection{The fermionic boundary Hilbert space}

Let $E_{\mathrm{flat}}$ be a flat real orthogonal
bundle of rank $d$ on a spin surface.

The spin lift and the parallel orthogonal metric
identify the real boundary spinor space with the
real Hilbert space $K$ of square-integrable
half-densities with the prescribed monodromy.

Write $K_{\CC}=K\otimes_{\RR}\CC$ and denote its
real conjugation by a bar.
The tangential nonzero frequencies occur in
opposite-frequency pairs.

Let $P_{\mathrm{ref}}^{\ne0}$ denote the
positive-frequency polarization and let $K_0$
be the real zero-mode space.

The boundary Hilbert superspace is the completed
graded tensor product of the two conjugate
nonzero-mode fermionic Fock spaces with
\begin{equation}
 L^2(\Cl(K_0),\tau),
 \label{eq:zeromodeClifford}
\end{equation}
where the complex Clifford algebra has relations
$uv+vu=2(u,v)$ and $\tau$ is the normalized trace
given by the scalar coefficient.

As a Hilbert superspace,
\eqref{eq:zeromodeClifford} is the exterior algebra
$\bigwedge K_{0,\CC}$ with its natural parity.

For $u\in K_0$ the two zero-mode actions on a
homogeneous Clifford element $x$ are
\begin{equation}
 \psi_0(u)x=\frac1{\sqrt2}ux,\qquad
 \bar\psi_0(u)x=
 \frac{\ii}{\sqrt2}(-1)^{|x|}xu.
 \label{eq:Cliffordzeroactions}
\end{equation}
They are self-adjoint and satisfy
\begin{align*}
 \{\psi_0(u),\psi_0(v)\}&=(u,v),\\
 \{\bar\psi_0(u),\bar\psi_0(v)\}&=(u,v),\\
 \{\psi_0(u),\bar\psi_0(v)\}&=0.
\end{align*}
The nonchiral zero-mode space has dimension
$2^{\dim K_0}$.

An orthogonal bundle isomorphism acts on the
zero modes by the induced Clifford algebra
isomorphism and on the nonzero frequencies by
the two conjugate Fock actions.
The phases of the two chiral implementers cancel.

The nontrivial spin-lift automorphism acts by the
grading operator.

Equivalently, the full boundary Hilbert space
is the completion of increasing finite-dimensional
Clifford $L^2$ spaces, using the normalized Gaussian
vacuum projections as reference vectors on each
added nonzero frequency pair.

The field operators in this realization are the
left and graded right Clifford actions of
\eqref{eq:Cliffordzeroactions} on the corresponding
finite-dimensional subspaces.

\subsection{Cauchy data and Clifford vectors}

For a collared spin surface $X$ without closed
components, let
\[
 \cL_X=
 \overline{\left\{
 \gamma u:
 u\in C^\infty(X;S^+\otimes E_{\mathrm{flat},\CC}),
 \quad\mathscr D^+u=0
 \right\}}^{\,L^2}
\]
be its chiral Cauchy-data space, with $\gamma$
the boundary restriction.

Initially regard every boundary as outgoing.
On a positively parametrized boundary in a
holomorphic coordinate $z=z(\theta)$ use the
half-density coefficient
\begin{equation}
 f(z(\theta))
 \left(\frac{z'(\theta)}{\ii}\right)^{1/2}
 \label{eq:boundaryspinframe}
\end{equation}
for a section $f(z)(dz)^{1/2}$.
The square root is fixed by the spin lift.
The one-particle measure is $d\theta/(2\pi)$.

The complex bilinear boundary pairing of two
holomorphic spinors in this convention is
\[
 \frac1{2\pi\ii}\int_{\partial X}(f,g)\,dz.
\]

Let $P_X$ be the orthogonal projection onto
$\cL_X$ in the full space $K_{\CC}$.
Then
\begin{equation}
 \overline{P_X}=\one-P_X,\qquad
 P_X-(P_{\mathrm{ref}}^{\ne0}\oplus0_{K_0})
 \in\mathcal L^2(K_{\CC}).
 \label{eq:Hardypolarization}
\end{equation}

The first identity holds on the entire boundary
space including the zero modes.

Indeed, the spinor Green identity gives isotropy
for the complex bilinear boundary pairing.
The orthogonal-complement theorem for Dirac
Cauchy data \cite[Theorem 3.12]{LR}, applied in
the two chiral components and the frames
\eqref{eq:boundaryspinframe}, gives maximal
isotropy:
\[
 \cL_X^\perp=\overline{\cL_X}.
\]
Equivalently one obtains this identity from
the spin Hardy-space orthogonal complement
\cite[Theorem 6.1]{Tener}.

For the second identity take the finite normal
covering associated with the kernel of the
holonomy representation.

On the covering surface the coefficient bundle
is trivial. The downstairs spinor Hilbert space,
after the covering-degree normalization, is the
invariant subspace of the lifted spinor space
tensored with the coefficient representation.

Averaging over the deck group commutes with the
Dirac operator, the tangential frequency
decomposition and boundary restriction.

The downstairs Cauchy-data projection is therefore
the restriction of the covering projection to
this invariant subspace.

The Hardy projection estimate
\cite[Theorem 6.2]{Tener} makes the difference
from the reference projection trace class.
Restriction to the invariant space preserves
trace class, and the zero-mode correction has
finite rank.

This proves \eqref{eq:Hardypolarization}.

\begin{lemma}[Clifford overlap]
\label{lem:Cliffordoverlap}
Let $P,Q$ be orthogonal projections on the
complexification of a real Hilbert space with
\[
 \bar P=\one-P,\qquad\bar Q=\one-Q.
\]
Suppose their differences from a common reference
polarization are Hilbert--Schmidt, allowing a
finite-dimensional zero-mode space.

There are canonical even unit vectors
$\Omega_P,\Omega_Q$ in the nonchiral Clifford
boundary space satisfying
\begin{equation}
 \langle\Omega_Q,\Omega_P\rangle
 =
 \det_{\mathrm F}\bigl(\one-(P-Q)^2\bigr)^{1/4}.
 \label{eq:Cliffordoverlap}
\end{equation}

They are natural under compatible real orthogonal
isomorphisms and orthogonal direct sums.
\end{lemma}

\begin{proof}
First suppose that the underlying real space $W$
has dimension $2m$.

The Clifford algebra $\Cl(W)$ is a full matrix
algebra. Let $p_P$ be the rank-one orthogonal
projection onto the common kernel of the
Clifford operators from $\ran P$ in its
irreducible module.

This projection is even, is independent of the
phase of a vector spanning its range, and satisfies
$\tau(p_P)=2^{-m}$.
Put
\[
 \Omega_P=2^{m/2}p_P.
\]
This is a unit vector in $L^2(\Cl(W),\tau)$.
For normalized chiral vacuum vectors $v_P,v_Q$,
\[
 \langle\Omega_Q,\Omega_P\rangle
 =2^m\tau(p_Qp_P)
 =|\langle v_Q,v_P\rangle|^2.
\]

Define real orthogonal complex structures
\[
 J_P=\ii(2P-\one),\qquad J_Q=\ii(2Q-\one).
\]

In a real orthonormal basis adapted to the complex
structure, the Gaussian vacuum projection is
a product of factors
\[
 \frac12(\id\pm\ii e_{2j-1}e_{2j}),
 \qquad 1\leq j\leq m.
\]

In a common real orthonormal basis its coefficients
on even Clifford monomials are the corresponding
principal Pfaffians of $J_P$, multiplied by
$2^{-m}$ and a common degree-dependent phase.

Orthogonality of Clifford monomials gives
\[
 2^m\tau(p_Qp_P)=
 2^{-m}
 \sum_{\substack{I\subseteq\{1,\ldots,2m\}\\
 |I|\ {\rm even}}}
 \Pf(J_P[I])\Pf(J_Q[I]).
\]

Expanding the Pfaffian of the skew matrix
\[
 \begin{pmatrix}
 J_P&\one\\
 -\one&-J_Q
 \end{pmatrix}
\]
along its off-diagonal identity entries and using
$\Pf(B)^2=\det B$ yields
\[
 \left(2^m\tau(p_Qp_P)\right)^2
 =
 \det\left(\frac{\one-J_PJ_Q}{2}\right).
\]

Furthermore,
\begin{align*}
 \one-(P-Q)^2
 &=
 \frac14(2\one-J_PJ_Q-J_QJ_P)\\
 &=
 \frac{\one-J_PJ_Q}{2}
 \frac{\one-J_QJ_P}{2}.
\end{align*}
The two factors are adjoints.
Since the Clifford overlap is nonnegative this
proves \eqref{eq:Cliffordoverlap} in finite
dimensions.

For the Hilbert-space limit choose increasing
conjugation-invariant finite-dimensional frequency
cutoffs $E_n$ containing the zero-mode space and
commuting with the reference nonzero-mode
polarization.

Put $S_P=2P-\one$ and let $S_0$ be the reference
involution on nonzero frequencies extended by zero
on $K_0$. Define
\[
 B_n=E_nS_PE_n+(\one-E_n)S_0(\one-E_n).
\]
Since $S_P-S_0$ is Hilbert--Schmidt,
\[
 \|B_n-S_P\|_2\longrightarrow0.
\]
The $B_n$ are therefore invertible for sufficiently
large $n$.

They are self-adjoint and anticommute with
conjugation. Their spectral signs have the same
properties.

The resolvent formula for spectral projections
gives
\[
 \|\operatorname{sgn}(B_n)-S_P\|_2\longrightarrow0.
\]
Hence
\[
 P_n=\frac12(\one+\operatorname{sgn}(B_n))
\]
is a polarization agreeing with the reference
outside the cutoff and converging to $P$ in
Hilbert--Schmidt norm.

The cutoff space has even real dimension for all
sufficiently large $n$, since the restriction of
$B_n$ is an invertible conjugation-odd self-adjoint
operator with equally dimensional positive and
negative spectral subspaces.

Construct the corresponding finite-dimensional
Clifford vectors and extend them by the reference
vacuum on the omitted frequency pairs.

These embeddings are consistent because a Gaussian
projection of an orthogonal direct sum is the
graded tensor product of the even projections.

The finite-dimensional overlap identity gives
\[
 \|\Omega_{P_n}-\Omega_{P_k}\|^2
 =
 2-2\det_{\mathrm F}
 \bigl(\one-(P_n-P_k)^2\bigr)^{1/4}.
\]
Since
\[
 \|(P_n-P_k)^2\|_1\leq\|P_n-P_k\|_2^2,
\]
Fredholm determinant continuity implies that these
vectors are Cauchy.

The norm limit is independent of the approximating
sequence by the same estimate. Denote it by
$\Omega_P$.

For $P_n\to P$, $Q_n\to Q$ in Hilbert--Schmidt norm,
\begin{align*}
 &\|(P_n-Q_n)^2-(P-Q)^2\|_1\\
 &\quad\leq
 (\|P_n-Q_n\|_2+\|P-Q\|_2)
 \|(P_n-Q_n)-(P-Q)\|_2.
\end{align*}
The determinant identity passes to the limit.
Orthogonal naturality and direct-sum compatibility
pass to the limit as well.
\end{proof}

\subsection{Fermionic determinant normalization}

Let $\mathscr D_M$ denote the complex spin Dirac
operator with coefficients in $E_{\mathrm{flat},\CC}$
on a closed spin surface $M$.

Define the vectorlike Majorana amplitude
\begin{equation}
 Z_M^{\mathrm f}=
 \begin{cases}
 (\det_\zeta\mathscr D_M^2)^{1/4},
 &\ker\mathscr D_M=0,\\
 0,&\ker\mathscr D_M\ne0.
 \end{cases}
 \label{eq:closedfermion}
\end{equation}

The exponent accounts for the two chiral
components of the complex Dirac Laplacian and
the real Majorana Gaussian integral.

For a surface $X$ without closed components,
let $\widehat X$ denote its reflection double
with the reflecting spin identification.

The reflected Cauchy spaces are complementary,
so the doubled Dirac operator is invertible
by elliptic transmission and unique continuation.

Define
\begin{equation}
 T_X^{\mathrm f}
 =
 (Z_{\widehat X}^{\mathrm f})^{1/2}\Omega_{P_X}.
 \label{eq:fermionboundarytensor}
\end{equation}
The normalization is the nonnegative square root.

\subsection{Graded reflection and boundary duality}

For orthonormal real Clifford generators $e_j$
and the corresponding reflected generators $e'_j$,
define the antilinear boundary identification
\begin{equation}
 e_{i_1}\cdots e_{i_k}
 \longmapsto
 (-\ii)^k(-1)^{k(k-1)/2}
 e'_{i_1}\cdots e'_{i_k}.
 \label{eq:Cliffordreflection}
\end{equation}
Equivalently, put $\eta_0=1$, $\eta_1=-\ii$ and
write
\[
 \mathfrak r(x)=\eta_{|x|}\overline x
\]
on homogeneous Clifford elements.

The bar denotes coefficientwise conjugation in
the real Clifford frames, including the
orientation-reversing boundary identification.

Use the reversed-order convention for the dual
of an ordered graded tensor product.

\begin{lemma}[Graded reflection and boundary contraction]
\label{lem:gradedreflection}
Let
\[
 \cH_\Gamma=\cH_1\widehat\otimes\cdots
 \widehat\otimes\cH_k
\]
be the Hilbert superspace of an ordered union
of boundary circles, and identify its dual with
\[
 \cH_\Gamma^\vee=\cH_k^\vee\widehat\otimes\cdots
 \widehat\otimes\cH_1^\vee.
\]
The antilinear isometry
\begin{equation}
\begin{split}
 \mathfrak r_\Gamma
 (x_1\widehat\otimes\cdots\widehat\otimes x_k)
 ={}&
 \mathfrak r_k(x_k)\widehat\otimes\cdots\\
 &\widehat\otimes\mathfrak r_1(x_1)
\end{split}
\label{eq:multireflection}
\end{equation}
has the following properties.
\begin{enumerate}[label=(\roman*)]
\item
After restoring the original order by graded
interchange, it is coefficientwise Clifford
conjugation multiplied by $\eta_{\sum_j|x_j|}$.

\item
The reflected tensor satisfies
$T_{\overline X}^{\mathrm f}
=\mathfrak r_{\partial X}T_X^{\mathrm f}$
with the induced reflected boundary order and
spin lifts.

\item
The evaluation
\[
 \ev_\Gamma(\mathfrak r_\Gamma x\otimes y)
 =\langle x,y\rangle
\]
is the nested graded evaluation of individual
boundary pairs.

\item
Partial contractions agree with the corresponding
complete pairings after reflection of the remaining
external vectors.

\item
Closing an even trace-class cylinder operator
with periodic temporal spin structure gives its
supertrace. The other temporal spin lift gives
its ordinary trace.
\end{enumerate}
\end{lemma}

\begin{proof}
Work first in finite-dimensional real Clifford
spaces with homogeneous tensors.

For $p,q\in\ZZ_2$,
\[
 \eta_{p+q}=(-1)^{pq}\eta_p\eta_q.
\]
Consequently
\[
 \eta_{\sum_jp_j}
 =
 (-1)^{\sum_{i<j}p_ip_j}\prod_j\eta_{p_j}.
\]
Reversal of the factor order by graded interchange
has sign $(-1)^{\sum_{i<j}p_ip_j}$.
This proves (i).

Coefficientwise conjugation carries the normalized
Gaussian projection $p_P$ to $p_{\bar P}$,
since it carries the annihilating equations to the
conjugate equations and preserves the normalized
trace.

The Gaussian projection is even, so its total
reflection phase is one.
Reflection of the holomorphic spinor equation
identifies the reflected Cauchy-data projection
with $\overline{P_X}$ in the reflected frames.

The reflection doubles have equal determinants.
Thus (i) and \eqref{eq:fermionboundarytensor}
give (ii).

For one boundary factor define
\[
 \ev_j(\mathfrak r_jx\otimes y)=\langle x,y\rangle.
\]
For a finite-dimensional homogeneous orthonormal
basis $(e_\alpha)$ the coevaluation is
\[
 \coev_j(1)=
 \sum_\alpha e_\alpha\otimes\mathfrak r_je_\alpha.
\]
Both maps are even.

Direct substitution gives the two triangle identities
\begin{align*}
 (\one\otimes\ev_j)(\coev_j\otimes\one)
 &=\one_{\cH_j},\\
 (\ev_j\otimes\one)(\one\otimes\coev_j)
 &=\one_{\cH_j^\vee}.
\end{align*}

In reversed dual order the successive evaluations
of adjacent pairs in
\[
 \mathfrak r_kx_k\otimes\cdots\otimes
 \mathfrak r_1x_1\otimes y_1\otimes\cdots\otimes y_k
\]
give $\prod_j\langle x_j,y_j\rangle$.

If the dual factors are listed in the original
order, the graded permutation needed to perform
the evaluations contributes
$(-1)^{\sum_{i<j}p_ip_j}$ on nonzero homogeneous
matrix elements.

The same sign occurs in (i), so the two signs
cancel. This proves (iii).

We next verify the geometric evaluation lift.
On a single Clifford space define
\[
 c_L(f)x=\frac1{\sqrt2}fx,\qquad
 c_R(f)x=\frac{\ii}{\sqrt2}(-1)^{|x|}xf,
\]
extended complex-linearly in $f$.

For homogeneous $x$ the reflection phases give
\begin{align*}
 c_L'(f)\mathfrak r x
 &=\ii(-1)^{|x|}
 \mathfrak r(c_L(\bar f)x),\\
 c_R'(f)\mathfrak r x
 &=-\ii(-1)^{|x|}
 \mathfrak r(c_R(\bar f)x).
\end{align*}

Reversing the oriented tangent changes the
holomorphic half-density frame by $\ii$ for the
chosen evaluation lift and the antiholomorphic
frame by $-\ii$.

Accordingly,
\begin{align}
 c_L'(\ii f)\mathfrak r x
 &=-(-1)^{|x|}\mathfrak r(c_L(\bar f)x),
 \label{eq:leftseamaction}\\
 c_R'(-\ii f)\mathfrak r x
 &=-(-1)^{|x|}\mathfrak r(c_R(\bar f)x).
 \label{eq:rightseamaction}
\end{align}

Using $c_L(f)^\dagger=c_L(\bar f)$ and similarly
for $c_R$ gives the evaluation identities
\begin{align*}
 \ev\circ
 (c_L'(\ii f)\widehat\otimes\one+
 \one\widehat\otimes c_L(f))&=0,\\
 \ev\circ
 (c_R'(-\ii f)\widehat\otimes\one+
 \one\widehat\otimes c_R(f))&=0.
\end{align*}
The graded action in the second term contributes
$(-1)^{|x|}$ on $\mathfrak r x\otimes y$.

The alternative spin lift reverses the two
half-density transport signs and is implemented
on either factor by the grading operator
$\mathsf P=(-1)^F$.

For (iv), identify an even operator $T$ with its
boundary vector
\begin{equation}
 \Vec(T)=
 \sum_\alpha Te_\alpha\widehat\otimes
 \mathfrak r_{\mathrm{in}}e_\alpha.
 \label{eq:gradedvectorization}
\end{equation}
The triangle identity gives
\[
 (\one\otimes\ev)(\Vec(T)\otimes v)=Tv.
\]

Put the external and internal factors into that
order by graded interchange, and write
\[
 t=\sum_{\alpha,j}t_{\alpha j}\,
 u_\alpha\widehat\otimes e_j.
\]
For an even contraction vector $b=\sum_jb_je_j$,
the contracted vector is
\[
 B=\sum_{\alpha,j}t_{\alpha j}\overline{b_j}u_\alpha.
\]
For every external vector $v$,
\begin{equation}
 \langle v,B\rangle
 =\langle v\widehat\otimes b,t\rangle.
 \label{eq:partialcompletepairing}
\end{equation}
The nested evaluation identity identifies this
with the complete reflected pairing.

Changing boundary order by graded interchange
on both sides preserves the identity.
In particular, every exchange of two odd boundary
factors has the sign of the corresponding
permutation of Clifford generators.

For (v), let $\beta$ denote graded interchange.
For an even operator $T$,
\begin{align*}
 \ev\,\beta\,\Vec(T)
 &=
 \sum_\alpha(-1)^{|e_\alpha|}
 \langle e_\alpha,Te_\alpha\rangle
 =\Str T,\\
 \ev\,\beta\,(\mathsf P\widehat\otimes\one)\Vec(T)
 &=\Tr T.
\end{align*}

The first identification joins the two ends with
periodic transport in the temporal spin frame.
Changing one lift gives antiperiodic transport.

In particular, for a single periodic Majorana
the zero-mode basis $\id,e$ has parities zero and
one. The identity cylinder vector is
$\id\otimes\id-\ii e\otimes e'$.
The two evaluations give $1-1=0$ and $1+1=2$.

Finally, reflection and graded interchanges are
isometries compatible with the reference vacuum
embeddings. Hence the vector identities pass to
the limits of \cref{lem:Cliffordoverlap}.

For a positive cylinder length,
\[
 \|\Vec(e^{-sH})\|^2=\Tr e^{-2sH}<\infty.
\]
More generally \eqref{eq:gradedvectorization}
extends isometrically to Hilbert--Schmidt operators.

Partial Hilbert inner products satisfy
\[
 \|(\one\otimes\langle b,\cdot\rangle)t\|
 \leq\|b\|\,\|t\|.
\]
Thus \eqref{eq:partialcompletepairing} extends
by norm convergence.

The closing contractions converge for trace-class
operators by absolute convergence of the diagonal
sums.

The finite-dimensional coevaluation identities
are used on finite-rank cutoffs, retaining the
positive propagation factors in the sewn
amplitudes. This proves the lemma.
\end{proof}

\subsection{The fermionic boundary pairing}

\begin{lemma}
\label{lem:fermioncomplete}
For compatible collared spin surfaces $X,Y$,
with $M=X\cup_{\partial}\overline Y$,
\begin{equation}
 \langle T_Y^{\mathrm f},T_X^{\mathrm f}\rangle
 =Z_M^{\mathrm f}.
 \label{eq:fermioncomplete}
\end{equation}
The pairing includes the boundary transport of
the prescribed spin and orthogonal gluing maps.
\end{lemma}

\begin{proof}
Order the boundary components of $X$ and use the
reversed dual order on $\overline Y$.

Transport the boundary data through the prescribed
bundle and spin identifications, inserting the
grading operator on every component where the
chosen lift differs from the evaluation lift.

By \cref{lem:gradedreflection}, the complete
geometric contraction is the ordinary Hilbert
pairing of the transported surface vectors.
The one-particle transport conjugates the
corresponding Cauchy-data projections.

Write $P=P_X$ and $Q=P_Y$ after transport.

In the chiral decomposition the full Dirac
Cauchy-data projectors on the two sides are
\[
 C_-=\begin{pmatrix}P&0\\0&\one-P\end{pmatrix},
 \qquad
 C_+=\begin{pmatrix}\one-Q&0\\0&Q\end{pmatrix}.
\]
The exchange of $Q$ and $\one-Q$ results from
the reflected boundary orientation.

These formulas follow from the two chiral Dirac
equations and \eqref{eq:Hardypolarization}.

Identify the boundary chiral bundles by normal
Clifford multiplication, with matrix
\[
 \gamma(\nu)=
 \begin{pmatrix}0&-\one\\\one&0\end{pmatrix}.
\]
Its $\pm\ii$ eigenspaces are the images of
$u\mapsto2^{-1/2}(u,\mp\ii u)$.

In this splitting the projectors take graph form
\[
 C_\pm=\frac12
 \begin{pmatrix}
 \one&\kappa_\pm^{-1}\\
 \kappa_\pm&\one
 \end{pmatrix},
 \qquad
 \kappa_-=2P-\one,\quad\kappa_+=-(2Q-\one).
\]
Consequently
\[
 U=-\kappa_-\kappa_+^{-1}
 =(2P-\one)(2Q-\one),
\]
and
\begin{equation}
 \frac{2\one+U+U^{-1}}4
 =\one-(P-Q)^2.
 \label{eq:Calderonoverlap}
\end{equation}

Suppose first that $\mathscr D_M$ is invertible.
Apply \cite[Theorem 1.1]{LP} with the orthogonal
Calder\'on projectors as boundary conditions.

The Dirac operator has product form near the cut.
The one-dimensional tangential Dirac operator
satisfies
\[
 \zeta_{D_\partial^2}(0)+\dim\ker D_\partial=0.
\]
The local power of two in the gluing formula
is therefore one, and the closed kernel correction
is trivial.

Set
\[
 d_X=\det_\zeta\mathscr D_{X,C_X}^2,\qquad
 d_Y=\det_\zeta\mathscr D_{Y,C_Y}^2.
\]
The gluing formula gives
\[
 \det_\zeta\mathscr D_M^2
 =d_Xd_Y\det_{\mathrm F}\bigl(\one-(P-Q)^2\bigr).
\]

For the reflection doubles the transported
projections agree, so
\[
 \det_\zeta\mathscr D_{\widehat X}^2=d_X^2,
 \qquad
 \det_\zeta\mathscr D_{\widehat Y}^2=d_Y^2.
\]
Taking fourth roots gives
\begin{align*}
 Z_M^{\mathrm f}
 &=(Z_{\widehat X}^{\mathrm f})^{1/2}
 (Z_{\widehat Y}^{\mathrm f})^{1/2}
 \det_{\mathrm F}\bigl(\one-(P-Q)^2\bigr)^{1/4}\\
 &=\langle T_Y^{\mathrm f},T_X^{\mathrm f}\rangle
\end{align*}
by \cref{lem:Cliffordoverlap}.

If the closed Dirac operator has a nonzero kernel,
its boundary trace belongs to the intersection of
the two full Cauchy-data spaces.

Conversely a common Cauchy datum gives a global
solution by elliptic transmission and unique
continuation.

Thus the closed kernel is nonzero precisely when
$U$ has eigenvalue $-1$, equivalently when
$\one-(P-Q)^2$ has a nonzero kernel.
The Fredholm determinant then vanishes, as does
\eqref{eq:closedfermion}.
\end{proof}

\subsection{The fermionic cylinder}

Put $k=\dim K_0$.
For each positive frequency $r$ counted with
chiral multiplicity the oscillator occupation
numbers are $N_r,\bar N_r\in\{0,1\}$.

On a cylinder of length $s$ the Cauchy equation
relates the two ends by propagation through
$u=e^{-sr}$ on a positive frequency and its
complementary relation on the opposite frequency.

For one real frequency pair let $e_1,e_2$ be
Clifford generators and put
\[
 z=\frac12(e_1+\ii e_2),\qquad
 p=zz^\dagger,\qquad q_0=\id-p.
\]
Then
\[
 z^2=(z^\dagger)^2=0,\qquad
 zz^\dagger+z^\dagger z=\id.
\]
The orthonormal vectors
$\sqrt2p,\sqrt2z,\sqrt2z^\dagger,\sqrt2q_0$
give an occupation-number basis.

With primed generators on the reflected end,
the annihilating generators are
\[
 z+\ii u z',\qquad
 uz^\dagger+\ii z'^\dagger.
\]
The normalized Clifford vector is
\begin{equation}
 \frac2{1+u^2}
 \left(
 p\otimes q_0'+u^2q_0\otimes p'
 -\ii u(z\otimes z'^\dagger+z^\dagger\otimes z')
 \right).
 \label{eq:fermionMehler}
\end{equation}

Left multiplication by either annihilating
generator gives zero by the graded Clifford
relations.
The element in parentheses is self-adjoint,
has scalar coefficient $(1+u^2)/4$ and has
square $(1+u^2)$ times itself.

Under \eqref{eq:Cliffordreflection}, this is the
normalized matrix with diagonal entries
\[
 \frac1{1+u^2}(1,u,u,u^2),
\]
hence the normalized kernel of
$e^{-sr(N_r+\bar N_r)}$.

On the zero modes the Cauchy relation is the
identity. Its Clifford vector is the normalized
identity matrix on the $2^k$-dimensional ground
space.

The complete cylinder is therefore proportional
to $\prod_{r>0}e^{-sr(N_r+\bar N_r)}$.

Its reflection double is a torus of temporal
length $2s$, bounding temporal spin structure
and the prescribed spatial monodromy.

The one-dimensional antiperiodic determinant is
\[
 \det_\zeta(-\partial_u^2+r^2)_{\mathrm{ap}}
 =4\cosh^2(sr)
\]
on a circle of length $2s$.

Separating tangential eigenfunctions gives
\begin{equation}
 Z_{\widehat C_s}^{\mathrm f}
 =
 2^k\exp\left(2s\sum_{r>0}^{\mathrm{reg}}r\right)
 \prod_{r>0}(1+e^{-2sr})^2.
 \label{eq:fermioncylindernorm}
\end{equation}

For the Mellin continuation use
\[
 \sum_{n\in\ZZ}
 e^{-\pi^2(n+1/2)^2v/s^2}
 =
 \frac{s}{\sqrt{\pi v}}
 \sum_{m\in\ZZ}(-1)^me^{-m^2s^2/v}.
\]
The zero dual frequency gives the regularized
linear term in $s$; the other frequencies give
$2\sum_{r>0}\log(1+e^{-2sr})$.
The zero spatial frequencies contribute $2^k$.

Equation \eqref{eq:fermioncylindernorm} is the
Hilbert--Schmidt norm squared of
\[
 e^{-sH_{\mathrm f}},\qquad
 H_{\mathrm f}=
 \sum_{r>0}r(N_r+\bar N_r)
 -\sum_{r>0}^{\mathrm{reg}}r.
\]
The positive scalar normalization in
\eqref{eq:fermionboundarytensor} gives this
cylinder operator.

For a single real fermion the NS and Ramond
vacuum energies are
\[
 -\zeta(-1,1/2)=-\frac1{24},\qquad
 -\zeta(-1)=\frac1{12}.
\]
Their difference is $1/8$.

For a rotating pair the NS frequencies are the
two shifted half-integral sequences.
Using
\[
 \zeta(-1,\alpha)
 =-\frac12\left(\alpha^2-\alpha+\frac16\right)
\]
gives a chiral ground weight increase
$\frac12\min_{m\in\ZZ}(m+a)^2$
for rotation angle $2\pi a$.

The occupation-number products converge for every
positive cylinder length.
Rigid rotation acts through $L_0-\bar L_0$,
with spin lifts differing by fermion parity.

\subsection{From complete pairings to arbitrary sewing}

Write $T_X$ for either Gaussian boundary tensor
and $Z_M$ for the corresponding closed amplitude.
The complete pairing gives
\begin{equation}
 \|T_X\|^2=Z_{\widehat X}.
 \label{eq:GaussianDoubling}
\end{equation}

Closed amplitudes are continuous under smooth
variations of metrics and collar lengths.

For the boson this follows from elliptic
dependence of harmonic representatives and locally
uniform convergence of the winding sums.

For the fermion, on the invertible locus use
continuity of the zeta determinant.
Near a noninvertible operator, separate a finite
spectral interval containing zero.
The determinant factors into a finite-dimensional
spectral determinant and a continuous nonvanishing
reduced determinant. The fourth root extended by
zero is continuous.

The required determinant dependence follows from
the parameter-dependent complex-power construction
\cite{KV}.

\begin{lemma}[Partial sewing]
\label{lem:GaussianPartial}
The Gaussian boundary tensors satisfy arbitrary
sewing along parametrized circles, including
self-sewing.
\end{lemma}

\begin{proof}
In the fermionic case use the reversed dual order
and evaluation convention of
\cref{lem:gradedreflection}.

Every contraction uses the prescribed geometric
spin identification. Equations
\eqref{eq:gradedvectorization} and
\eqref{eq:partialcompletepairing} identify the
contractions with ordinary Hilbert pairings of
the corresponding reflected boundary vectors.

The cylinder tensors are even.
A change of an internal lift acts by the grading
operator on that edge. Its reflected edge carries
the adjoint of the same operator.

First extend the collars of $X$ by lengths $s_j>0$.
Let $X_{\mathbf s}$ be the resulting surface and
put
\[
 K_{\mathbf s}=\bigotimes_j e^{-s_jH_j}.
\]
Apply the complete boundary pairing to
$X\sqcup\overline X$ and the disjoint union of
the cylinders of lengths $2s_j$. It gives
\[
 \|K_{\mathbf s}T_X\|^2=Z_{\widehat X_{\mathbf s}}.
\]
The pairing of $X\sqcup\overline{X_{\mathbf s}}$
with the cylinders of lengths $s_j$ gives
\[
 \langle T_{X_{\mathbf s}},K_{\mathbf s}T_X\rangle
 =Z_{\widehat X_{\mathbf s}}.
\]
By \eqref{eq:GaussianDoubling},
\begin{equation}
 T_{X_{\mathbf s}}=K_{\mathbf s}T_X.
 \label{eq:collarfactorization}
\end{equation}

Norm continuity of the tensors for nearby
surfaces with common boundary data follows from
\[
 \|T_X-T_Y\|^2
 =Z_{\widehat X}+Z_{\widehat Y}
 -2\operatorname{Re}Z_{X\cup\overline Y}.
\]
Thus \eqref{eq:collarfactorization} extends to
the case in which only some collars are extended.

Now let $Y$ be obtained by sewing a collection
of disjoint pairs of boundary circles of a
possibly disconnected surface $X$.

Reserve a positive cylinder on each side of every
seam. Denote the shortened surface by $X_0$ and
the connecting cylinders by $C_1,\ldots,C_m$.

Contract $T_{X_0}$ against their Hilbert--Schmidt
cylinder vectors on the internal boundary block.
This gives a vector $B$ on the external boundaries,
since the partial Hilbert inner product is bounded.

By \eqref{eq:partialcompletepairing}, the complete
pairing of $B$ with $T_Y$ is the complete gluing
of $X_0$ with the connecting cylinders and the
reflection of $Y$.
The resulting closed surface is $\widehat Y$.
Hence
\[
 \langle T_Y,B\rangle=Z_{\widehat Y}.
\]

To compute $\|B\|^2$, insert cylinders of
positive length $\varepsilon$ between its
external boundaries and their reflected copies.

The result is a complete pairing of
$X_0\sqcup\overline{X_0}$ with the connecting
cylinders, their reflections and the external
cylinders.

It equals the closed amplitude of the double of
$Y$ with the external cylinders inserted.

Each Hamiltonian is self-adjoint and bounded below.
For $0<\varepsilon\leq1$,
\[
 \|e^{-\varepsilon H_j}\|
 \leq\exp(-\min\{0,\inf\sigma(H_j)\}).
\]
The spectral theorem gives strong convergence
to the identity as $\varepsilon\downarrow0$.

The finite tensor product is uniformly bounded
and converges strongly, first on elementary
tensors and then on their Hilbert completion.
Thus
\[
 \lim_{\varepsilon\downarrow0}
 \left\langle B,
 \left(\bigotimes_je^{-\varepsilon H_j}\right)B
 \right\rangle=\|B\|^2.
\]
Continuity of the closed amplitudes gives
$\|B\|^2=Z_{\widehat Y}$.

Since also $\|T_Y\|^2=Z_{\widehat Y}$, we have
\[
 \|B-T_Y\|^2=0.
\]
When there are no external boundaries the sewing
is directly a complete pairing between $X_0$ and
the connecting cylinders.

The argument applies to every pairing, including
pairs on the same connected component.
\end{proof}

\subsection{Weyl covariance}

The classical Dirichlet action is conformally
invariant in dimension two.
For Weyl transformations supported away from the
boundary collars, the harmonic representatives
and the Dirichlet-to-Neumann quadratic form are
unchanged.

The scalar determinant transforms by the Polyakov
formula \cite[Section 3]{GKR}.
The local heat coefficient is unchanged for a
flat sign line, whose connection is locally trivial.

The area factor in \eqref{eq:constantmodevolume}
cancels the zero-mode term in the reduced
determinant variation.

Thus the bosonic amplitude satisfies
\eqref{eq:Weylcovariance} with $c=1$.

For the fermion, conformal covariance of the
spin Dirac equation preserves the Cauchy data
under a Weyl rescaling equal to one on the
collars. Thus $\Omega_{P_X}$ is unchanged.

For $g_u=e^{2uf}g$ on a closed surface, the Dirac
operators transported to a common $L^2$ space
satisfy
\[
 \left.\frac{d}{du}\right|_{u=0}\mathscr D_{g_u}
 =-\frac12(f\mathscr D_g+\mathscr D_gf).
\]
On the invertible locus this gives
\[
 \delta_f\log Z^{\mathrm f}
 =
 -\frac12\underset{s=0}{\operatorname{FP}}\,
 \Tr\left(f(\mathscr D_g^2)^{-s}\right).
\]

The Lichnerowicz formula is
$\mathscr D_g^2=\nabla^*\nabla+R_g/4$.
For a flat rank-$d$ coefficient bundle the
constant heat coefficient in dimension two is
\begin{align*}
 a_2(f,\mathscr D_g^2)
 &=
 \frac{2d}{4\pi}\int_\Sigma
 f\left(\frac{R_g}{6}-\frac{R_g}{4}\right)\dd\vol_g\\
 &=-\frac{d}{24\pi}
 \int_\Sigma fR_g\,\dd\vol_g
\end{align*}
by \cite[Equation (4.27)]{Vassilevich}.

Consequently
\[
 \delta_f\log Z^{\mathrm f}
 =\frac{d}{48\pi}\int_\Sigma fR_g\,\dd\vol_g.
\]
Integration gives \eqref{eq:Weylcovariance}
with $c=d/2$.

For a bordered surface apply the closed formula to
its reflection double and take the square root in
\eqref{eq:fermionboundarytensor}.

The Dirac kernel dimension is preserved by conformal
covariance, so the zero-amplitude convention is
also Weyl covariant.

Finally, fix the common Euler normalization.
If the untwisted sphere amplitude in the standard
sphere trivialization is $Z_{\mathbb S^2}$ before
normalization, multiply every surface tensor by
\[
 Z_{\mathbb S^2}^{-\chi(\Sigma)/2}.
\]
This preserves sewing by additivity of Euler
characteristic under circle gluing.

\subsection{Analytic dependence}

\begin{lemma}
\label{lem:Gaussiananalytic}
In real-analytic families of admissibly metrized
surfaces with fixed background topology and collar
coordinates, the Gaussian boundary tensors depend
real analytically on the surface parameters and
are locally bounded in Hilbert norm.
\end{lemma}

\begin{proof}
For nearby parameter values $u,v$, the complete
pairing gives
\[
 \langle T_{X_v},T_{X_u}\rangle
 =Z_{X_u\cup_{\partial}\overline{X_v}}.
\]

For the boson, harmonic representatives are obtained
by inversion of the Dirichlet Laplacian.
In a differentiable trivialization of the family,
the elliptic coefficients depend analytically on
the parameters. The analytic inverse formula gives
the same dependence for the inverse between
Sobolev spaces.

On closed surfaces the scalar harmonic kernel has
constant dimension for a fixed flat sign line.
Its projection is given by a spectral contour
enclosing zero.

The reduced determinant depends real analytically
by the parameter-dependent complex-power
construction \cite{KV}.

The winding quadratic forms remain uniformly
positive definite locally. Their complexifications
have real parts uniformly positive on the free
winding variables in a sufficiently small
neighborhood.
The winding theta sums therefore converge locally
normally.

For the fermion, the reflection double at $u=v$
is invertible. This persists near the diagonal,
where the fourth root of the zeta determinant is
jointly real analytic.

We use the following Hilbert-space criterion.
If a family $v(u)$ has jointly real-analytic
kernel
\[
 K(u,v)=\langle v(v),v(u)\rangle
\]
near the diagonal, then $v(u)$ is real analytic
as a Hilbert-valued function.

Indeed, mixed difference quotients of $K$ show
that the corresponding vector difference quotients
are Cauchy in norm, giving all derivatives
inductively.

If
\[
 K(u,v)=\sum_{\alpha,\beta}
 K_{\alpha\beta}(u-u_0)^\alpha(v-u_0)^\beta
\]
converges in a product neighborhood, then
$v_\alpha=\partial^\alpha v(u_0)/\alpha!$ satisfies
\[
 \|v_\alpha\|^2=K_{\alpha\alpha}.
\]
Cauchy estimates give a convergent Hilbert-valued
Taylor series on a smaller neighborhood.
Its equality with $v(u)$ follows by expanding the
squared norm of the difference using $K$.

This proves real-analytic dependence of the
bordered surface tensors. Local Hilbert bounds
also follow from \eqref{eq:GaussianDoubling}.

For closed components cut along a parametrized
circle and apply \cref{lem:GaussianPartial},
retaining a positive propagation cylinder with
length locally bounded below.
The closed amplitude is then a contraction of
analytic Hilbert tensors.

In local sewing-coordinate families, choose
analytic families of admissible metrics as follows.
Use smooth collar cutoffs to identify the
underlying differentiable surfaces.
The complex structures in the sewing charts
are obtained from the analytic coordinate
transition functions on the collars.

Choose fixed smooth partitions of unity and
combine local conformal metrics, keeping the
cylindrical metrics on smaller fixed collars.
The resulting coefficients are smooth in the
surface variables and real analytic in the
sewing parameters.

Different choices are related by
\eqref{eq:Weylcovariance}, giving real-analytic
sections of the anomaly line.
\end{proof}

\subsection{Boundary oscillator identities}

We derive the contour identities directly from
the Gaussian boundary tensors.

For a holomorphic field of weight $h$, a test
section transforms as a differential of weight
$1-h$.

On a standard parametrized circle write
\[
 f(z)(dz)^{1-h}
 =
 \sum_{r\in\alpha+\ZZ}
 f_rz^{r+h-1}(dz)^{1-h}.
\]
The test section takes values in the dual
coefficient line and $\alpha$ is determined by
spin and background monodromy.

Define
\begin{equation}
 A[f]=\sum_{r\in\alpha+\ZZ}f_r A_r,
 \label{eq:boundaryoscillator}
\end{equation}
where $A_r$ are the boundary oscillators.
For a current $h=1$ and for a fermion $h=1/2$.

In a boundary coordinate $\varphi$, the test
coefficient pulls back to
\begin{equation}
 \varphi^*f(\zeta)=
 f(\varphi(\zeta))\varphi'(\zeta)^{1-h}.
 \label{eq:testpullback}
\end{equation}
The half-integral power uses the specified spin
lift.

\begin{lemma}[Boundary contour identity]
\label{lem:Gaussiancontour}
Let $X$ be a Gaussian surface with one outgoing
boundary and ordered incoming boundaries.
Let $T_X$ denote its boundary operator.

Suppose $f$ is a holomorphic test section of the
appropriate weight and coefficient bundle,
smooth up to each boundary.

For its boundary pullbacks
$f_{\mathrm{out}},f_1,\ldots,f_k$,
\begin{equation}
\begin{split}
 A[f_{\mathrm{out}}]T_X
 ={}&\sum_{j=1}^kT_X\bigl(
 \one\widehat\otimes\cdots
 \widehat\otimes A[f_j]\\
 &\hspace{25mm}\widehat\otimes\cdots
 \widehat\otimes\one\bigr).
\end{split}
\label{eq:Gaussiancontour}
\end{equation}
For a fermion, the $j$-th term on homogeneous
inputs has sign $(-1)^{\sum_{i<j}|v_i|}$.
The analogous antiholomorphic identity holds.

These identities hold on finite-energy matrix
elements and between positive propagation collars.
\end{lemma}

\begin{proof}
First consider a Majorana field.
For $f$ in the full Cauchy-data space,
\begin{equation}
 c_L(f)\Omega_{P_X}=0,\qquad
 c_R(\bar f)\Omega_{P_X}=0.
 \label{eq:Gaussianannihilation}
\end{equation}

In finite dimensions the first equality is
$fp_{P_X}=0$. Its adjoint is
$p_{P_X}\bar f=0$, yielding the second identity
by the graded right action.

For the Hilbert limit, take $f_n=P_nf$ in the
approximants of \cref{lem:Cliffordoverlap}.
Then $f_n\to f$ and the Clifford relations give
\[
 \|c_L(f_n)-c_L(f)\|
 +\|c_R(\bar f_n)-c_R(\bar f)\|
 \leq C\|f_n-f\|.
\]
Norm convergence of the vectors proves
\eqref{eq:Gaussianannihilation}.

The boundary restriction of a holomorphic test
spinor belongs to $\ran P_X$.

An incoming holomorphic half-density contributes
the factor $\ii$ upon reversal to the outgoing
orientation. Its antiholomorphic counterpart
contributes $-\ii$.

The first identity in \eqref{eq:Gaussianannihilation}
therefore takes the form
\begin{align*}
 0={}&
 (c_L(f_{\mathrm{out}})\widehat\otimes\one)
 \Vec(T_X^{\mathrm f})\\
 &+
 (\one\widehat\otimes c_L'(\ii f_{\mathrm{in}}))
 \Vec(T_X^{\mathrm f}).
\end{align*}

Equation \eqref{eq:leftseamaction} and graded
vectorization give
\[
 (\one\widehat\otimes c_L'(\ii f_{\mathrm{in}}))
 \Vec(T_X^{\mathrm f})
 =
 -\Vec(T_X^{\mathrm f}c_L(f_{\mathrm{in}})).
\]
The first term is the vectorization of
$c_L(f_{\mathrm{out}})T_X^{\mathrm f}$.

The Clifford operator of a direct sum of
one-particle input spaces is the sum of their
individual graded tensor actions.
This proves the left contour identity.
Use \eqref{eq:rightseamaction} on the conjugate
annihilation equation for the right identity.

We next consider the bosonic current.

For a smooth real boundary variation $u$, define
the Gaussian momentum
\begin{equation}
 \pi(u)=-\ii(D_u-\langle Ax,u\rangle),
 \label{eq:Gaussianmomentum}
\end{equation}
where $A$ annihilates the constant modes.

On a periodic constant coordinate this is the
ordinary momentum. On nonzero coordinates it is
the conjugate of the flat-measure momentum by
the square root of the Gaussian density.

Gaussian integration by parts gives
\[
 D_u^\dagger=-D_u+2\langle Ax,u\rangle.
\]
Write $\pi(u)=\int u(\theta)\pi(\theta)d\theta$.

Define the current densities
\begin{equation}
 \begin{split}
 j_L(\theta)&=\sqrt\pi
 (\partial_\theta\phi(\theta)+\pi(\theta)),\\
 j_R(\theta)&=\sqrt\pi
 (\partial_\theta\phi(\theta)-\pi(\theta)).
 \end{split}
 \label{eq:boundarycurrentdensities}
\end{equation}
Their modes are
\begin{align}
 J_n&=\frac1{2\pi}\int_0^{2\pi}
 e^{\ii n\theta}j_L(\theta)d\theta,
 \label{eq:boundaryJmode}\\
 \bar J_n&=\frac1{2\pi}\int_0^{2\pi}
 e^{-\ii n\theta}j_R(\theta)d\theta.
 \label{eq:boundaryJbarmode}
\end{align}
For inversion-twisted circles use half-integral
frequencies.

The canonical relation
$[\phi(\theta),\pi(\theta')]=\ii\delta(\theta-\theta')$
gives
\[
 [J_m,J_n]=m\delta_{m+n,0},\qquad
 [\bar J_m,\bar J_n]=m\delta_{m+n,0},\qquad
 [J_m,\bar J_n]=0.
\]
The positive modes annihilate the constant
Gaussian wavefunction in the zero-charge sector.
The constant modes on the momentum-winding ground
spaces have eigenvalues
\[
 J_0=\frac nt+\frac{tm}2,\qquad
 \bar J_0=\frac{tm}2-\frac nt.
\]

Let $T_w$ be the summand of
\eqref{eq:bosonboundarytensor} of relative winding
class $w$.
Differentiating \eqref{eq:renormalizedGaussian}
gives
\[
 (D_u-\langle Ax,u\rangle)T_w
 =-\langle l_w+N_Xx,u\rangle T_w.
\]
Hence
\begin{equation}
 \pi(u)T_w=
 \ii\langle\nabla_\nu\phi_w(f_0+x),u\rangle T_w.
 \label{eq:Gaussianmomentumidentity}
\end{equation}

For smooth boundary data in a conformal collar
with outward coordinate $\tau$ and oriented
tangent coordinate $\theta$,
\[
 j_LT_w=
 \sqrt\pi(\partial_\theta\phi_w+
 \ii\partial_\tau\phi_w)T_w.
\]
Since $X=\sqrt{4\pi}\phi$, this is the cylinder
coefficient of the differential $\ii\partial X$.

For a holomorphic test function $f$ in the dual
sign line, $f\,\partial\phi_w$ is globally defined.
Stokes' theorem gives
\[
 \int_{\partial X}f\,\partial\phi_w=0.
\]
Use \eqref{eq:Gaussianmomentumidentity} and the
boundary orientations. Transfer the incoming
normal derivatives to the input vectors by
Gaussian integration by parts.
Reversal of the tangent contributes the sign
of the incoming tangential derivative.

The result is \eqref{eq:Gaussiancontour} for
the left current.
The right identity follows from the differential
$-\ii\bar\partial X$.

For distributional data, $\langle Ax,u\rangle$
and $\langle N_Xx,u\rangle$ are continuous linear
functionals on every fixed negative Sobolev
boundary space for smooth $u$.

The normal-derivative identity follows first
for smooth Fourier truncations and then by
continuity on $H^{-s}$.

The winding sum and its derivatives in finitely
many smooth directions converge uniformly on
bounded subsets of $H^{-s}$: the dependence of
the linear terms on the free winding labels is
at most linear, whereas the energy has positive
quadratic part.

Gaussian integration by parts against smooth
cylindrical test functions is therefore valid
distributionally.
Use compactly supported cutoffs in the finitely
many differentiated Gaussian directions and
then exhaust those directions.

The cutoff errors tend to zero by
Cauchy--Schwarz, the Hilbert norm identity of
\cref{lem:Gaussianintegration} and the finite
Gaussian moments of polynomial test functions.

In periodic constant directions the sum over
relative lifts makes the full kernel periodic,
so the endpoint terms cancel.

This proves the identity for finite
Hermite-polynomial matrix elements and their
constant-mode Fourier factors.

Finally, the oscillator formulas give
\begin{equation}
 \|A_rv\|\leq C(1+|r|+M)^p\|v\|
 \label{eq:fundamentalenergybound}
\end{equation}
on joint energy spaces of energy at most $M$,
with $p=1/2$ for the current and $p=0$ for the
fermion.

For positive collars these estimates and thermal
convergence justify the smeared mode expansions
and their limits on the collared Hilbert spaces.
\end{proof}

\subsection{Identification of the fundamental fields}

Let $0<q<1$, $q<|w|<1$ and
\[
 0<\varepsilon<\min\{|w|-q,1-|w|\}.
\]
Consider the parametrized three-boundary surface
\[
 P(q,w,\varepsilon)=
 \{q<|z|<1\}\setminus\{|z-w|\leq\varepsilon\}.
\]

The outgoing coordinate is $z=\zeta$.
The two incoming coordinates in their tensor
order are
\[
 z=w+\varepsilon\zeta,\qquad z=q\zeta.
\]
The small circle has trivial background and
bounding spin structure.
The two concentric circles carry a common allowed
spatial sector.

Write $K_s=e^{-s(E-c/12)}$, $q=e^{-s}$.
Choose the local anomaly-line trivialization
obtained by filling the small boundary with
the normalized vacuum disk. Then
\begin{equation}
 T_{P(q,w,\varepsilon)}(\id\otimes v)=K_sv
 \label{eq:vacuumannulus}
\end{equation}
by \cref{lem:GaussianPartial}.

\begin{lemma}[Fundamental field identification]
\label{lem:fundamentalfields}
Let $A$ be a holomorphic fundamental oscillator
field of weight $h$, where
\[
 (A,h)=(J,1)\quad\text{or}\quad
 (A,h)=(\psi^a,1/2).
\]
For a holonomy eigencomponent let
$r\in\alpha+\ZZ$ be its allowed mode lattice.

Let $a=A_{-h}\id$ be the corresponding state
of the untwisted vacuum disk.

The actual three-boundary amplitude satisfies
\begin{equation}
 \varepsilon^{-h}
 T_{P(q,w,\varepsilon)}(a\otimes v)
 =
 \sum_{r\in\alpha+\ZZ}
 w^{-r-h}A_rK_sv.
 \label{eq:fundamentalfieldidentity}
\end{equation}
The series converges locally normally in
Hilbert--Schmidt norm on $q<|w|<1$, with the
chosen local branch of the fractional powers.

The right-moving identity is the corresponding
antiholomorphic expansion.
\end{lemma}

\begin{proof}
Fix $r_0\in\alpha+\ZZ$ and put $d=r_0+h-1$.
Choose the test section
\begin{equation}
 f_w(z)(dz)^{1-h}
 =\frac{(z/w)^d}{z-w}(dz)^{1-h}.
 \label{eq:fundamentaltest}
\end{equation}
Its coefficient line has the dual holonomy to
the chosen field component.
Take the branch with $(z/w)^d=1$ at $z=w$
in the local trivialization.

The pole lies in the removed disk, so the
section is holomorphic on the three-boundary
surface.

At the small incoming circle, pullback gives
\begin{align*}
 (\varphi_w^*f_w)(\zeta)
 &=
 \varepsilon^{1-h}
 \frac{(1+\varepsilon\zeta/w)^d}
 {\varepsilon\zeta}\\
 &=\varepsilon^{-h}\zeta^{-1}
 +\sum_{k\geq0}c_k\zeta^k.
\end{align*}
The coefficient of $\zeta^{-1}$ selects
$A_{-h}$.
The regular terms act by $A_{k+1-h}$, which
annihilate the vacuum, including the zero current
mode. Hence
\begin{equation}
 A[\varphi_w^*f_w]\id
 =\varepsilon^{-h}A_{-h}\id.
 \label{eq:smallcirclemode}
\end{equation}

On the outer circle,
\[
 \frac1{z-w}=\sum_{k\geq0}w^kz^{-k-1}.
\]
It follows that
\[
 f_w(z)=
 \sum_{\substack{r\in\alpha+\ZZ\\r<r_0}}
 w^{-r-h}z^{r+h-1},
\]
where $r=r_0-1-k$. Thus
\begin{equation}
 A[f_{\mathrm{out}}]
 =\sum_{r<r_0}w^{-r-h}A_r.
 \label{eq:outercirclemodes}
\end{equation}

On the inner circle,
\[
 \frac1{z-w}=-\sum_{k\geq0}z^kw^{-k-1}.
\]
Therefore
\[
 f_w(z)=-
 \sum_{\substack{r\in\alpha+\ZZ\\r\geq r_0}}
 w^{-r-h}z^{r+h-1},
\]
where $r=r_0+k$.

Pullback by $z=q\zeta$ multiplies the mode test
differential $z^{r+h-1}(dz)^{1-h}$ by $q^r$.
Consequently
\begin{equation}
 A[f_{\mathrm{in}}]
 =-\sum_{r\geq r_0}w^{-r-h}q^rA_r.
 \label{eq:innercirclemodes}
\end{equation}

Apply \cref{lem:Gaussiancontour} to $\id\otimes v$.
There is no additional sign in the second incoming
term since the first input is the even vacuum.

Equations \eqref{eq:vacuumannulus} and
\eqref{eq:smallcirclemode}--\eqref{eq:innercirclemodes}
give
\begin{align*}
 &\varepsilon^{-h}T_{P(q,w,\varepsilon)}(a\otimes v)\\
 &\qquad=
 \sum_{r<r_0}w^{-r-h}A_rK_sv
 +\sum_{r\geq r_0}w^{-r-h}q^rK_sA_rv.
\end{align*}

The oscillator energy identity $[E,A_r]=-rA_r$
implies $K_sA_r=q^{-r}A_rK_s$.
The two sums give \eqref{eq:fundamentalfieldidentity}.

For the convergence assertion,
\eqref{eq:fundamentalenergybound} and the thermal
bound give
\begin{align*}
 \|A_rK_s\|_{\mathrm{HS}}^2
 &\leq
 Ce^{sc/6}\sum_j e^{-2sE_j}
 (1+|r|+E_j)^{2p}\\
 &\leq C_s^2(1+|r|)^{2p}.
\end{align*}
The same estimate for $K_sA_r$ follows by taking
the adjoint and using the conjugate oscillator
of index $-r$.

For $r>0$ the propagation identity gives the
stronger bound
\[
 \|A_rK_s\|_{\mathrm{HS}}
 \leq C_s q^r(1+r)^p.
\]

The positive-mode tail is dominated by
\[
 C_s|w|^{-h}\sum_{r>0}(1+r)^p(q/|w|)^r,
\]
and the negative-mode tail by
\[
 C_s|w|^{-h}\sum_{r<0}(1+|r|)^p|w|^{|r|}.
\]
Both converge uniformly on compact subsets of
$q<|w|<1$.
The constants are locally uniform in $s>0$.

The antiholomorphic result follows from the
right boundary contour identity.
\end{proof}

For finite-energy input eigenvectors, remove
the auxiliary cylinder propagation by multiplying
the corresponding matrix element by
$e^{s(E_v-c/12)}$.

Equation \eqref{eq:fundamentalfieldidentity}
therefore yields
\begin{equation}
 \langle u,Y(a,w)v\rangle
 =
 \sum_{r\in\alpha+\ZZ}
 w^{-r-h}\langle u,A_rv\rangle.
 \label{eq:actualLaurentmodes}
\end{equation}

In particular the untwisted vacuum fields are
\begin{align}
 Y(J_{-1}\id,z)
 &=\sum_{n\in\ZZ}J_nz^{-n-1},
 \label{eq:actualbosonfield}\\
 Y(\psi^a_{-1/2}\id,z)
 &=\sum_{r\in\ZZ+1/2}\psi^a_rz^{-r-1/2}.
 \label{eq:actualfermionfield}
\end{align}
In twisted sectors the same fields act with the
corresponding shifted indices.

\subsection{Local products and descendants}

The oscillator commutator gives the contraction
\[
 \sum_{n>0}n z^{-n-1}w^{n-1}
 =\frac1{(z-w)^2},
 \qquad |z|>|w|.
\]
For the Majorana fields the anticommutator gives
\[
 \sum_{\substack{r>0\\r\in\ZZ+1/2}}
 z^{-r-1/2}w^{r-1/2}
 =\frac1{z-w}.
\]
Using \eqref{eq:actualLaurentmodes}, we obtain
\begin{align}
 J(z)J(w)&\sim\frac1{(z-w)^2},
 \label{eq:GaussianJJ}\\
 \psi^a(z)\psi^b(w)&\sim\frac{\delta^{ab}}{z-w}.
 \label{eq:Gaussianpsipsi}
\end{align}

In twisted sectors, fuse the insertions in a
contractible disk with trivial coefficient bundle.
The disk product is the same untwisted local
product by \cref{lem:GaussianPartial}.

The left and right generating fields supercommute
by the two Clifford actions or the commuting
Heisenberg representations.

For a bosonic ground state of charges $(p_L,p_R)$,
\eqref{eq:boundaryJmode}--\eqref{eq:boundaryJbarmode}
give
\begin{align*}
 J(z)V_{p_L,p_R}(0)&\sim
 \frac{p_L}{z}V_{p_L,p_R}(0),\\
 \bar J(\bar z)V_{p_L,p_R}(0)&\sim
 \frac{p_R}{\bar z}V_{p_L,p_R}(0).
\end{align*}

For a finite-energy state $v$ and an allowed
mode $r$, equation \eqref{eq:actualLaurentmodes}
gives the state identity
\begin{equation}
 A_rv=\frac1{2\pi\ii}
 \oint z^{r+h-1}Y(a,z)v\,dz,
 \label{eq:Gaussianmodeextraction}
\end{equation}
with the test section and integration lift chosen
so that the integrand is single-valued.

The equality holds after every finite-energy
projection and, with a positive external collar,
in Hilbert norm by \cref{lem:fundamentalfields}.

Sewing the disk into a larger surface gives the
contour description of the geometric insertion
of $A_rv$. Iteration gives the corresponding
nested contours for all creation-mode descendants.

The positive-collar estimates justify exchanging
the contour integrals and intermediate energy
sums. In particular, regular OPE coefficients
give the insertions of the normal-ordered states.

The vacuum and creation identities follow by
filling the relevant boundary with the normalized
vacuum disk and using cylinder propagation.

The construction applies to Ramond punctures
using the periodic modes and the Clifford
zero-mode actions \eqref{eq:Cliffordzeroactions}.

\subsection{Stress tensors and normal-ordering constants}

Define the chiral stress tensors by point splitting:
\begin{equation}
 T_{\mathrm b}=\frac12:JJ:,\qquad
 T_{\mathrm f}=-\frac12\sum_{a=1}^d
 :\psi^a\partial\psi^a:.
 \label{eq:Gaussianstress}
\end{equation}

By \eqref{eq:Gaussianmodeextraction}, these are
the geometric state fields of the vacuum descendants
\[
 \frac12J_{-1}^2\id,\qquad
 \frac12\sum_{a=1}^d
 \psi^a_{-3/2}\psi^a_{-1/2}\id,
\]
respectively.

The right-moving definitions are identical.
The oscillator relations give
\begin{align*}
 T_{\mathrm b}(z)J(w)
 &\sim\frac{J(w)}{(z-w)^2}
 +\frac{\partial J(w)}{z-w},\\
 T_{\mathrm f}(z)\psi^a(w)
 &\sim\frac{\psi^a(w)}{2(z-w)^2}
 +\frac{\partial\psi^a(w)}{z-w}.
\end{align*}

Double contractions in the stress-tensor
self-products have fourth-order pole coefficients
$1/2$ and $d/4$, respectively.
Single contractions give the second- and
first-order poles $2T$ and $\partial T$.

The stress tensors therefore generate Virasoro
algebras of central charges $1$ and $d/2$.
Their mode actions are
\begin{align}
 [L_m,J_n]&=-nJ_{m+n},
 \label{eq:GaussianJcomm}\\
 [L_m,\psi_r^a]&=
 -\left(r+\frac m2\right)\psi_{m+r}^a.
 \label{eq:Gaussianpsicomm}
\end{align}

We verify the zero-mode normalization in all
twisted sectors.

For a fractional frequency shift $0\leq\alpha<1$
put
\[
 B_2(\alpha)=\alpha^2-\alpha+\frac16
\]
and define
\begin{equation}
 F_\alpha(u)=
 \sum_{\substack{r\in\alpha+\ZZ\\r>0}}e^{-ru}
 +\frac12\id_{\alpha=0}.
 \label{eq:frequencygenerating}
\end{equation}

For $0<\alpha<1$ this equals
$e^{-\alpha u}/(1-e^{-u})$, whereas for $\alpha=0$
it is $(e^u-1)^{-1}+1/2$.

Expansion at zero gives
\[
 F_\alpha(u)=\frac1u+c_\alpha+
 \frac12B_2(\alpha)u+O(u^2),
\]
where $c_0=0$ and $c_\alpha=1/2-\alpha$ for
$\alpha\ne0$.

The symmetric zero-mode prescription follows
from the Clifford anticommutator.
For conjugate holonomy eigenlines the constant
terms $c_\alpha,c_{1-\alpha}$ cancel.

The cylinder bosonic contraction is
$-F_\alpha'(u)$.
For the ordered fermion expression
$\frac12:\partial\psi\,\psi:$ the contraction
is $\frac12F_\alpha'(u)$.

Subtracting the flat-coordinate singular terms
therefore gives the chiral vacuum constants
\begin{equation}
 E_{\mathrm b}^{\mathrm{ch}}(\alpha)
 =-\frac14B_2(\alpha),\qquad
 E_{\mathrm f}^{\mathrm{ch}}(\alpha)
 =\frac14B_2(\alpha),
 \label{eq:Gaussianvacuumconstants}
\end{equation}
per real oscillator direction, counting conjugate
eigenlines together.

For periodic and antiperiodic bosonic oscillators
the constants are $-1/24$ and $1/48$.
Their difference is $1/16$.

For NS and periodic real fermions the constants
are $-1/48$ and $1/24$, respectively, again
differing by $1/16$.

For a rotating fermion pair the sum over conjugate
shifts gives the chiral vacuum increase
$\frac12\min_{m\in\ZZ}(m+a)^2$ for rotation angle
$2\pi a$ in the NS sector.

The constants agree with the Gaussian cylinder
spectra. The bosonic current zero modes contribute
$J_0^2/2$ and $\bar J_0^2/2$.

Thus the geometric stress-tensor zero modes in
flat cylinder coordinates are precisely
$L_0-c/24$ and $\bar L_0-c/24$ of the boundary
propagation operators.

\subsection{Coordinate variations and Ward identities}

\begin{lemma}[Smooth energy domain]
\label{lem:Gaussiansmooth}
Let $E$ be the nonnegative conformal Hamiltonian
of a Gaussian circle sector and put
\[
 \cH^\infty=\bigcap_{N\geq0}\Dom(1+E)^N.
\]
All fundamental oscillators, their finite products
and all Virasoro modes preserve $\cH^\infty$.

For a locally real-analytic family of annular
operators $K(u)$ with uniformly positive input
and output collars,
\[
 K^{(j)}(0)\cH\subseteq\cH^\infty
 \qquad(j\geq0),
\]
and the same holds for their Hilbert adjoints.
\end{lemma}

\begin{proof}
The mode relation $[E,A_r]=-rA_r$ and
\eqref{eq:fundamentalenergybound} imply that
for fixed $r,N$ there exist $C_{r,N},p$ with
\[
 \|(1+E)^NA_rv\|
 \leq C_{r,N}\|(1+E)^{N+p}v\|
\]
on finite-energy vectors.
Completion in the smooth energy topology proves
preservation by these modes and their products.

The bosonic Virasoro modes are normally ordered
quadratic oscillator sums
\[
 L_m^{\mathrm b}
 =\frac12\sum_r:J_{m-r}J_r:
 +\delta_{m,0}h_{\mathrm{tw}},
\]
where the twisted vacuum term is taken relative
to oscillator ground-state ordering.

The fermion modes are quadratic Clifford sums
with coefficients linear in their frequency
indices.

On each energy space of energy at most $M$,
only $O(1+M+|m|)$ summands act nontrivially.
A bosonic factor has norm bounded by a constant
times $(1+M+|m|)^{1/2}$.
The Clifford factors are bounded and their
coefficients are $O(1+M+|m|)$.

The bosonic zero-mode charges are bounded by a
constant times $(1+M)^{1/2}$.
Consequently for a fixed $C,p$,
\begin{equation}
 \|L_mv\|+\|\bar L_mv\|
 \leq C(1+M+|m|)^p\|v\|.
 \label{eq:Gaussianenergybound}
\end{equation}
Since $[E,L_m]=-mL_m$ and likewise on the right,
the Virasoro modes preserve $\cH^\infty$.

For the annular family reserve fixed collars
of length $\delta>0$ on both sides.
By \cref{lem:GaussianPartial},
\[
 K(u)=e^{-\delta H}\widetilde K(u)e^{-\delta H},
 \qquad H=E-c/12.
\]
The middle operator is analytic in
Hilbert--Schmidt norm by
\cref{lem:Gaussiananalytic}. Hence
\[
 K^{(j)}(0)=
 e^{-\delta H}\widetilde K^{(j)}(0)e^{-\delta H}.
\]
The spectral theorem gives
\[
 \|(1+E)^Ne^{-\delta H}\|
 \leq e^{\delta c/12}
 \sup_{x\geq0}(1+x)^Ne^{-\delta x}<\infty.
\]
This proves the range assertion and its adjoint
version.
\end{proof}

\begin{proposition}[Annular coordinate variations]
\label{prop:GaussianWard}
In the conformal anomaly convention
\eqref{eq:Weylcovariance}, infinitesimal holomorphic
and antiholomorphic coordinate variations of the
Gaussian amplitudes are generated by the stress
tensors \eqref{eq:Gaussianstress}.
\end{proposition}

\begin{proof}
Consider an annulus with fixed positive input
and output collars.
Let $K_s=e^{-sH}$ be its round cylinder operator,
where $H=E-c/12$.

Choose a coordinate variation on a seam in the
annulus with local map
\[
 g_u(z)=z+uz^{m+1}+O(u^2).
\]
Use the outgoing parametrization given by
$g_u^{-1}$ on the undeformed reference circle.

Take the holomorphic derivative of the
real-analytic family at zero, holding the
independently continued antiholomorphic coordinate
fixed.

Such a family can be constructed by interpolating
the coordinate variation across the annulus using
a smooth radial cutoff.

For sufficiently small parameters the real
coordinate maps are diffeomorphisms onto their
images and the pulled-back metrics depend real
analytically on the parameters.

Choose the anomaly-line trivialization by a
rotation-equivariant family of admissible metrics
and the Weyl identification
\eqref{eq:Weylcovariance}.
The radial cutoff is chosen invariant under rigid
rotations.

For $m=0$ use cylinder length and angle as the
deformation parameters.

Write $K_s(u)$ for the resulting family of
annular operators.

For a fundamental mode $A_r$ of weight $h$ use
the test differential
\[
 f_r(z)(dz)^{1-h}=z^{r+h-1}(dz)^{1-h}.
\]
The outgoing pullback has coefficient
\[
 f_{r,u}(z)=
 (g_u^{-1}(z))^{r+h-1}
 ((g_u^{-1})'(z))^{1-h}.
\]
Since $g_u^{-1}(z)=z-uz^{m+1}+O(u^2)$,
\begin{equation}
 \left.\frac{d}{du}\right|_{u=0}f_{r,u}(z)
 =
 -\bigl(r+(1-h)m\bigr)z^{r+m+h-1}.
 \label{eq:testvariation}
\end{equation}

By \eqref{eq:GaussianJcomm} and
\eqref{eq:Gaussianpsicomm}, the oscillator
corresponding to this variation is
\[
 [L_m,A_r]=-\bigl(r+(1-h)m\bigr)A_{m+r}.
\]

The inner boundary remains fixed, with pullback
factor $q^r$, where $q=e^{-s}$.
Apply \cref{lem:Gaussiancontour} to the deformed
annulus:
\[
 A[f_{r,u}]K_s(u)=q^rK_s(u)A_r.
\]
Differentiating at zero gives
\begin{equation}
 K_s'(0)A_r=
 e^{sr}\bigl(A_rK_s'(0)+[L_m,A_r]K_s\bigr).
 \label{eq:annularvariation}
\end{equation}

The antiholomorphic test differentials have zero
holomorphic variation, so
\[
 K_s'(0)\bar A_r=e^{sr}\bar A_rK_s'(0).
\]
These equations hold on finite-energy inputs
with outputs in the common smooth energy domain
by \cref{lem:Gaussiansmooth}.

Subtracting the corresponding propagation
identity for $L_mK_s$ from
\eqref{eq:annularvariation} gives, for
$B_m=K_s'(0)-L_mK_s$,
\begin{equation}
 B_mA_r=e^{sr}A_rB_m,\qquad
 B_m\bar A_r=e^{sr}\bar A_rB_m.
 \label{eq:homogeneousannulus}
\end{equation}

Solve these relations in each irreducible
oscillator sector.

The geometric bosonic annulus preserves its
winding label and commutes with constant target
translations whenever a periodic constant
coordinate is present.
It therefore preserves the momentum-winding
sectors.

On an inversion-twisted boundary it preserves
each component of the boundary section space.

For the Majorana field use the full pair of
Clifford actions including their zero modes.

Let $v$ lie in the oscillator ground space.
Every positive annihilation mode kills $v$,
and \eqref{eq:homogeneousannulus} implies that
each also kills $B_mv$.
The smooth-domain property justifies this
conclusion for the unbounded bosonic modes.

The common annihilation kernel is the ground
space. It is one-dimensional in each fixed
bosonic sector.

In a fermionic sector the zero-mode equations
state that $B_m$ commutes with the left and
graded right Clifford actions on the ground
space.
These generate its full matrix algebra:
on the exterior realization of
\eqref{eq:zeromodeClifford}, linear combinations
give the exterior creation and annihilation
operators.

In either case $B_mv=b_mv$ on the ground space
of each sector.

For a negative creation mode,
\[
 B_mA_{-r}v=e^{-sr}A_{-r}B_mv,\qquad r>0,
\]
and likewise on the right.
Induction on creation-mode descendants gives
\[
 B_m=\lambda_mK_s
\]
on each irreducible oscillator sector, where
$\lambda_m$ is determined by the ground-space
coefficient.

For $m\ne0$ rigid rotation conjugates the
deformation associated to $z^{m+1}\partial_z$
by a nontrivial rotation character.

The rotation-equivariant anomaly trivialization
makes $K_s'(0)$ transform by the same character
as $L_mK_s$.
The operator $\lambda_mK_s$ is rotation invariant
in each fixed sector.
Hence $\lambda_m=0$ for $m\ne0$.

For $m=0$ the dilation and rotation derivatives
are given by the cylinder Hamiltonians.
The constants are \eqref{eq:Gaussianvacuumconstants},
and the passage between plane and cylinder
coordinates gives the $c/24$ shift in each
chirality.

This identifies the Laurent-mode coordinate
derivatives with the stress-tensor modes and
their anomaly-line coordinate factors.

Reflection gives the antiholomorphic variation
identities.

An analytic vector field defined on a larger
collar has exponentially decreasing Laurent
coefficients on a smaller collar.
By \eqref{eq:Gaussianenergybound},
\[
 \|L_me^{-\delta H}\|_{\mathrm{HS}}
 \leq C_\delta(1+|m|)^p
\]
for $\delta>0$, and similarly with propagation
on the other side or with the right stress tensor.

The stress-tensor mode expansion is therefore
absolutely convergent between positive propagation
operators.

Summing the Laurent-mode identities proves the
variation formula for analytic coordinate
changes on collars.

Finally, a variation of an insertion position
or puncture coordinate can be represented by
deforming an annular seam surrounding the puncture.

Reserve positive collars and apply
\cref{lem:GaussianPartial} to factor the full
surface tensor through the varied annulus.

Differentiation of this contraction is justified
by \cref{lem:Gaussiansmooth} and local Hilbert
norm bounds.

The annular variation formula is then the
stress-tensor contour insertion on the full
surface. This is the conformal Ward identity.

Repeated contour extraction using
\eqref{eq:Gaussianmodeextraction} yields the
identities for finite-energy descendants.
\end{proof}

\subsection{Completion of the Gaussian construction}

\begin{proof}[Proof of \cref{thm:Gaussiansewing}]
The bosonic circle Hilbert spaces and surface
tensors are given by \eqref{eq:boundaryGaussian}
and \eqref{eq:bosonboundarytensor}.

The affine section classification and relative
winding obstruction are \cref{lem:affinecircle}.
The integral winding sum is identified under
cutting and gluing by
\cref{lem:windingunfolding}.

The Gaussian boundary integration formula
\cref{lem:Gaussianintegration} gives the
complete pairing and Hilbert norm identity.

For the Majorana theory the boundary Hilbert
spaces consist of the nonzero-mode Fock factors
and the zero-mode Clifford spaces
\eqref{eq:zeromodeClifford}.

The full Cauchy polarization satisfies
\eqref{eq:Hardypolarization}.
The normalized Clifford vector exists by
\cref{lem:Cliffordoverlap} and its absolute scalar
normalization is \eqref{eq:fermionboundarytensor}.

The graded boundary identifications are those of
\cref{lem:gradedreflection}.
The complete fermionic pairing is established in
\cref{lem:fermioncomplete}.

The cylinder calculations identify the propagation
operators in every background sector and prove
thermal convergence.

By \cref{lem:GaussianPartial}, both constructions
satisfy sewing and self-sewing along arbitrary
collections of parametrized boundary circles
with the specified spin and bundle identifications.

For a surface with finite-energy puncture labels,
remove coordinate disks and contract the boundary
factors against the prescribed state vectors.

Local-coordinate normalization is obtained by
transporting those vectors through their dilation
and rotation operators.

Changing the radii of the removed disks preserves
the amplitude in its prescribed local-coordinate
trivialization by \eqref{eq:collarfactorization}.

The construction applies to nonbounding punctures
and circles with nontrivial background monodromy.

The boundary contour identities are
\cref{lem:Gaussiancontour}.
The three-boundary identity of
\cref{lem:fundamentalfields} identifies the
actual local fundamental fields with their
oscillator Laurent expansions.

Their singular products are
\eqref{eq:GaussianJJ} and
\eqref{eq:Gaussianpsipsi}.
The boundary state identity
\eqref{eq:Gaussianmodeextraction} identifies
finite oscillator descendant insertions with
the corresponding nested contours.

The normalized vacuum disk gives the vacuum and
creation identities.

For arbitrary finite-energy insertion states
$a,b$ admitting a common local fusion circle,
cut around the two punctures.
The resulting outgoing boundary vector has
projected coefficients defining the local product
$Y(a,z,\bar z)b$.

Sewing this boundary to the remaining surface
gives the correlation function with its
intermediate-state expansion.

Independence of the cutting decomposition gives
equality of product and iterate in the common
continuation domains.

Permutation of external boundary labels acts by
graded interchange on their tensor product and
transports the local coordinate lifts.

Thus the exchange of homogeneous insertions gives
the Koszul sign, with the specified spin
continuation at nonbounding punctures.

The stress tensors \eqref{eq:Gaussianstress}
have central charges $1$ and $d/2$.
Their cylinder zero modes agree with the
propagation Hamiltonians by
\eqref{eq:Gaussianvacuumconstants}.

The coordinate variation identities of
\cref{prop:GaussianWard} give the conformal Ward
identities on surfaces with arbitrary finite-energy
insertions.

For reflection positivity take a finite collection
of inserted surfaces with a common outgoing
boundary.

The amplitudes obtained by sewing these surfaces
to their reflections are the Gram matrix of the
corresponding boundary vectors, by the complete
pairings and \cref{lem:gradedreflection}.
This matrix is positive semidefinite.

The two-point pairings are nondegenerate by the
cylinder identity and positivity of the circle
scalar products.

The constructions are natural under pullback
of the metric, spin structure and flat bundle.

For the bosonic theory pullback transports the
section classes, harmonic representatives,
boundary measures and Laplace operators.

For the fermionic theory it transports the
Cauchy-data space, its orthogonal projection and
the corresponding normalized Clifford vector.
The scalar normalization is invariant under
unitary equivalence of the doubled Dirac
operators.

These identities give mapping-class covariance
with the induced boundary and puncture-label
actions.

The two chiral anomaly contributions combine
into the real conformal anomaly line with Weyl
variation \eqref{eq:Weylcovariance}.

By \cref{lem:Gaussiananalytic}, the collared
surface tensors are locally bounded in Hilbert
norm before summation over intermediate energies.

For a compact subset $K$ of a strict sewing
domain, reserve positive propagation lengths on
all internal edges.

The thermal estimates and \cref{lem:collar} bound
the absolute expansion by
\[
 C_K\prod_{e\in\mathscr E}
 \Tr e^{-\delta_KE_e}<\infty,
\]
uniformly in finite-energy truncations.

For fixed collared vertex surfaces let
$q_e,\widetilde q_e$ denote independent left
and right propagation parameters.

On a compact subset of
\[
 0<|q_e|<1,\qquad
 0<|\widetilde q_e|<1,
\]
choose branches consistent with the boundary
spin lifts.

There is a common $\delta_K>0$ satisfying
\[
 |q_e|^h|\widetilde q_e|^{\bar h}
 \leq e^{-\delta_K(h+\bar h)}
\]
for every intermediate joint energy $(h,\bar h)$.

The same majorant therefore proves local normal
convergence of the independently continued
propagation expansions.

For variable vertex surfaces,
\cref{lem:Gaussiananalytic} gives local
Hilbert-valued holomorphic extensions of the
real-analytic surface tensors to their complexified
sewing coordinates.

On smaller neighborhoods these extended tensors
are bounded in Hilbert norm, so the propagation
estimates remain valid.

On overlapping sewing charts the geometric sewing
identities agree on the physical real-analytic
locus.

The identity theorem on its maximally totally
real coordinate slice identifies the local
holomorphic extensions.
Uniqueness of analytic continuation gives agreement
on the common continuation domains, with spin and
background data transported along the paths.

This establishes the analytic sewing properties
of both Gaussian theories and proves the theorem.
\end{proof}


\end{document}